\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,
  urlcolor=blue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\setlist[enumerate]{itemsep=2pt plus 1pt minus .5pt,
  topsep=4pt plus 2pt minus 1pt}
\setlist[itemize]{itemsep=2pt plus 1pt minus .5pt,
  topsep=4pt plus 2pt minus 1pt}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Qi}{(\Q+i\Q)}
\newcommand{\Eavg}{\mathbb E}
\newcommand{\Cavg}{\mathcal C}
\newcommand{\cC}{\mathcal C}
\newcommand{\cT}{\mathcal T}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\one}[1]{\abs{#1}_1}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\DeclareMathOperator{\cond}{cond}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\re}{Re}
\DeclareMathOperator{\spn}{span}

\title[A counterexample whose inverse is also a counterexample]%
{A Hilbert space counterexample\\ to the invariant subset problem\\
whose inverse is also a counterexample}

\author{David Walmsley}
\address{Department of Mathematics, Statistics, and Computer Science,
St.~Olaf College, 1520 St.~Olaf Avenue, Northfield, MN 55057, USA}
\email{walmsl1@stolaf.edu}

\subjclass[2020]{Primary 47A16; Secondary 47A15, 47A10}
\keywords{Hypercyclic operator, invariant subset problem, quasinilpotent
operator, weakly mixing operator, Hypercyclicity Criterion, bilinear form,
strongly hypercyclic operator}

\begin{document}

\begin{abstract}
We construct an invertible bounded operator on the Hilbert space $\ell^2$
such that every nonzero vector is hypercyclic for the operator and for its
inverse, so that neither of the two has a nontrivial closed invariant
subset. The spectrum of this operator is the single point $1$, and the
operator is not weakly mixing. This answers a question of Shkarin. More
precisely, for every $\theta\in(0,1]$ we construct a quasinilpotent operator
$T$ on $\ell^2$ with $\norm T\le\theta$ and a nonzero bounded bilinear form
$\beta$ with $\beta(Tx,y)=\beta(x,Ty)$ such that every nonzero vector is
hypercyclic for $e^T$, for $e^{-T}$, and for the adjoints of these two
operators. Consequently $e^T\oplus e^T$ has no cyclic vector, and neither
$e^T$ nor $e^{-T}$ is weakly mixing or satisfies the Hypercyclicity
Criterion. Such operators $e^T$ exist in every norm neighborhood of the
identity.
Our starting point is the coupled-block construction of operators on Hilbert
space without nontrivial closed invariant subspaces. We change its step so
that a bilinear form can be carried along, and we combine it with a new
step, in which powers of the exponential of a nilpotent matrix approximate
prescribed polynomials in that matrix; this makes the cyclic vectors
hypercyclic.
\end{abstract}

\maketitle
\enlargethispage{2.1pt}

\section{Introduction}\label{sec:intro}

The \emph{invariant subset problem} asks whether every bounded linear
operator $A$ on a separable infinite-dimensional complex Banach space $X$ has
a nontrivial closed invariant subset, that is, a closed set $F\subseteq X$
with $A(F)\subseteq F$ which is neither empty nor $\{0\}$ nor $X$. This is a
question about orbits. A vector $x\in X$ is called \emph{cyclic} for $A$ if
the linear span of its orbit $\{A^nx:n\ge0\}$ is dense in $X$, and
\emph{hypercyclic} for $A$ if the orbit itself is dense in $X$; the operator
$A$ is called \emph{hypercyclic} if it has a hypercyclic vector. The closure
of the orbit of $x$ is the smallest closed invariant subset of $A$ which
contains $x$, and the closed linear span of the orbit is the smallest closed
invariant subspace which contains $x$. Hence $A$ has no nontrivial closed
invariant subset if and only if every nonzero vector of $X$ is hypercyclic
for $A$, and $A$ has no nontrivial closed invariant subspace if and only if
every nonzero vector of $X$ is cyclic for $A$.

The first operator all of whose nonzero vectors are hypercyclic was
constructed by Read~\cite{Read1988}, on $\ell^1$. On Hilbert space such
operators became available only recently, after the coupled-block
construction~\cite{ClaudeISP} (see
also~\cite{BadeaHexagon,BadeaQuasinilpotent}) had produced an operator on
Hilbert space without nontrivial closed invariant subspaces.
Counterexamples to the invariant subset problem on Hilbert space were then
found by Reis~\cite{ReisLean} and by Badea; and in~\cite{BCNR}, Badea,
Calderaro, Noor, and Reis constructed an operator on $\ell^2$ such that
every nonzero vector is hypercyclic for it and for its adjoint. For the
history of the problem we refer to the introduction of~\cite{W1}, and for
linear dynamics in general to the
monographs~\cite{BayartMatheronBook,GrosseErdmannPeris}.

Grivaux~\cite[Question~11.1]{Grivaux2019} asked whether an operator all of
whose nonzero vectors are hypercyclic can fail to be weakly mixing. Here an
operator $A$ on $X$ is called \emph{topologically transitive} if for all
nonempty open sets $U,V\subseteq X$ there is $n\ge0$ such that
$A^n(U)\cap V\ne\emptyset$, and \emph{weakly mixing} if the operator
$A\oplus A\colon(x,y)\mapsto(Ax,Ay)$ on $X\oplus X$ is topologically
transitive. If $X$ is separable, then $A$ is topologically transitive if and
only if it is hypercyclic, by Birkhoff's transitivity
theorem~\cite[Theorem~1.2]{BayartMatheronBook}; so $A$ is weakly mixing if
and only if $A\oplus A$ is hypercyclic. By a theorem of B\`es and
Peris~\cite[Theorem~2.3]{BesPeris1999}, this is the case if and only if $A$
satisfies the \emph{Hypercyclicity Criterion}, the standard sufficient
condition for an operator to be
hypercyclic~\cite[Theorem~3.12]{GrosseErdmannPeris}, whose statement we shall
not need. The operators of~\cite{BCNR} are weakly
mixing~\cite[Corollary~A.2]{W1}. In~\cite{W1} the two steps of their
construction were changed so as to obtain an operator $R$ on $\ell^2$ which
is not weakly mixing and such that every nonzero vector is hypercyclic for
$R$ and for $R^*$. Moreover, $R$ is invertible, whereas the operators
of~\cite{BCNR} are not, because their spectrum is the closed unit
disc~\cite[Proposition~5.7]{BCNR}.

Invertibility is of interest because of its relation to another notion. An
operator $A$ on $X$ is called \emph{strongly hypercyclic} if
\[
 X\setminus\{0\}\subseteq\bigcup_{n\ge0}A^n(U)\qquad
 \text{for every nonempty open set }U\subseteq X .
\]
With the preimages $A^{-n}(U)$ in place of the images $A^n(U)$, this is the
condition that every nonzero vector of $X$ is hypercyclic for $A$. Hence an
invertible operator $A$ is strongly hypercyclic if and only if every nonzero
vector is hypercyclic for
$A^{-1}$~\cite[Proposition~6]{AnsariKhaniRobatiHedayatian2018}. Strong
hypercyclicity was introduced, under the name of strong topological
transitivity, in~\cite{AnsariKhaniRobatiHedayatian2018}, and studied
in~\cite{AnsariHedayatianKhaniRobati2021}. Ansari, Hedayatian, and
Khani-Robati observed that it was not known whether there are invertible
strongly hypercyclic
operators~\cite[Section~1]{AnsariHedayatianKhaniRobati2021}, and Liu, Xue,
and the author~\cite[Question~1.3]{LWX} asked whether every strongly
hypercyclic operator is weakly mixing. The operator $R^{-1}$ is strongly
hypercyclic and not weakly mixing, and so it answers both questions.

On the other hand, not every nonzero vector is hypercyclic for $R^{-1}$: this
operator has a nontrivial closed invariant subset~\cite[Remark~7.3]{W1}. So
the inverse of an invertible operator all of whose nonzero vectors are
hypercyclic need not have this property. This answers a question of Jung, Ko,
and Pearcy~\cite[Problem~4.7]{JungKoPearcy2005}, and it leaves open whether
the inverse can have the property at all. In other words, is there an
invertible operator such that every nonzero vector is hypercyclic for it and
for its inverse?

The spectrum of such an operator is very restricted. Jung, Ko, and Pearcy
proved that an operator on a Hilbert space all of whose nonzero vectors are
hypercyclic has spectral radius $1$~\cite[Theorem~2.1]{JungKoPearcy2005}. So
if every nonzero vector is hypercyclic for an invertible operator $A$ on a
Hilbert space and for $A^{-1}$, then $A$ and $A^{-1}$ have spectral radius
$1$, and the spectrum of $A$ is contained in the unit circle; as noted
in~\cite[p.~339]{JungKoPearcy2005}, the condition on $A^{-1}$ alone implies
that the spectrum of $A$ does not meet the open unit disc. The condition on
$A$ alone does not force the spectrum into the unit circle, which answers
another question of theirs~\cite[Problem~4.9]{JungKoPearcy2005}: the spectrum
of the operators of~\cite{BCNR} is the closed unit disc, and the spectrum of
$R$ contains a point of the open unit disc~\cite[Remark~7.3]{W1}.

In this paper we construct invertible operators on $\ell^2$ such that every
nonzero vector is hypercyclic for them and for their inverses. Their spectrum
is as small as it can be, a single point. They are of the form
$e^T=\sum_{k\ge0}T^k/k!$ with a quasinilpotent operator $T$; here an operator
$T$ on $X$ is called \emph{quasinilpotent} if $0$ is the only point of its
spectrum, that is, if $\norm{T^n}^{1/n}\to0$ as $n\to\infty$. (By the
holomorphic functional calculus, every operator with spectrum $\{1\}$ is of
this form.) Every nonzero vector is hypercyclic for the adjoints of our
operators as well, and our operators, like $R$, are not weakly mixing.

\begin{theorem}\label{thm:main}
Let $0<\theta\le1$. There are a quasinilpotent operator $T$ on $\ell^2$
with $\norm T\le\theta$ and a bounded bilinear form $\beta\ne0$ on
$\ell^2$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item every nonzero vector of $\ell^2$ is hypercyclic for $e^T$, $e^{-T}$,
 $(e^T)^*$, and $(e^{-T})^*$;
\item $\beta(Tx,y)=\beta(x,Ty)$ for all $x,y\in\ell^2$.
\end{enumerate}
Consequently $e^T$ is invertible with spectrum $\{1\}$, $e^T$ and $e^{-T}$
are strongly hypercyclic, neither $e^T\oplus e^T$ nor
$e^{-T}\oplus e^{-T}$ has a cyclic vector, and neither $e^T$ nor $e^{-T}$
is weakly mixing or satisfies the Hypercyclicity Criterion.
\end{theorem}

By (i), none of the four operators $e^T$, $e^{-T}$, $(e^T)^*$, and
$(e^{-T})^*$ has a nontrivial closed invariant subset. So the inverse of an
invertible operator all of whose nonzero vectors are hypercyclic may or may
not have this property: the inverse of $e^T$ has it, and that of $R$ does not.
Moreover, $e^T$ answers by itself the three questions on weak mixing and on
strong hypercyclicity which we recalled above, and for which~\cite{W1} needs
both $R$ and $R^{-1}$. The same is true of $e^{-T}$.

The form $\beta$ of (ii) is what excludes weak mixing, as in~\cite{W1}. A
bounded bilinear form $b$ on a Banach space $X$ is called \emph{balanced} for
an operator $A$ on $X$ if
\[
 b(Ax,y)=b(x,Ay)\qquad\text{for all }x,y\in X ;
\]
in the terminology of Shkarin~\cite{Shkarin2008}, $A$ is then
\emph{$b$-symmetric}. If $A$ has a nonzero balanced form, then $A\oplus A$ has
no cyclic vector~\cite[Proposition~13.14]{Shkarin2008}, and $A$ is not weakly
mixing (Lemma~\ref{lem:balanced}). By (ii) the form $\beta$ is balanced for
$T$, and therefore also for $e^T$ and for $e^{-T}$.

Since $T$ is quasinilpotent, so is $e^T-I$, and
\[
 \norm{e^T-I}\le e^\theta-1\le2\theta .
\]
So the operators $e^T$ of Theorem~\ref{thm:main} are perturbations of the
identity by quasinilpotent operators, and they exist in every norm
neighborhood of the identity. Every point $\lambda$ of the unit circle can
take the place of the point $1$: every nonzero vector is hypercyclic for
$\lambda e^T$ and for its inverse as well (Remark~\ref{rem:exp}(2)).

Hypercyclic operators with spectrum $\{1\}$ are also the subject of two
questions of Shkarin. In~\cite[Problem~13.17]{Shkarin2008} he asked whether
$A\oplus A$ is hypercyclic for every hypercyclic operator $A$ with spectrum
$\{1\}$ on a complex Banach space. It need not be:
in~\cite[Corollary~1.5]{ShkarinChaotic} he constructed a hypercyclic operator
$A$ with spectrum $\{1\}$ such that $A\oplus A$ has no cyclic vector. That
operator acts on a Banach space which is constructed together with it, a
Banach algebra, and he asked whether there is such an operator on every
separable infinite-dimensional Banach space, and in particular on
$\ell^2$~\cite[Question~6.3]{ShkarinChaotic}; for Hilbert space, see
also~\cite[Question~2.1]{Grivaux2017}. The operator $e^T$ of
Theorem~\ref{thm:main} is such an operator on $\ell^2$.

\subsection{Outline of the proof}\label{subsec:outline}

As in~\cite{BCNR} and in~\cite{W1}, the operator $T$ is the limit of a
\emph{tower}: a sequence of nilpotent operators $t_n$ on finite-dimensional
Hilbert spaces $K_n$, where each $K_{n+1}$ contains a copy of $K_n$ on which
$t_{n+1}$ acts almost as $t_n$ acts on $K_n$. A tower has levels of two
kinds. The \emph{separation levels} make every nonzero vector cyclic for $T$
and for $T^*$. The \emph{conversion levels} make certain powers of an
operator $h(T)$ converge pointwise to $q(T)$, and their adjoints to $q(T)^*$,
for every polynomial $q$ in a dense set; then the closure of every orbit of
$h(T)$ is invariant under all polynomials in $T$, and a nonzero vector, being
cyclic for $T$, is hypercyclic for $h(T)$. In~\cite{BCNR} the function $h$ is
$h(z)=z$, and in~\cite{W1} it is the affine function for which $h(T)=R$. Here
it is $e^z$ at some conversion levels and $e^{-z}$ at the others. By the
uniform boundedness principle, there can be limits of this kind only if the
spectral radius of $h(T)$ is at most $1$. This is so for $e^T$ and for
$e^{-T}$ if $T$ is quasinilpotent, whereas the spectral radius of $R^{-1}$ is
larger than $1$~\cite[Remark~7.3]{W1}.

The balanced form of $T$ comes from the tower as well. Suppose that every
$K_n$ carries a bilinear form $\beta_n$ which is balanced for $t_n$, that the
norms of these forms are bounded, and that $\beta_{n+1}$ agrees with $\beta_n$
on the copy of $K_n$ in $K_{n+1}$, up to errors whose sum is small. Then the
forms $\beta_n$ converge to a nonzero bounded form on $\ell^2$ which is
balanced for $T$ (Lemma~\ref{lem:limitform}). So at every level there are two
tasks: to construct $K_{n+1}$ and $t_{n+1}$, and to carry a balanced form
from $K_n$ to $K_{n+1}$ with almost the same norm.

The towers of~\cite{BCNR,W1} rest on estimates for polynomials of bounded
degree. These do not suit the powers of $e^T$ and of $e^{-T}$, which are not
polynomials in $T$. We therefore start again from the coupled-block
construction~\cite{ClaudeISP}, in the form which it has
in~\cite{BadeaHexagon,BadeaQuasinilpotent}. There $t_{n+1}$ is a
perturbation, small in norm, of an operator which repeats $t_n$ on several
orthogonal copies of $K_n$; but there are no conversion levels. We define
\emph{towers of norm type}, in which $t_{n+1}$ is close in norm to the image
of $t_n$ under a $*$-homomorphism, and which have levels of both kinds
(Definition~\ref{def:normtower}). The limit operator $T$ of such a tower is a
limit in norm of nilpotent operators $\hat t_n$ on $\ell^2$ which act on the
copy of $K_n$ in $\ell^2$ as $t_n$ acts on $K_n$, and
\[
 \norm{h(\hat t_n)}=\norm{h(t_n)}\qquad\text{for every entire function }h .
\]
So the norms of the operators $e^{cT}$ and $e^{-cT}$ are controlled in the
same way, by operators on the spaces $K_n$, and $T$ is quasinilpotent if the
perturbations decrease fast enough (Theorem~\ref{thm:normtower}).

The separation levels come from the \emph{coupled-block step}
of~\cite{ClaudeISP}. It passes from $K_n$ to an orthogonal sum of copies of
$K_n$, the \emph{slots}, and $K_n$ is embedded in this sum diagonally with
respect to the first and the last slot. As it stands, the step has the defect
which the separation step of~\cite{BCNR} has: every bilinear form on
$K_{n+1}$ which is balanced for $t_{n+1}$ vanishes on the second of these two
copies of $K_n$, and the limit operator of a tower built with this step has
no nonzero balanced form (Section~\ref{subsec:notail}). In~\cite{W1} the
separation step of~\cite{BCNR} was repaired by a small third copy. Here we add
further slots after the second copy, the \emph{tail}, and we make the weights
which link one slot to the next smaller before the tail than in it. The step
with a tail keeps the three properties on which the separation levels rest,
and if the tail is long enough and the weights before it are small enough, a
balanced form can be carried from $K_n$ to $K_{n+1}$ with almost the same norm
(Section~\ref{sec:step}).

The conversion levels come from the \emph{exponential conversion step}, which
is new. For a nilpotent operator $t$ of norm at most $1$ which acts on a
finite-dimensional space $K$ and has a cyclic vector, a polynomial $q$ with
$q(0)\ne0$, and a sign $\sigma\in\{1,-1\}$, it provides a nilpotent operator
$S$ on a larger space $E$ and an integer $c\ge1$ such that $S$ is close in
norm to one copy of $t$ and a zero operator, the operator $e^{\sigma cS}$
acts on the copy of $K$ in $E$ almost as $q(t)$ acts on $K$, its adjoint acts
there almost as $q(t)^*$, and the norm of $e^{\sigma cS}$ is not much larger
than $\max\{1,\norm{q(t)}\}$. The construction starts from the equation
$e^{\sigma c\zeta}=q(\zeta)$. If $c$ is large, it has $\dim K$ distinct
solutions close to $0$, and they give an operator $S_0$ on $K$, close to $t$
in norm, with $e^{\sigma cS_0}=q(S_0)$. The passage from $S_0$ to a nilpotent
operator on a larger space follows~\cite[Section~6]{W1}, but it needs new
auxiliary operators, because here the norms of exponentials have to be under
control for exponents of both signs. Balanced forms pass through the
exponential conversion step up to an error as small as we wish
(Section~\ref{sec:conversion}).

Section~\ref{sec:forms} contains the facts on nilpotent operators with a
cyclic vector and on balanced forms which are used throughout, and
Section~\ref{sec:towers} the towers of norm type. The two steps are treated in
Sections~\ref{sec:step} and~\ref{sec:conversion}, which can be read
independently of each other; from Section~\ref{sec:towers} they use only the
conventions at its beginning and Sections~\ref{subsec:estimates}
and~\ref{subsec:tower}. In Section~\ref{sec:proof} the steps are assembled into
a tower, and Theorem~\ref{thm:main} is proved. In Section~\ref{sec:remarks},
which the proof does not use, we show in which sense the tail is needed, and
we add a remark on the operators $\lambda e^{sT}$.

\subsection{What is taken from
\texorpdfstring{\cite{BadeaQuasinilpotent}}{Badea's preprint} and from
\texorpdfstring{\cite{W1}}{the first paper}}\label{subsec:sources}

The coupled-block construction is due to~\cite{ClaudeISP}. It has its name
from~\cite{BadeaHexagon}, where it is explained in detail and where it is
shown that the limit operator is quasinilpotent if the perturbations decrease
fast enough~\cite[Theorem~8.3]{BadeaHexagon}. We use the construction in the
form which it has in~\cite{BadeaQuasinilpotent}, in the version
arXiv:2612.11974v1. From this preprint we take two facts on blocks and the
constant $L(t)$ of a block (Section~\ref{subsec:blocks}); the way in which the
levels of a tower are tied in norm, with the operators $\hat t_n$, the passage
from a finite level to the limit operator in the proof that every nonzero
vector is cyclic, and the argument by which the limit operator is
quasinilpotent (Section~\ref{sec:towers}); and the estimates for the
coupled-block step (Section~\ref{subsec:step}). The step itself is taken as it
is in~\cite[Lemma~3.2]{ClaudeISP} and~\cite[Proposition~5.1]{BadeaHexagon},
without the change which is made in~\cite{BadeaQuasinilpotent} for real
operators. It rests on two lemmas, which we quote without proof:
Lemma~\ref{lem:joining} is~\cite[Lemma~2.4]{BadeaQuasinilpotent}, and
Lemma~\ref{lem:factors} is~\cite[Lemma~3.1]{ClaudeISP}
and~\cite[Lemma~4.1]{BadeaHexagon}. The proof that the step with a tail has
the three properties of the coupled-block step
(Proposition~\ref{one:prop:nrs}) follows that
of~\cite[Proposition~3.2(a)--(c)]{BadeaQuasinilpotent}.

The framework of blocks, tests, and towers with separation and conversion
levels is that of~\cite{BCNR}, as it is set up in~\cite{W1}.
From~\cite{W1} we take the facts on balanced forms
(Definition~\ref{def:balanced} and
Lemmas~\ref{lem:balanced}--\ref{lem:limitform}), which we quote without
proof; the hypotheses (N3), (N4), and (N5) of Definition~\ref{def:normtower}
and the proofs that every nonzero vector is cyclic, and then hypercyclic
(Lemmas~\ref{lem:paths} and~\ref{lem:finite} and the proofs of
Theorem~\ref{thm:normtower}(b) and~(d)), which in turn
follow~\cite[Section~5]{BCNR}; and the second and the third stage of the
construction of a conversion step and of its form
(Proposition~\ref{prop:expnil}, Theorem~\ref{thm:expconv}, and
Proposition~\ref{one:prop:convform}).

Unlike the towers of~\cite{BCNR,W1}, ours are tied in norm, and unlike those of
the coupled-block construction, they have conversion levels. So, apart from
the five lemmas which we quote without proof
(Lemmas~\ref{lem:balanced}--\ref{lem:limitform}, \ref{lem:joining},
and~\ref{lem:factors}), the results of these papers do not apply as they
stand, and we give the arguments in full: the proof of
Theorem~\ref{thm:main} uses no other result of these papers. A statement
which is taken from another
paper carries the reference in its heading, with the word ``after'' if it had
to be adapted to the present setting, and where a proof is taken from another
paper, its first sentence says so.

New in this paper are the towers of norm type with conversion levels
(Definition~\ref{def:normtower} and Theorem~\ref{thm:normtower}(a)
and~(c)); the tail of the coupled-block step and the smaller weights before it
(Definition~\ref{one:def:step}), and the forms on this step
(Section~\ref{subsec:step-form}); the exponential conversion step, in
particular Lemmas~\ref{lem:model} and~\ref{lem:lognil} and the form on the
model (Lemma~\ref{one:lem:modelform}), while Lemma~\ref{lem:roots} is the
counterpart of~\cite[Lemma~6.4]{W1}; and the results of
Section~\ref{subsec:notail}.

\section{Blocks and balanced forms}\label{sec:forms}

This section fixes the notation for the finite-dimensional operators from
which everything is built, the \emph{blocks}, and for certain polynomials
which belong to a block, its \emph{tests} (Section~\ref{subsec:blocks});
and it contains what we need about balanced bilinear forms. An operator
with a nonzero balanced form is not weakly mixing
(Lemma~\ref{lem:balanced}); the balanced forms of a block can be described
explicitly (Lemma~\ref{lem:hankel}); and balanced forms on the blocks of a
tower which almost fit together converge to a balanced form of the limit
operator (Lemma~\ref{lem:limitform}). This reduces statement~(ii) of
Theorem~\ref{thm:main} to a problem about a single level, which is solved in
Section~\ref{subsec:step-form} for the separation levels and in
Section~\ref{subsec:conv-form} for the conversion levels, with the help of
Lemma~\ref{lem:formnorm}. Lemmas~\ref{lem:balanced}--\ref{lem:limitform} are
quoted from~\cite{W1} without proof.

Throughout the paper, Hilbert spaces are complex, inner products are linear
in the first variable, and an \emph{operator} on a Banach space is a
bounded linear map. For a polynomial $p(z)=\sum_kp_kz^k$ we write
$\one p=\sum_k\abs{p_k}$, and $p'$ is the derivative of $p$, so that
$\one{p'}=\sum_kk\abs{p_k}$. The zero polynomial has degree $-\infty$. For
an entire function $h(z)=\sum_kh_kz^k$ and an operator $T$ on a Banach
space, $h(T)=\sum_kh_kT^k$.

\subsection{Blocks and tests}\label{subsec:blocks}

A \emph{block} is a triple $(K,t,e)$, where $K$ is a Hilbert space of
finite dimension $d\ge1$, $t$ is a nilpotent operator on $K$, and $e$ is a
cyclic vector for $t$ with $\norm e=1$; thus $e,te,\dots,t^{d-1}e$ is a basis
of $K$ and $t^d=0$. This is the notion of~\cite[Section~2.a]{BCNR}, with $e$
normalized as in~\cite{W1}. (The base of the exponential function always
carries an exponent, as in $e^T$, and will not be confused with the vector
$e$.) The operator $t$ maps each vector of this basis to the next one, and
the last one to $0$: the basis is the Jordan chain generated by $e$. We
call it the \emph{chain} of the block. Let
$\xi_0,\dots,\xi_{d-1}$ be the coordinate functionals of the chain, so that
$x=\sum_{i<d}\xi_i(x)\,t^ie$ for $x\in K$, and put
\[
 \kappa=\sum_{i<d}\norm{\xi_i} .
\]
Then $\kappa\ge1$, because $\xi_0(e)=1$. If a linear map $A$ from $K$ into a
normed space satisfies $\norm{At^ie}\le C$ for all $i<d$, then
$\norm A\le\kappa C$.

In Sections~\ref{subsec:step} and~\ref{subsec:notail} we shall use two facts
about the position of a vector along the
chain~\cite[(2.1) and~(2.2)]{BadeaQuasinilpotent}. First,
\[
 \ker t^k=\ran t^{d-k}\qquad(0\le k\le d),
\]
because both spaces are spanned by the last $k$ vectors of the chain.
Second, every nonzero vector $v\in K$ has an \emph{order}, the number $k<d$
with $v\in\ran t^k\setminus\ran t^{k+1}$, and then
\[
 \{t^jp(t)v:p\in\C[z]\}=\ran t^{k+j}\qquad(j\ge0) .
\]
Indeed, $v=t^kg(t)e$ for a polynomial $g$ with $g(0)\ne0$, and $g(t)$ is
invertible, with an inverse which is a polynomial in $t$.

For a block $(K,t,e)$ of dimension $d$ let
\begin{equation}\label{eq:tests}
 \cT(K,t)=\bigl\{p\in z^2\C[z]:\deg p<d,\ \norm{p(t)}\le1\bigr\} .
\end{equation}
The polynomials in this set are called \emph{tests}. They are the
polynomials with which we shall separate vectors: that every nonzero vector
is cyclic for the limit operator of a tower will follow from lower bounds
for $\re\ip{p(t)v}w$ with tests $p$ of the blocks $(K,t,e)$ of the tower
(Section~\ref{subsec:cyclic}). The factor $z^2$ is there for the sake of the
step of Section~\ref{sec:step}; see the proof of
Proposition~\ref{one:prop:nrs}(c). The set~\eqref{eq:tests} is the
set~\cite[(3.1)]{W1}, which comes from~\cite[Section~5.a]{BCNR}, without the
bound for the coefficient norm $\one p$; the operators $p(t)$ with
$p\in\cT(K,t)$ form the set $\mathcal I_1(t)$
of~\cite[Section~2.a]{BadeaQuasinilpotent}.

The set $\cT(K,t)$ is convex and contains the zero polynomial. Since the
operators $t^2,\dots,t^{d-1}$ are linearly independent,
$p\mapsto\norm{p(t)}$ is a norm on the finite-dimensional space of the
polynomials in $z^2\C[z]$ of degree less than $d$, and $\cT(K,t)$ is its
closed unit ball. So this set is compact, and since $\one{p'}$ depends
continuously on $p$,
\begin{equation}\label{eq:Lt}
 L(t)=\max\Bigl\{1,\ \sup_{p\in\cT(K,t)}\one{p'}\Bigr\}<\infty .
\end{equation}
This is the constant $L(t)$ of~\cite[(2.3)]{BadeaQuasinilpotent}
and~\cite[(3.3)]{BadeaHexagon}. It is a Lipschitz constant for the tests;
see \eqref{eq:testlip} below. Nothing has to be known about its size,
because in the construction of Section~\ref{subsec:construction} the size
of the perturbation made at each level is chosen after the previous blocks.

\subsection{Balanced forms}\label{subsec:balanced}

As in~\cite{W1} and in~\cite{Shkarin2008}, Definition~\ref{def:balanced}
and Lemma~\ref{lem:balanced} are stated for a topological vector space $X$;
we shall apply them to Hilbert spaces only, and the lemma to the operators
$e^T$ and $e^{-T}$ (Section~\ref{subsec:mainproof}). An operator on $X$ is a
continuous linear map, and the definitions of cyclic and hypercyclic
vectors and of topologically transitive and weakly mixing operators in
Section~\ref{sec:intro} make sense for it. A bilinear form
$\beta\colon X\times X\to\C$ is \emph{continuous} if it is jointly
continuous. On a normed space this means that
\[
 \norm\beta=\sup\{\abs{\beta(x,y)}:\norm x\le1,\ \norm y\le1\}<\infty ,
\]
and we then also say that $\beta$ is \emph{bounded}.

\begin{definition}[{\cite[Definition~2.1]{W1}}]\label{def:balanced}
Let $T$ be an operator on a topological vector space $X$. A continuous
bilinear form $\beta$ on $X$ is \emph{balanced for $T$} if
$\beta(Tx,y)=\beta(x,Ty)$ for all $x,y\in X$. Then
$\beta(p(T)x,y)=\beta(x,p(T)y)$ for every polynomial $p$.
\end{definition}

If $X$ is a Banach space and $\beta$ is balanced for $T$, then $\beta$ is
also balanced for $h(T)$ for every entire function $h$, because $h(T)$ is a
limit in norm of polynomials in $T$ and $\beta$ is bounded.

The next lemma says in two ways that an operator with a nonzero balanced
form is not weakly mixing. Part~(a) says that $T\oplus T$ is not
hypercyclic, and does not even have a cyclic vector; this
is~\cite[Proposition~13.14]{Shkarin2008}. Part~(b) says that $T$ is not
weakly mixing. On a separable Banach space (b) follows
from (a), by Birkhoff's transitivity theorem (Section~\ref{sec:intro});
the proof of (b) in~\cite{W1} uses neither completeness nor separability.

\begin{lemma}[{\cite[Lemma~2.2]{W1}}]\label{lem:balanced}
Let $X$ be a Hausdorff topological vector space, let $T$ be an operator on
$X$, and let $\beta\ne0$ be a continuous bilinear form on $X$ which is
balanced for $T$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $T\oplus T$ has no cyclic vector; in particular it is not
 hypercyclic.
\item $T\oplus T$ is not topologically transitive, that is, $T$ is not
 weakly mixing.
\item If $T$ is invertible, then $\beta$ is also balanced for $T^{-1}$.
\end{enumerate}
\end{lemma}

\subsection{Hankel forms on blocks}\label{subsec:hankel}

The next lemma describes the balanced forms
of a block of dimension $d$: such a form is given by $d$ complex numbers,
which can be chosen freely. In Section~\ref{subsec:step-form} we construct
a form on a new block by choosing these numbers, and in
Section~\ref{subsec:conv-form} we start from the numbers of a given form.

\begin{lemma}[{\cite[Lemma~2.3]{W1}}]\label{lem:hankel}
Let $(K,t,e)$ be a block of dimension $d$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $\beta$ is a bilinear form on $K$ balanced for $t$, then
 $\beta(t^ie,t^je)=\psi_{i+j}$ for $0\le i,j<d$, where
 $\psi_m=\beta(e,t^me)$; in particular $\psi_m=0$ for $m\ge d$, and $\beta$
 is symmetric.
\item Conversely, for every $(\psi_0,\dots,\psi_{d-1})\in\C^d$, extended by
 $\psi_m=0$ for $m\ge d$, the formula $\beta(t^ie,t^je)=\psi_{i+j}$
 $(0\le i,j<d)$ defines a bilinear form on $K$ which is balanced for $t$.
\item In the situation of \textup{(b)}, put $\psi(p)=\sum_mp_m\psi_m$ for
 $p=\sum_mp_mz^m\in\C[z]$. Then $\beta(p(t)e,q(t)e)=\psi(pq)$ for all
 polynomials $p$ and $q$.
\end{enumerate}
\end{lemma}

We call $\psi$ the \emph{symbol} of $\beta$, and $\beta$ the \emph{Hankel
form} with symbol $\psi$.

\subsection{From block forms to a form on the limit}\label{subsec:limitform}

The next lemma passes from balanced forms on
finite-dimensional spaces to a balanced form on the limit space. The forms
need to be compatible only up to summable errors. The lemma is applied in
Section~\ref{subsec:mainproof} to the blocks of a tower. Here a sequence of
operators $A_n$ on a Hilbert space $H$ is said to converge \emph{strongly}
to an operator $A$ if $A_nx\to Ax$ in norm for every $x\in H$.

\begin{lemma}[{\cite[Lemma~2.5]{W1}}]\label{lem:limitform}
Let $H$ be a Hilbert space and $T$ an operator on $H$. For $n\ge0$ let
$K_n$ be a finite-dimensional Hilbert space with an operator $t_n$, and let
$V_n\colon K_n\to K_{n+1}$ and $\iota_n\colon K_n\to H$ be isometries with
$\iota_{n+1}V_n=\iota_n$, such that $\bigcup_n\iota_nK_n$ is dense in $H$ and
$\iota_nt_n\iota_n^*\to T$ strongly. Let $\beta_n$ be a bilinear form on $K_n$
balanced for $t_n$, with $M:=\sup_n\norm{\beta_n}<\infty$ and
\begin{equation}\label{eq:almostcompat}
 \abs{\beta_{n+1}(V_nx,V_ny)-\beta_n(x,y)}\le\eps_n\norm x\norm y
 \quad(x,y\in K_n,\ n\ge0),\qquad\sum_{n\ge0}\eps_n<\infty .
\end{equation}
Then there is a unique bounded bilinear form $\beta$ on $H$ with
\begin{equation}\label{eq:limitform}
 \abs{\beta(\iota_nx,\iota_ny)-\beta_n(x,y)}\le\Bigl(\sum_{j\ge n}\eps_j
 \Bigr)\norm x\norm y\qquad\text{for all $n\ge0$ and $x,y\in K_n$.}
\end{equation}
Moreover $\norm\beta\le M$, and $\beta$ is balanced for $T$.
\end{lemma}

In particular, $\beta\ne0$ as soon as
$\abs{\beta_n(x,y)}>\bigl(\sum_{j\ge n}\eps_j\bigr)\norm x\norm y$ for some
$n$ and some $x,y\in K_n$.

\subsection{Norms of forms on orthogonal sums}\label{subsec:formnorm}

The next lemma is a version of the Schur test for bilinear forms. In
Sections~\ref{subsec:step-form} and~\ref{subsec:expconv} the forms are
given on the pairs of summands of an orthogonal sum, and we use the lemma
to estimate their norms.

\begin{lemma}\label{lem:formnorm}
Let $H=\bigoplus_{j\in\Lambda}H_j$ be an orthogonal sum of finitely many
Hilbert spaces, let $\beta$ be a bilinear form on $H$, and let
$m_{jk}\ge0$ $(j,k\in\Lambda)$ be numbers such that
\[
 \abs{\beta(v,w)}\le m_{jk}\norm v\norm w\qquad\text{for all }v\in H_j
 \text{ and }w\in H_k .
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\norm\beta^2\le\bigl(\max_j\sum_km_{jk}\bigr)
 \bigl(\max_k\sum_jm_{jk}\bigr)$.
\item If $m_{jk}=0$ for all $j\ne k$, then $\norm\beta\le\max_jm_{jj}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $v\in H$ let $v_j$ be the component of $v$ in $H_j$, so that
$\norm v^2=\sum_j\norm{v_j}^2$. Let $v,w\in H$. Since
$\beta(v,w)=\sum_{j,k}\beta(v_j,w_k)$,
\[
 \abs{\beta(v,w)}\le\sum_{j,k}m_{jk}\norm{v_j}\norm{w_k} .
\]
(a) By the Cauchy--Schwarz inequality the right-hand side is at most
\[
 \Bigl(\sum_{j,k}m_{jk}\norm{v_j}^2\Bigr)^{1/2}
 \Bigl(\sum_{j,k}m_{jk}\norm{w_k}^2\Bigr)^{1/2}
 \le\Bigl(\max_j\sum_km_{jk}\Bigr)^{1/2}
 \Bigl(\max_k\sum_jm_{jk}\Bigr)^{1/2}\norm v\norm w .
\]
(b) is a special case of (a).
\end{proof}

\section{Towers of norm type}\label{sec:towers}

The operator $T$ of Theorem~\ref{thm:main} will be the limit of nilpotent
operators $t_n$ on finite-dimensional spaces $K_n$, each of which contains a
copy of the previous one. This section says what is required of such a
sequence (Definition~\ref{def:normtower} and the hypothesis of
Theorem~\ref{thm:normtower}(d)), and it derives from these
requirements statement~(i) of Theorem~\ref{thm:main} and a criterion for
$T$ to be quasinilpotent (Theorem~\ref{thm:normtower}). The steps from
$K_n$ to $K_{n+1}$ are constructed in Section~\ref{sec:step} for the
separation levels and in Section~\ref{sec:conversion} for the conversion
levels, and they are assembled in Section~\ref{sec:proof}; here only the
listed properties are used. What the two kinds of levels are for, and why the
levels are tied in norm, is explained in Section~\ref{subsec:outline}.

The framework is that of~\cite[Section~5]{BCNR} and
of~\cite[Section~3]{W1}. But the levels are tied in norm, by
$*$-homomorphisms, as in the towers of the coupled-block construction
(\cite[Section~4]{ClaudeISP}, \cite[Definition~6.1]{BadeaHexagon},
\cite[Section~2.c]{BadeaQuasinilpotent}). There the homomorphism is
$X\mapsto X\otimes I_D$, which repeats $X$ on $D$ orthogonal copies of the
space; the conversion levels need another one.

A sequence of operators $A_j$ on a Hilbert space converges to $A$ in the
\emph{strong-$*$ topology} if $A_j\to A$ and $A_j^*\to A^*$ strongly
(Section~\ref{subsec:limitform}). An index $\pm$ stands for the two signs,
as in~\cite{BCNR}: $W^\pm$ denotes the two operators $W^+$ and $W^-$, a
relation which contains $\pm$ is asserted for both signs, and $\sum_\pm$ is
the sum over the two signs, so that $\sum_\pm a_\pm=a_++a_-$.

\subsection{Two elementary estimates}\label{subsec:estimates}

If two operators are close in norm, then so are their polynomials and their
exponentials. This is how the levels of a tower will be compared, and we
need it in the following form. Let $X$ and $Y$ be operators on a Banach
space. Since
$X^k-Y^k=\sum_{j<k}X^{k-1-j}(X-Y)Y^j$, every polynomial $p=\sum_kp_kz^k$
satisfies
\begin{equation}\label{eq:lip}
 \norm{p(X)-p(Y)}\le\Bigl(\sum_{k\ge1}k\abs{p_k}
 \max\{\norm X,\norm Y\}^{k-1}\Bigr)\norm{X-Y} ;
\end{equation}
if $\norm X\le1$ and $\norm Y\le1$, the factor is at most $\one{p'}$. In the
same way $\norm{X^k-Y^k}\le k\norm{X-Y}(\norm X+\norm{X-Y})^{k-1}$, because
$\norm Y\le\norm X+\norm{X-Y}$, and summing over $k$ with the weights $1/k!$
gives
\begin{equation}\label{eq:exp}
 \norm{e^X-e^Y}\le\norm{X-Y}\,e^{\norm X+\norm{X-Y}} .
\end{equation}
By \eqref{eq:lip} and the definition \eqref{eq:Lt} of $L(t)$, for every
block $(K,t,e)$ and all operators $X$ and $Y$ on a Hilbert space,
\begin{equation}\label{eq:testlip}
 \norm{p(X)-p(Y)}\le L(t)\norm{X-Y}\qquad\text{if }p\in\cT(K,t),\
 \norm X\le1,\text{ and }\norm Y\le1 .
\end{equation}
This is the way in which $L(t)$ is used
in~\cite[(2.5)]{BadeaQuasinilpotent}.

\subsection{The definition}\label{subsec:tower}

We begin with the homomorphisms which tie the levels of a tower. For a
finite-dimensional Hilbert space $K$ let $\mathcal B(K)$ be the
algebra of all operators on $K$. A \emph{$*$-homomorphism} from
$\mathcal B(K)$ to $\mathcal B(K')$ is a linear and multiplicative map
$\Phi$ with $\Phi(X^*)=\Phi(X)^*$ for all $X$; it need not map the identity
to the identity. The examples which we shall use are
$X\mapsto X\otimes I_{D'}$, which repeats $X$ on $D'$ orthogonal copies of
$K$ (Lemma~\ref{lem:seplevel}), and $X\mapsto JXJ^*$ with an isometry
$J\colon K\to K'$ (Lemma~\ref{lem:convlevel}). Every $*$-homomorphism
$\Phi$ is a contraction. Indeed, let $X\in\mathcal B(K)$ and
$s=\norm X^2$. The operator $sI-X^*X$ is positive, so it is $A^2$ for a
selfadjoint operator $A$ on $K$, and
$s\Phi(I)-\Phi(X)^*\Phi(X)=\Phi(A)^2$ is positive, because $\Phi(A)$ is
selfadjoint. Since $\Phi(I)$ is an orthogonal projection, this gives
$\Phi(X)^*\Phi(X)\le s\Phi(I)\le sI$, that is, $\norm{\Phi(X)}\le\norm X$.

\begin{definition}\label{def:normtower}
A \emph{tower of norm type} consists of blocks $(K_n,t_n,e_n)$ of
dimensions $d_n$, one for every \emph{level} $n\ge0$, with
$(K_0,t_0,e_0)=(\C,0,1)$ and $\norm{t_n}\le1$; isometries
$V_n\colon K_n\to K_{n+1}$; $*$-homomorphisms
$\Phi_n\colon\mathcal B(K_n)\to\mathcal B(K_{n+1})$; operators
$W_n^\pm\colon K_{n+1}\to K_n$; numbers $\tau_{n+1}>0$ with
$\sum_{j\ge1}\tau_j\le1$, and $\nu_{n+1}>0$; an infinite set of levels, the
\emph{separation levels}, with numbers $\mu_{n+1}>0$ for the separation
levels $n$; and, for the other levels, the \emph{conversion levels},
polynomials $q_n$, signs $\sigma_n\in\{1,-1\}$, integers $c_n\ge1$, and
numbers $\eta_{n+1}>0$; such that, with $\cT_n=\cT(K_n,t_n)$ and
$\tilde\tau_n=\sum_{j>n}\tau_j$, the following hold for every $n\ge0$.
\begin{enumerate}[label=(N\arabic*),leftmargin=3.2em]
\item $\Phi_n(X)V_n=V_nX$ for every $X\in\mathcal B(K_n)$, and
 $\norm{t_{n+1}-\Phi_n(t_n)}\le\tau_{n+1}$.
\item $d_n\to\infty$ as $n\to\infty$, and $L(t_n)\tilde\tau_n\to0$.
\item $W_n^\pm V_n=I$, and
 $\frac12\bigl(\norm{W_n^+v}^2+\norm{W_n^-v}^2\bigr)\le\norm v^2$ for
 $v\in K_{n+1}$.
\item For all $p_+,p_-\in\cT_n$ there is $g\in\cT_{n+1}$ with
 \[
  \Bigl\lVert g(t_{n+1})-\tfrac12\sum_\pm(W_n^\pm)^*p_\pm(t_n)W_n^\pm
  \Bigr\rVert\le\nu_{n+1} .
 \]
 Moreover $\sum_{j\ge n_0+2}\nu_j\le\mu_{n_0+1}/4$ for every separation
 level $n_0$.
\item If $n$ is a separation level and $v,w\in K_{n+1}$ satisfy
 $\norm v,\norm w\le2$ and $\norm{W_n^-v},\norm{W_n^+w}\ge\frac12$, then
 there is $g\in\cT_{n+1}$ with $\re\ip{g(t_{n+1})v}{w}\ge\mu_{n+1}$.
\item If $n$ is a conversion level, then
 \begin{gather*}
  \max\bigl\{\norm{e^{\sigma_nc_nt_{n+1}}V_n-V_nq_n(t_n)},
   \norm{(e^{\sigma_nc_nt_{n+1}})^*V_n-V_nq_n(t_n)^*}\bigr\}\le\eta_{n+1},\\
  \norm{e^{\sigma_nc_nt_{n+1}}}\le\max\{1,\norm{q_n(t_n)}\}+\eta_{n+1},
  \qquad c_n\,e^{2c_n}\,\tilde\tau_{n+1}\le\eta_{n+1} ,
 \end{gather*}
 and $\eta_{n+1}\to0$ as $n\to\infty$ through the conversion levels.
\end{enumerate}
\end{definition}

Since $V_n$ is an isometry, $d_{n+1}\ge d_n$. No relation between the
cyclic vectors $e_n$ and $e_{n+1}$ is required. We call the numbers
$\tau_{n+1}$ and $\eta_{n+1}$ the \emph{tolerances} of the tower.

Hypotheses (N1)--(N4) concern every level. By (N1), the operator
$\Phi_n(X)$ acts on the copy $V_nK_n$ of $K_n$ as $X$ acts on $K_n$, and
$t_{n+1}$ is within $\tau_{n+1}$, in norm, of $\Phi_n(t_n)$.
The number $\tilde\tau_n$ bounds the sum of the perturbations which are
made after the level $n$, and by (N2) and \eqref{eq:testlip} these
perturbations are negligible for the tests of the level $n$. The
operators $W_n^\pm$ of (N3) are two left inverses of $V_n$, which may be
equal. In (N4), two
tests of the level $n$ are transported to $K_{n+1}$ by $W_n^+$ and by
$W_n^-$, and the average of the two resulting operators is imitated by a
single test of the level $n+1$, with error $\nu_{n+1}$. Hypothesis (N5) is
the one that separates vectors: at a separation level a test pairs $v$ with
$w$ with real part at least $\mu_{n+1}$, as soon as $W_n^-v$ and $W_n^+w$
are not small. The second sentence of (N4) says that the errors made in
(N4) at all later levels are small compared with this number. Finally, (N6)
says that at a conversion level the power of $e^{\sigma_nt_{n+1}}$ with the
exponent $c_n$ acts on $V_nK_n$ almost as $q_n(t_n)$ acts on $K_n$, that its
adjoint acts there almost as $q_n(t_n)^*$, and that its norm is controlled; the
condition on $\tilde\tau_{n+1}$ makes the later levels negligible for this
power.

Three conditions tie a level to all the later ones: the condition on
$L(t_n)\tilde\tau_n$ in (N2), the second sentence of (N4), and the
condition on $\tilde\tau_{n+1}$ in (N6). Each of them bounds errors which
are made at later levels in terms of an earlier part of the tower. So a
tower can be constructed level by level: when the blocks up to the level
$n$ are known, $\tau_{n+1}$ is chosen small enough, and then the block of
the level $n+1$ is constructed. This is done in
Section~\ref{subsec:construction}, where the even levels are the separation
levels and the odd levels the conversion levels.

Hypotheses (N3), (N4), and (N5) are (H3), (H4), and (H5)
of~\cite[Definition~3.3]{W1}, that is, (T3), (T4), and (T5)
of~\cite[Lemma~5.2]{BCNR}, with the tests $\cT(K_n,t_n)$ and with the
separation levels in place of the levels $n\equiv0\pmod3$. Hypothesis (N1)
takes the place of (H1) there, and (N6) that of (H6).

\subsection{The limit operator}\label{subsec:limit}

Fix a tower of norm type. In this subsection we embed the spaces $K_n$ in
$\ell^2$, state the theorem on the limit operator of the tower
(Theorem~\ref{thm:normtower}), and prove its part~(a).

For levels $n\le m$ let
\[
 V_{m,n}=V_{m-1}\cdots V_n\colon K_n\to K_m,\qquad V_{n,n}=I ;
\]
these are isometries. The spaces $K_n$ are embedded in $\ell^2$ as
in~\cite[Section~5.c]{BCNR} and~\cite[Section~3.3]{W1}. Let
$(b_j)_{j\ge1}$ be the standard orthonormal basis of $\ell^2$, and let
$\iota_0$ be a unitary from $K_0$ onto $\spn\{b_1\}$. Given an isometry
$\iota_n\colon K_n\to\ell^2$ with range $\spn\{b_1,\dots,b_{d_n}\}$, define
$\iota_{n+1}$ on $V_nK_n$ by $\iota_{n+1}V_nv=\iota_nv$, and on
$K_{n+1}\ominus V_nK_n$, a space of dimension $d_{n+1}-d_n$, as any unitary
onto $\spn\{b_{d_n+1},\dots,b_{d_{n+1}}\}$. The two parts of $\iota_{n+1}$
are isometric and have orthogonal ranges, so $\iota_{n+1}$ is an isometry.
This gives isometries $\iota_n\colon K_n\to\ell^2$ with
\begin{equation}\label{eq:tw-iota}
 \iota_{n+1}V_n=\iota_n,\qquad\iota_mV_{m,n}=\iota_n\quad(n\le m),\qquad
 \iota_nK_n=\spn\{b_1,\dots,b_{d_n}\} .
\end{equation}
Since $\iota_m^*\iota_m=I$, it follows that $\iota_m^*\iota_n=V_{m,n}$ for
$n\le m$. Let $P_n=\iota_n\iota_n^*$ be the orthogonal projection of
$\ell^2$ onto $\iota_nK_n$. The subspaces $\iota_nK_n$ increase with $n$ and,
by (N2), their union is the space of finitely supported sequences. Hence
$\bigcup_n\iota_nK_n$ is dense in $\ell^2$, and $P_n\to I$ strongly.

\begin{theorem}\label{thm:normtower}
For every tower of norm type, with the isometries
$\iota_n\colon K_n\to\ell^2$ of~\eqref{eq:tw-iota}, the following hold.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The operators $\iota_nt_n\iota_n^*$ converge in the strong-$*$
 topology to an operator $T$ on $\ell^2$ with $\norm T\le1$, the
 \emph{limit operator} of the tower. For every $n$ there is an operator
 $\hat t_n$ on $\ell^2$ with
 \[
  \hat t_n^{\,d_n}=0,\qquad\norm{\hat t_n}\le1,\qquad
  \norm{T-\hat t_n}\le\tilde\tau_n ,
 \]
 and such that for every entire function $h$
 \begin{equation}\label{eq:hat}
  h(\hat t_n)\iota_n=\iota_nh(t_n),\qquad
  h(\hat t_n)^*\iota_n=\iota_nh(t_n)^*,\qquad
  \norm{h(\hat t_n)}=\norm{h(t_n)} .
 \end{equation}
 In particular $T$ is a limit in norm of nilpotent operators, and
 $\norm{T^{d_n}}\le d_n\tilde\tau_n$.
\item Every nonzero vector of $\ell^2$ is cyclic for $T$ and for $T^*$.
\item If $n$ is a conversion level and
 $E_n=e^{\sigma_nc_nT}-q_n(T)$, then
 \begin{gather*}
  \max\{\norm{E_n\iota_n},\norm{E_n^*\iota_n}\}\le2\eta_{n+1}
  +\one{q_n'}\tilde\tau_n,\\
  \norm{e^{\sigma_nc_nT}}\le\max\{1,\norm{q_n(T)}\}+2\eta_{n+1}
  +\one{q_n'}\tilde\tau_n .
 \end{gather*}
\item Suppose that for every $q\in\Qi[z]$ with $q(0)\ne0$ and each
 $\sigma\in\{1,-1\}$ there are infinitely many conversion levels $n$ with
 $(q_n,\sigma_n)=(q,\sigma)$. Then every nonzero vector of $\ell^2$ is
 hypercyclic for $e^T$, for $e^{-T}$, for $(e^T)^*$, and for $(e^{-T})^*$.
\item If $(d_n\tilde\tau_n)^{1/d_n}\to0$ along some sequence of levels,
 then $T$ is quasinilpotent.
\end{enumerate}
\end{theorem}

Part~(b) rests on the separation levels, and parts (c) and~(d) rest on the
conversion levels. Parts (a)--(d) correspond to parts (a)--(d)
of~\cite[Theorem~3.5]{W1}, with powers of $e^T$ and of $e^{-T}$ in place of
powers of an affine function of $T$; those in turn correspond
to~\cite[Propositions~5.3, 5.5, and~5.6]{BCNR} and to the end of the proof
of~\cite[Theorem~A]{BCNR}. The proofs of (b) and (d) follow the proofs given
there. Those of (a) and (c) are different: they
rest on the nilpotent operators $\hat t_n$, which act on $\iota_nK_n$ as
$t_n$ acts on $K_n$ and converge to $T$ in norm. For towers in which every
$\Phi_n$ is of the form $X\mapsto X\otimes I_D$, these operators, the
definition of $T$ as their limit in norm, and the estimate
$\norm{T-\hat t_n}\le\tilde\tau_n$ are those
of~\cite[Section~2.c]{BadeaQuasinilpotent}, and part~(e) is the argument
of~\cite[Lemma~2.3(b)]{BadeaQuasinilpotent}. The proof of (a) extends that
construction to arbitrary $*$-homomorphisms $\Phi_n$, which we need for the
conversion levels. The proofs occupy the rest of this section.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:normtower}(a)}]
We first extend every operator $X$ on $K_n$ to an operator $\widehat X$ on
$\ell^2$ by means of the homomorphisms $\Phi_m$, $m\ge n$; the operator
$\hat t_n$ is obtained from $t_n$ in this way. Then we show that the
operators $\hat t_n$ converge in norm, and that their limit is also the limit
of the operators $\iota_nt_n\iota_n^*$.

For levels $n\le m$ let $\Phi_{m,n}=\Phi_{m-1}\circ\dots\circ\Phi_n$ (the
identity if $m=n$). This is a $*$-homomorphism from $\mathcal B(K_n)$ to
$\mathcal B(K_m)$, hence a contraction, and by (N1) and induction on $m$,
\begin{equation}\label{eq:Phi}
 \Phi_{m,n}(X)V_{m,n}=V_{m,n}X\qquad(X\in\mathcal B(K_n)).
\end{equation}

\emph{The operators $\widehat X$.} Fix $n$ and $X\in\mathcal B(K_n)$. Let
$k\ge n$, $w\in K_k$, and $m\ge k$. Since
$\iota_m^*\iota_k=V_{m,k}$, $\Phi_{m,n}=\Phi_{m,k}\circ\Phi_{k,n}$, and
$\iota_mV_{m,k}=\iota_k$, \eqref{eq:Phi} for the levels $k\le m$ gives
\[
 \iota_m\Phi_{m,n}(X)\iota_m^*\,\iota_kw
 =\iota_m\Phi_{m,k}\bigl(\Phi_{k,n}(X)\bigr)V_{m,k}w
 =\iota_k\Phi_{k,n}(X)w ,
\]
which does not depend on $m$. So the operators
$\iota_m\Phi_{m,n}(X)\iota_m^*$, $m\ge n$, whose norms are at most
$\norm X$, converge on the dense subspace $\bigcup_k\iota_kK_k$, and
therefore strongly on $\ell^2$, to an operator $\widehat X$ with
\begin{equation}\label{eq:amp}
 \norm{\widehat X}\le\norm X,\qquad
 \widehat X\iota_k=\iota_k\Phi_{k,n}(X)\quad(k\ge n).
\end{equation}
The map $X\mapsto\widehat X$ is linear. It is multiplicative, because for
$X,Y\in\mathcal B(K_n)$, $k\ge n$, and $w\in K_k$,
\[
 \widehat X\widehat Y\iota_kw=\widehat X\iota_k\Phi_{k,n}(Y)w
 =\iota_k\Phi_{k,n}(X)\Phi_{k,n}(Y)w=\widehat{XY}\iota_kw .
\]
And $\widehat{X^*}=(\widehat X)^*$, because for $k\ge n$ and
$w,w'\in K_k$
\[
 \ip{\widehat X\iota_kw}{\iota_kw'}=\ip{\Phi_{k,n}(X)w}{w'}
 =\ip w{\Phi_{k,n}(X^*)w'}=\ip{\iota_kw}{\widehat{X^*}\iota_kw'} ,
\]
and the subspaces $\iota_kK_k$, $k\ge n$, increase to a dense subspace of
$\ell^2$.
In particular $\widehat{I_n}$, where $I_n$ is the identity operator on
$K_n$, is an orthogonal projection, and
$\widehat X=\widehat{I_n}\widehat X\widehat{I_n}$ for every
$X\in\mathcal B(K_n)$. By \eqref{eq:amp} with $k=n$,
\begin{equation}\label{eq:amp-n}
 \widehat X\iota_n=\iota_nX\qquad(X\in\mathcal B(K_n)).
\end{equation}

\emph{The operators $\hat t_n$.} Let $\hat t_n$ be the operator
$\widehat X$ for $X=t_n$. Then $\norm{\hat t_n}\le\norm{t_n}\le1$. For
$j\ge1$ the power $\hat t_n^{\,j}$ is the operator $\widehat X$ for
$X=t_n^j$; in particular $\hat t_n^{\,d_n}=0$. Let $h$ be an entire
function. Since $t_n$ is nilpotent, the sums $h(t_n)$ and $h(\hat t_n)$ are
finite, and
\[
 h(\hat t_n)=h(0)(I-\widehat{I_n})+\widehat{h(t_n)} .
\]
The first term vanishes on the range of the projection $\widehat{I_n}$ and
maps its orthogonal complement into itself, and the second term does the
same with the two subspaces exchanged. Hence
$\norm{h(\hat t_n)}\le\max\{\abs{h(0)},\norm{h(t_n)}\}$, by \eqref{eq:amp}.
This maximum is $\norm{h(t_n)}$: since $t_n$ is nilpotent, there is a vector
$u\ne0$ in $K_n$ with $t_nu=0$, and then $h(t_n)u=h(0)u$. By
\eqref{eq:amp-n}, $\widehat{I_n}\iota_n=\iota_n$ and
$h(\hat t_n)\iota_n=\iota_nh(t_n)$, which also shows that
$\norm{h(\hat t_n)}\ge\norm{h(t_n)}$. Taking adjoints in the displayed
formula gives
$h(\hat t_n)^*=\overline{h(0)}(I-\widehat{I_n})+\widehat X$ for
$X=h(t_n)^*$, and therefore $h(\hat t_n)^*\iota_n=\iota_nh(t_n)^*$. This
proves \eqref{eq:hat}.

\emph{The limit operator.} Let $X\in\mathcal B(K_n)$ and
$X'=\Phi_n(X)\in\mathcal B(K_{n+1})$. Since
$\Phi_{k,n}=\Phi_{k,n+1}\circ\Phi_n$ for $k\ge n+1$, \eqref{eq:amp} shows that
$\widehat X\iota_k=\iota_k\Phi_{k,n+1}(X')=\widehat{X'}\iota_k$ for these $k$,
and so $\widehat X=\widehat{X'}$, because $\bigcup_k\iota_kK_k$ is dense. For
$X=t_n$ this says that $\hat t_{n+1}-\hat t_n$ is the extension to $\ell^2$ of
the operator $t_{n+1}-\Phi_n(t_n)$ on $K_{n+1}$. By \eqref{eq:amp} and (N1),
$\norm{\hat t_{n+1}-\hat t_n}\le\tau_{n+1}$. Since $\sum_j\tau_j<\infty$, the
operators $\hat t_n$ converge in norm to an operator $T$, and
$\norm T\le1$ and $\norm{T-\hat t_n}\le\sum_{j>n}\tau_j=\tilde\tau_n$.

By \eqref{eq:amp-n} for $X=t_n$ and for $X=t_n^*$,
\[
 \iota_nt_n\iota_n^*=\hat t_nP_n\qquad\text{and}\qquad
 (\iota_nt_n\iota_n^*)^*=\iota_nt_n^*\iota_n^*=\hat t_n^{\,*}P_n .
\]
Since $\hat t_n\to T$ and $\hat t_n^{\,*}\to T^*$ in norm and $P_n\to I$
strongly, the operators $\iota_nt_n\iota_n^*$ converge to $T$ in the
strong-$*$ topology. Finally
$\norm{T^{d_n}}=\norm{T^{d_n}-\hat t_n^{\,d_n}}\le d_n\tilde\tau_n$, by
\eqref{eq:lip} for $p=z^{d_n}$.
\end{proof}

\subsection{Cyclic vectors}\label{subsec:cyclic}

In this subsection we prove Theorem~\ref{thm:normtower}(b). It is enough to
find, for all unit vectors $x,y\in\ell^2$, a polynomial $p$ with
$\re\ip{p(T)x}y>0$. We look for it among the tests of a level $N$ which is
so high that $x$ and $y$ are very close to $\iota_NK_N$ and $p(t_N)$ is a
good substitute for $p(T)$. The difficulty is that we need a lower bound for
$\re\ip{p(t_N)\iota_N^*x}{\iota_N^*y}$ which does not become small as $N$
grows. Such a bound comes from a separation level $n_0$ which is fixed
before $N$; it only has to be so high that $x$ and $y$ are within
$\frac18$ of $\iota_{n_0}K_{n_0}$. Hypothesis (N5) provides tests of the
level $n_0+1$ which pair certain vectors of $K_{n_0+1}$ with real part at
least $\mu_{n_0+1}$. To use them at the level $N$ we pull the vectors of
$K_N$ back to $K_{n_0+1}$ along all sequences of signs, that is, by all
products of the operators $W_j^+$ and $W_j^-$, $n_0<j<N$, and we average
over these sequences. For at least half of the sequences (N5) applies, and
by (N4) the tests which it gives can be replaced by a single test of the
level $N$, with an error which is small compared with $\mu_{n_0+1}$.

For operators $A_+,A_-$ on $K_n$ put
\[
 \Cavg_n(A_+,A_-)=\frac12\sum_\pm(W_n^\pm)^*A_\pm W_n^\pm ,
\]
an operator on $K_{n+1}$; it is the operator that occurs in (N4). The map
$\Cavg_n$ is linear, and
\begin{equation}\label{eq:tw-contraction}
 \norm{\Cavg_n(A_+,A_-)}\le\max\{\norm{A_+},\norm{A_-}\} .
\end{equation}
Indeed, for $v,w\in K_{n+1}$ the Cauchy--Schwarz inequality and (N3) give
\[
 \abs{\ip{\Cavg_n(A_+,A_-)v}{w}}
 \le\frac12\sum_\pm\norm{A_\pm}\norm{W_n^\pm v}\norm{W_n^\pm w}
 \le\max\{\norm{A_+},\norm{A_-}\}\norm v\norm w .
\]

\begin{lemma}[averaging over sequences of signs; after
 {\cite[Lemma~5.4]{BCNR}}]\label{lem:paths}
Let $n_1\le N$ be levels of a tower of norm type. For a sequence of signs
$\omega=(\omega_{n_1},\dots,\omega_{N-1})\in\{+,-\}^{N-n_1}$ put
\[
 W_\omega=W_{n_1}^{\omega_{n_1}}\cdots W_{N-1}^{\omega_{N-1}}
 \colon K_N\to K_{n_1}
\]
\textup{(}the identity if $N=n_1$\textup{)}, and write $\Eavg$ for the average
over the $2^{N-n_1}$ sequences $\omega$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $W_\omega V_{N,n_1}=I$ for every $\omega$, and
 $\Eavg\norm{W_\omega u}^2\le\norm u^2$ for every $u\in K_N$.
\item For every family $(p_\omega)_\omega$ of tests in $\cT_{n_1}$ there is a
 test $p\in\cT_N$ with
 \[
  \Bigl\lVert p(t_N)-\Eavg\bigl[W_\omega^*\,p_\omega(t_{n_1})\,W_\omega\bigr]
  \Bigr\rVert\le\sum_{j=n_1+1}^N\nu_j .
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
The proof is that of~\cite[Lemma~5.4]{BCNR}, in the form which it has
in~\cite[Lemma~3.6]{W1}. It uses (N3) and the first sentence of
(N4). We argue by
induction on $N\ge n_1$. For $N=n_1$ there is only the empty sequence, and
$W_\omega=I$; so (a) is clear, and $p=p_\omega$ satisfies (b) with error $0$.

Suppose that the lemma holds for $N$. A sequence of signs of length
$N+1-n_1$ is a pair $(\omega,\sigma)$, where $\omega$ is as above and the sign
$\sigma=\omega_N$ is its last entry, and $W_{(\omega,\sigma)}=W_\omega
W_N^\sigma$. We write $\Eavg_\omega$ for the average over the sequences
$\omega$ of length $N-n_1$.

(a) By (N3) and the induction hypothesis,
$W_{(\omega,\sigma)}V_{N+1,n_1}=W_\omega W_N^\sigma V_NV_{N,n_1}=W_\omega
V_{N,n_1}=I$. For $u\in K_{N+1}$, the induction hypothesis, applied to the
two vectors $W_N^\pm u\in K_N$, and then (N3) give
\[
 \Eavg\norm{W_{(\omega,\sigma)}u}^2
 =\frac12\sum_{\sigma=\pm}\Eavg_\omega\norm{W_\omega W_N^\sigma u}^2
 \le\frac12\sum_{\sigma=\pm}\norm{W_N^\sigma u}^2\le\norm u^2 .
\]

(b) Let $(p_{(\omega,\sigma)})$ be a family of tests in $\cT_{n_1}$. For each of
the two signs $\sigma$ put
$C^\sigma=\Eavg_\omega\bigl[W_\omega^*
\,p_{(\omega,\sigma)}(t_{n_1})\,W_\omega\bigr]$,
an operator on $K_N$. By the induction hypothesis there are $p^+,p^-\in\cT_N$
with $\norm{p^\sigma(t_N)-C^\sigma}\le\sum_{j=n_1+1}^N\nu_j$. Since
$W_{(\omega,\sigma)}^*=(W_N^\sigma)^*W_\omega^*$,
\[
 \Eavg\bigl[W_{(\omega,\sigma)}^*
 \,p_{(\omega,\sigma)}(t_{n_1})\,W_{(\omega,\sigma)}\bigr]
 =\frac12\sum_{\sigma=\pm}(W_N^\sigma)^*C^\sigma W_N^\sigma=\Cavg_N(C^+,C^-) .
\]
By (N4) at the level $N$ there is $p\in\cT_{N+1}$ with
$\norm{p(t_{N+1})-\Cavg_N(p^+(t_N),p^-(t_N))}\le\nu_{N+1}$, and by
\eqref{eq:tw-contraction} and the linearity of $\Cavg_N$,
\[
 \norm{\Cavg_N(p^+(t_N),p^-(t_N))-\Cavg_N(C^+,C^-)}
 \le\max_{\sigma=\pm}\norm{p^\sigma(t_N)-C^\sigma}\le\sum_{j=n_1+1}^N\nu_j .
\]
The triangle inequality gives (b) for $N+1$.
\end{proof}

The next lemma is the part of the argument which takes place at finite
levels. It applies with $\mu=\mu_{n_0+1}$ whenever $n_0$ is a separation
level, by (N5) and the second sentence of (N4). What matters is that the
lower bound $\mu/4$ does not depend on $N$.

\begin{lemma}\label{lem:finite}
Let $n_0<N$ be levels of a tower of norm type, and let $\mu>0$ be such that
$\sum_{j=n_0+2}^N\nu_j\le\mu/4$ and such that the assertion of
\textup{(N5)} holds at the level $n_0$ with $\mu$ in place of
$\mu_{n_0+1}$: for all $v',w'\in K_{n_0+1}$ with $\norm{v'},\norm{w'}\le2$
and $\norm{W_{n_0}^-v'},\norm{W_{n_0}^+w'}\ge\frac12$ there is
$g\in\cT_{n_0+1}$ with $\re\ip{g(t_{n_0+1})v'}{w'}\ge\mu$. Let
$a,a'\in K_{n_0}$ with $\frac78\le\norm a,\norm{a'}\le1$, and let
$v,w\in K_N$ with $\norm v,\norm w\le1$ and
\[
 \norm{v-V_{N,n_0}a}\le\tfrac18,\qquad\norm{w-V_{N,n_0}a'}\le\tfrac18 .
\]
Then there is $p\in\cT_N$ with $\re\ip{p(t_N)v}{w}\ge\mu/4$.
\end{lemma}

\begin{proof}
The two steps of the proof are those with the same names in the proof
of~\cite[Proposition~3.7]{W1}, which follows that
of~\cite[Proposition~5.5]{BCNR}. Apart from the hypothesis on $\mu$, the
proof uses only Lemma~\ref{lem:paths} and (N3).

\emph{Sequences of signs.} Let $W_\omega\colon K_N\to K_{n_0+1}$ and $\Eavg$ be
as in Lemma~\ref{lem:paths} with $n_1=n_0+1$. By Lemma~\ref{lem:paths}(a),
$W_\omega V_{N,n_0}=W_\omega V_{N,n_0+1}V_{n_0}=V_{n_0}$ and
$\Eavg\norm{W_\omega u}^2\le\norm u^2$ for $u\in K_N$. Hence
\[
 \Eavg\norm{W_\omega v-V_{n_0}a}^2=\Eavg\norm{W_\omega(v-V_{N,n_0}a)}^2
 \le\norm{v-V_{N,n_0}a}^2\le\tfrac1{64},
\]
so that $\norm{W_\omega v-V_{n_0}a}\ge\frac14$ for at most a quarter of
the sequences $\omega$. The same holds for $w$ and $a'$. Call $\omega$
\emph{good} if $\norm{W_\omega v-V_{n_0}a}<\frac14$ and
$\norm{W_\omega w-V_{n_0}a'}<\frac14$. At least half of the sequences are
good.

Let $\omega$ be good. Then $\norm{W_\omega v}\le\frac54$ and
$\norm{W_\omega w}\le\frac54$. By (N3), $\norm{W_{n_0}^\pm}\le\sqrt2$ and
$W_{n_0}^\pm V_{n_0}=I$. Hence
$W_{n_0}^-W_\omega v=a+W_{n_0}^-(W_\omega v-V_{n_0}a)$, and
\[
 \norm{W_{n_0}^-W_\omega v}\ge\norm{a}-\tfrac{\sqrt2}4
 \ge\tfrac78-\tfrac{\sqrt2}4>\tfrac12 .
\]
In the same way $\norm{W_{n_0}^+W_\omega w}>\frac12$. By the hypothesis on
$\mu$, applied to the vectors $W_\omega v$ and $W_\omega w$ of $K_{n_0+1}$,
there is $p_\omega\in\cT_{n_0+1}$ with
\[
 \re\ip{p_\omega(t_{n_0+1})W_\omega v}{W_\omega w}\ge\mu .
\]
For the sequences $\omega$ which are not good let $p_\omega=0$. The
operator $C=\Eavg\bigl[W_\omega^*\,p_\omega(t_{n_0+1})\,W_\omega\bigr]$ on
$K_N$ satisfies
\[
 \re\ip{Cv}{w}=\Eavg\,\re\ip{p_\omega(t_{n_0+1})W_\omega v}{W_\omega w}
 \ge\frac\mu2,
\]
because at least half of the sequences are good, each good sequence
contributes at least $\mu$, and the other sequences contribute $0$.

\emph{One test for all sequences.} By Lemma~\ref{lem:paths}(b) with
$n_1=n_0+1$, applied to the family $(p_\omega)$, there is $p\in\cT_N$ with
\[
 \norm{p(t_N)-C}\le\sum_{j=n_0+2}^N\nu_j\le\frac\mu4 .
\]
Since $\norm v,\norm w\le1$, it follows that
$\re\ip{p(t_N)v}{w}\ge\mu/4$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:normtower}(b)}]
The proof follows that of~\cite[Proposition~5.5]{BCNR}, in the form which it
has in~\cite[Proposition~3.7]{W1}; the passage from a finite
level to the limit operator is that
of~\cite[Lemma~2.3(a)]{BadeaQuasinilpotent}. We show first that for all unit
vectors $x,y\in\ell^2$ there is a
polynomial $p$ with $\re\ip{p(T)x}{y}>0$. The order of the choices is: the
vectors $x$ and $y$, a separation level $n_0$, which gives the number
$\mu=\mu_{n_0+1}$, and then a level $N$.

\emph{A coarse level.} Since $P_n\to I$ strongly and there are infinitely
many separation levels, there is a separation level $n_0$ with
$\norm{(I-P_{n_0})x}\le\frac18$ and $\norm{(I-P_{n_0})y}\le\frac18$. Put
$\mu=\mu_{n_0+1}$. This number is fixed from now on. Let
$a=\iota_{n_0}^*x$ and $a'=\iota_{n_0}^*y$; then
$\frac78\le\norm{a},\norm{a'}\le1$. For $N\ge n_0+1$ let $v=\iota_N^*x$
and $w=\iota_N^*y$. These vectors depend on $N$, and $\norm v,\norm w\le1$.
Since $\iota_N^*P_{n_0}x=\iota_N^*\iota_{n_0}a=V_{N,n_0}a$,
\[
 \norm{v-V_{N,n_0}a}=\norm{\iota_N^*(I-P_{n_0})x}\le\tfrac18,\qquad
 \norm{w-V_{N,n_0}a'}\le\tfrac18 .
\]
By (N5) at the level $n_0$ and the second sentence of (N4),
Lemma~\ref{lem:finite} applies. So for every $N\ge n_0+1$ there is
$p_N\in\cT_N$ with
\[
 \re\ip{p_N(t_N)v}{w}\ge\frac\mu4 .
\]

\emph{Passage to $T$.} Let $\delta_N=L(t_N)\tilde\tau_N$. By
\eqref{eq:testlip}, applied to the operators $T$ and $\hat t_N$ on $\ell^2$,
and by part~(a),
\[
 \norm{p_N(T)-p_N(\hat t_N)}\le L(t_N)\norm{T-\hat t_N}\le\delta_N ,
 \qquad p_N(\hat t_N)\iota_N=\iota_Np_N(t_N),
\]
and $\norm{p_N(\hat t_N)}=\norm{p_N(t_N)}\le1$, because $p_N$ is a test; so
$\norm{p_N(T)}\le1+\delta_N$. Now $P_Nx=\iota_Nv$ and $P_Ny=\iota_Nw$,
and $\ip{p_N(t_N)v}{w}=\ip{\iota_Np_N(t_N)v}{P_Ny}$ because $\iota_N$ is an
isometry. Therefore
\begin{align*}
 \ip{p_N(T)x}{y}-\ip{p_N(t_N)v}{w}
 &=\ip{p_N(T)x}{y-P_Ny}+\ip{p_N(T)(x-P_Nx)}{P_Ny}\\
 &\quad+\ip{\bigl(p_N(T)\iota_N-\iota_Np_N(t_N)\bigr)v}{P_Ny},
\end{align*}
and so
\[
 \re\ip{p_N(T)x}{y}\ge\frac\mu4
 -(1+\delta_N)\bigl(\norm{(I-P_N)x}+\norm{(I-P_N)y}\bigr)-\delta_N .
\]
The number $\mu$ was fixed before $N$, while $P_N\to I$ strongly and
$\delta_N\to0$ by (N2). So the right-hand side is positive for large $N$,
and then $p=p_N$ is as required.

\emph{Cyclic vectors.} Let $x\ne0$, and let $M$ be the closure of
$\{p(T)x:p\in\C[z]\}$, a closed subspace of $\ell^2$. If $M\ne\ell^2$, there
is a unit vector $y$ orthogonal to $M$, and $\ip{p(T)x}{y}=0$ for every
polynomial $p$. This contradicts what was just shown, applied to
$x/\norm x$ and $y$. Hence $x$ is cyclic for $T$. For $T^*$, note that
$\ip{p(T)^*x}{y}$ is the complex conjugate of $\ip{p(T)y}{x}$. So the first
part of the proof, applied to the pair $(y,x)$, gives for all unit vectors
$x,y$ a polynomial $p$ with $\re\ip{p(T)^*x}{y}>0$. The operators $p(T)^*$,
$p\in\C[z]$, are the polynomials in $T^*$, and the argument just given
shows that every nonzero vector is cyclic for $T^*$.
\end{proof}

\subsection{The conversion levels}\label{subsec:convlevels}

It remains to prove parts (c), (d), and~(e) of
Theorem~\ref{thm:normtower}. Part~(c) carries the estimates of (N6) from
$t_{n+1}$ over to $T$: by \eqref{eq:exp} and the last inequality in (N6)
the operators $e^{\sigma_nc_nT}$ and $e^{\sigma_nc_n\hat t_{n+1}}$ are
close in norm, and \eqref{eq:hat} describes the second one. Then (d)
follows from (b) and~(c), and (e) follows from~(a).

\begin{proof}[Proof of Theorem~\textup{\ref{thm:normtower}(c)}]
Let $n$ be a conversion level, and write $\sigma=\sigma_n$, $c=c_n$, and
$q=q_n$. By \eqref{eq:exp} for the operators $\sigma cT$ and
$\sigma c\hat t_{n+1}$, by part~(a), $\tilde\tau_{n+1}\le1$, and (N6),
\begin{equation}\label{eq:c1}
 \norm{e^{\sigma cT}-e^{\sigma c\hat t_{n+1}}}
 \le c\,\tilde\tau_{n+1}\,e^{c(1+\tilde\tau_{n+1})}
 \le c\,e^{2c}\,\tilde\tau_{n+1}\le\eta_{n+1} .
\end{equation}
Using $\iota_n=\iota_{n+1}V_n$ and \eqref{eq:hat} at the levels $n+1$
(for the entire function $e^{\sigma cz}$) and $n$ (for $q$), we write
\begin{align*}
 E_n\iota_n
 &=\bigl(e^{\sigma cT}-e^{\sigma c\hat t_{n+1}}\bigr)\iota_n
  +\iota_{n+1}\bigl(e^{\sigma ct_{n+1}}V_n-V_nq(t_n)\bigr)
  +\bigl(q(\hat t_n)-q(T)\bigr)\iota_n .
\end{align*}
The three terms have norms at most $\eta_{n+1}$, by \eqref{eq:c1};
$\eta_{n+1}$, by (N6); and $\one{q'}\tilde\tau_n$, by \eqref{eq:lip} for
the operators $\hat t_n$ and $T$, of norm at most $1$, and by part~(a). In
the same way
\begin{align*}
 E_n^*\iota_n
 &=\bigl(e^{\sigma cT}-e^{\sigma c\hat t_{n+1}}\bigr)^*\iota_n
  +\iota_{n+1}\bigl((e^{\sigma ct_{n+1}})^*V_n-V_nq(t_n)^*\bigr)
  +\bigl(q(\hat t_n)-q(T)\bigr)^*\iota_n ,
\end{align*}
by the adjoint half of \eqref{eq:hat}, and the adjoint half of (N6) bounds
the three terms by the same numbers. For the norm, by
\eqref{eq:c1}, \eqref{eq:hat}, and (N6),
\[
 \norm{e^{\sigma cT}}\le\norm{e^{\sigma c\hat t_{n+1}}}+\eta_{n+1}
 =\norm{e^{\sigma ct_{n+1}}}+\eta_{n+1}
 \le\max\{1,\norm{q(t_n)}\}+2\eta_{n+1},
\]
and $\norm{q(t_n)}=\norm{q(\hat t_n)}\le\norm{q(T)}+\one{q'}\tilde\tau_n$, by
\eqref{eq:hat} and the bound for the third term above.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:normtower}(d)}]
The argument is that of the proof of~\cite[Theorem~3.5(d)]{W1}, which is
that of the end of the proof of~\cite[Theorem~A]{BCNR}. Fix $q\in\Qi[z]$
with $q(0)\ne0$ and $\sigma\in\{1,-1\}$. We show first that $q(T)$ is a limit
of powers of $e^{\sigma T}$ in the strong-$*$ topology. Then the closure of
the orbit of a nonzero vector $x$ under $e^{\sigma T}$ contains $p(T)x$ for
every polynomial $p$, and part~(b) applies.

Let $n_1<n_2<\cdots$ be the conversion levels $n$ with
$(q_n,\sigma_n)=(q,\sigma)$; by hypothesis there are infinitely many. Let
$x\in\bigcup_m\iota_mK_m$. Then
$x\in\iota_{n_j}K_{n_j}$ for all large $j$, and for these $j$ part~(c)
gives
\[
 \max\bigl\{\norm{E_{n_j}x},\norm{E_{n_j}^*x}\bigr\}
 \le\bigl(2\eta_{n_j+1}+\one{q'}\tilde\tau_{n_j}\bigr)\norm x ,
 \qquad E_{n_j}=e^{\sigma c_{n_j}T}-q(T) .
\]
The right-hand side tends to $0$ as $j\to\infty$, by (N6) and because
$\tilde\tau_n\to0$. By the second estimate of part~(c), the norms
$\norm{(e^{\sigma c_{n_j}T})^*}=\norm{e^{\sigma c_{n_j}T}}$ are bounded.
Since $\bigcup_m\iota_mK_m$ is dense in
$\ell^2$, it follows that
\begin{equation}\label{eq:strong}
 e^{\sigma c_{n_j}T}\to q(T)\quad\text{in the strong-$*$ topology as }
 j\to\infty .
\end{equation}

Now let $x\in\ell^2$ be nonzero, and let $O$ and $O_*$ be the closures of
the orbits of $x$ under $e^{\sigma T}$ and under $(e^{\sigma T})^*$. The
exponents $c_{n_j}$ are positive integers, so \eqref{eq:strong} gives
$q(T)x\in O$ and $q(T)^*x\in O_*$, for every $q\in\Qi[z]$ with $q(0)\ne0$.
Every polynomial $p$ is a limit, in the norm $\one\cdot$, of such
polynomials $q$: approximate the coefficients of $p$, including the constant
one, by nonzero numbers in $\Q+i\Q$. For such $q$,
\[
 \norm{q(T)^*-p(T)^*}=\norm{q(T)-p(T)}\le\one{q-p} ,
\]
because $\norm T\le1$. As $O$ and $O_*$ are closed, it follows that
$p(T)x\in O$ and $p(T)^*x\in O_*$ for every polynomial $p$. By part~(b),
$x$ is cyclic for $T$ and for $T^*$; and the operators $p(T)^*$,
$p\in\C[z]$, are the polynomials in $T^*$. Hence $O=O_*=\ell^2$. That is,
$x$ is hypercyclic for $e^{\sigma T}$ and for $(e^{\sigma T})^*$, for each
of the two signs $\sigma$.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:normtower}(e)}]
This is the argument of~\cite[Lemma~2.3(b)]{BadeaQuasinilpotent}. By
part~(a), the spectral radius of $T$ is at most
$\norm{T^{d_n}}^{1/d_n}\le(d_n\tilde\tau_n)^{1/d_n}$ for every $n$; so it
is $0$.
\end{proof}

\section{The coupled-block step with a tail}\label{sec:step}

The separation levels of our tower come from the \emph{coupled-block step}
of~\cite[Lemma~3.2]{ClaudeISP} and~\cite[Proposition~5.1]{BadeaHexagon}, with
the tail and the smaller weights before it which were described in
Section~\ref{subsec:outline}; the estimates are those
of~\cite[Proposition~3.2]{BadeaQuasinilpotent}. Both changes are made for the
sake of the balanced forms only.

The step with a tail is defined in Section~\ref{subsec:step}, and it is shown
there that it still has the three properties of the coupled-block step which
are called Near, Reach, and Split in~\cite[Proposition~5.1]{BadeaHexagon}
(Proposition~\ref{one:prop:nrs}). Together with
Lemma~\ref{lem:seplevel} they give those conditions of
Definition~\ref{def:normtower} which concern a single separation level. In
Section~\ref{subsec:step-form} we show that the
parameters of the step can be chosen so that a balanced form of the given
block is carried to the new block with almost the same norm
(Theorem~\ref{one:thm:form} and Corollary~\ref{one:cor:P}). The results are
applied at the even levels of the construction in
Section~\ref{subsec:construction}. In which sense the tail is needed for the
form is the subject of Section~\ref{subsec:notail}.

\subsection{The step; a separation level}\label{subsec:step}

Throughout Section~\ref{sec:step}, $(K,t,e)$ is a block of dimension $d$
with $\norm t<1$. For an integer $D'\ge2$ let $K^{D'}$ be the orthogonal
sum of $D'$ copies of $K$, the \emph{slots} $0,\dots,D'-1$. For
$v\in K^{D'}$ we write $v_j$ for the component of $v$ in slot $j$, and for
$b\in K$ we write $[b]_j$ for the vector with $b$ in slot $j$ and $0$ in the
other slots. For an operator $X$ on $K$ let $X\otimes I_{D'}$ be the
operator on $K^{D'}$ which acts as $X$ in every slot. This is the notation
of~\cite[Section~2.b]{BadeaQuasinilpotent}.

The step is built as follows. The operator $x=t\otimes I_{D'}$ consists of
$D'$ independent copies of $t$, and we look for a nilpotent operator $S$
which has a cyclic vector and is close to $x$ in norm. For this we need an
auxiliary operator
$y$ on $K^{D'}$ which commutes with $x$, moves every slot to the next one
with a small weight, and satisfies $y^{D'}=0$. Then the vectors
$x^iy^j[e]_0$, $0\le i<d$, $0\le j<D'$, form a basis of $K^{D'}$. For every
$j$ the $d$ vectors with this index form a Jordan chain of $x$, and a small
perturbation $S$ of $x$ joins these $D'$ chains to a single one, by linking
the last vector of each of them to the first vector of the next one; then
$S^d$ is a multiple of $y$ (Lemma~\ref{lem:joining}). In addition, $y$ is
close to $-x$ in one of the two slots in which the given block sits, to $x$
in the other one, and to $0$ in the remaining slots. So $y$, which is a
polynomial in $S$, tells these two slots apart. The equation $y^{D'}=0$ is a
condition on the numbers from which $y$ is built, and
Lemma~\ref{lem:factors} provides small numbers which satisfy it. We quote
these two lemmas without proof.

\begin{lemma}[{\cite[Lemma~2.4]{BadeaQuasinilpotent}}]\label{lem:joining}
Let $d,D'\ge1$ be integers, and let $x$ and $y$ be linear maps on a complex
vector space with a basis $(f_{ij})_{0\le i<d,\,0\le j<D'}$ such that
\[
 xf_{ij}=f_{i+1,j},\qquad yf_{ij}=f_{i,j+1},\qquad
 \text{where}\quad f_{d,j}=f_{i,D'}=0 .
\]
Let $\Gamma$ be the linear map with $\Gamma f_{d-1,j}=f_{0,j+1}$ and
$\Gamma f_{ij}=0$ for $i<d-1$. Then for every number $\eps\ne0$ the map
$S=x+\eps\Gamma$ satisfies
\[
 S^{i+dj}f_{00}=\eps^jf_{ij}\quad(0\le i<d,\ 0\le j<D'),\qquad
 S^{dD'}=0,\qquad S^d=\eps\,y .
\]
In particular, $S$ is nilpotent with the cyclic vector $f_{00}$.
\end{lemma}

\begin{lemma}[{\cite[Lemma~3.1]{ClaudeISP}},
 {\cite[Lemma~4.1]{BadeaHexagon}}]\label{lem:factors}
For every integer $d\ge1$ and every number $\tau_*\in(0,1]$ there are an
integer $D\ge2d+2$ and complex numbers $\omega_1,\dots,\omega_{D-2}$ with
\[
 \abs{\omega_j}\le\tau_*\quad(1\le j\le D-2),\qquad
 (1-z^2)\prod_{j=1}^{D-2}(1-\omega_jz)\equiv1\pmod{z^d} .
\]
\end{lemma}

In~\cite[Lemma~4.1]{BadeaHexagon} the number of the $\omega_j$, which is
$D-2$ here, can be taken as large as we please, because numbers
$\omega_j=0$ can be added; we ask that it be at least $2d$.
In~\cite[Lemma~3.1]{ClaudeISP} the factor $1-z^2$ is written as two more
factors of the product.

\begin{definition}[the step with a tail]\label{one:def:step}
Let $0<\tau\le1-\norm t$ and $\varrho\in(0,1]$, let $D\ge2d+2$ and $m\ge0$
be integers, and let $\omega_1,\dots,\omega_{D-2}$ be complex numbers with
\begin{equation}\label{one:eq:factors}
 \abs{\omega_j}\le\frac\tau2\quad(1\le j\le D-2),\qquad
 (1-z^2)\prod_{j=1}^{D-2}(1-\omega_jz)\equiv1\pmod{z^d} .
\end{equation}
Put $D'=D+m$, and let $\omega_0=-1$, $\omega_{D-1}=1$, and $\omega_j=0$ for
$D\le j<D'$; let
\[
 \varkappa_j=\varrho\,\tfrac\tau2\quad(0\le j\le D-2),\qquad
 \varkappa_j=\tfrac\tau2\quad(D-1\le j\le D'-2),\qquad
 s_j=\prod_{k<j}\varkappa_k\quad(0\le j<D').
\]
On $K^{D'}$ let $x=t\otimes I_{D'}$, and let $y$ be the operator with
\begin{equation}\label{one:eq:y}
 (yv)_0=-tv_0,\qquad
 (yv)_j=\varkappa_{j-1}\,v_{j-1}+\omega_j\,tv_j\quad(1\le j<D') .
\end{equation}
Let $\iota_-$ and $\iota_+$ be the inclusions of $K$ into the slots $0$ and
$D-1$, that is, $\iota_-b=[b]_0$ and $\iota_+b=[b]_{D-1}$; let
$P_\pm=\iota_\pm\iota_\pm^*$ be the orthogonal projections of $K^{D'}$ onto
these two slots, and
\[
 V=\tfrac1{\sqrt2}(\iota_-+\iota_+) .
\]
Let $f_{ij}=x^iy^j[e]_0$ for $i,j\ge0$, let $\Gamma$ be the operator on
$K^{D'}$ with $\Gamma f_{d-1,j}=f_{0,j+1}$ and $\Gamma f_{ij}=0$ for
$i<d-1$ $(0\le j<D')$, which is well defined by
Lemma~\ref{one:lem:structure}(b) below, and
\[
 S=x+\eps\Gamma\qquad\text{with a number }\eps>0\text{ such that }
 \eps\norm\Gamma\le\tau .
\]
The slots $D,\dots,D'-1$ are the \emph{tail}. The block
$(K^{D'},S,[e]_0)$, together with the isometry $V$ (see
Lemmas~\ref{one:lem:structure} and~\ref{lem:seplevel}), is called a
\emph{step with a tail} over $(K,t,e)$, and $\tau$, $\varrho$, $D$, $m$,
$\omega_1,\dots,\omega_{D-2}$, and $\eps$ are its \emph{parameters}.
\end{definition}

The slots $0$ and $D-1$ carry the two copies $\iota_-K$ and $\iota_+K$ of
$K$, and the tail comes after the second copy; for $m=0$ there is no tail, and
the second copy is the last slot. The following table shows by which multiple
of $t$ the operator $y$ acts in slot $j$, and the weight $\varkappa_j$ with
which it moves slot $j$ to slot $j+1$.
\[
 \renewcommand{\arraystretch}{1.2}
 \begin{array}{c|c|ccc|c|cccc}
  j&0&1&\cdots&D-2&D-1&D&\cdots&D'-2&D'-1\\ \hline
  \text{multiple of }t&-1&\omega_1&\cdots&\omega_{D-2}&1
   &0&\cdots&0&0\\
  \text{weight}&\varrho\frac\tau2&\varrho\frac\tau2
   &\cdots&\varrho\frac\tau2&\frac\tau2
   &\frac\tau2&\cdots&\frac\tau2&\text{---}
 \end{array}
\]
For $b\in K$ this means that $(y-\omega_jx)[b]_j=\varkappa_j[b]_{j+1}$ if
$j<D'-1$, and that $(y-\omega_{D'-1}x)[b]_{D'-1}=0$. Since
$s_{j+1}=s_j\varkappa_j$, it follows by induction on $j$ that
\begin{equation}\label{one:eq:w}
 \prod_{k<j}(y-\omega_kx)\,[b]_0=s_j\,[b]_j\quad(0\le j<D'),\qquad
 \prod_{k<D'}(y-\omega_kx)\,[b]_0=0 .
\end{equation}
Here the order of the factors does not matter: all entries of $y$ are
polynomials in $t$, so that $x$ and $y$ commute.

The parameters are chosen in the following order: $\tau$; then $D$ and the
numbers $\omega_1,\dots,\omega_{D-2}$, which exist by Lemma~\ref{lem:factors},
applied with $\tau_*=\tau/2$; and then $\varrho$ and $m$. They determine $x$,
$y$, the vectors $f_{ij}$, and $\Gamma$. The number $\eps$ comes last, and it
has to satisfy an upper bound only.

For $m=0$ and $\varrho=1$ this is the step of~\cite[Lemma~3.2]{ClaudeISP}
and~\cite[Proposition~5.1]{BadeaHexagon}, with $\tau/2$ in place of $\tau$ in
the weights and in the bound for the numbers $\omega_1,\dots,\omega_{D-2}$.
(In~\cite[Section~3]{BadeaQuasinilpotent} these numbers come in conjugate
pairs, and $y$ acts on the two slots of a pair by a $2\times2$ matrix, so that
real operators stay real; we do not need this.) The tail and
the factor $\varrho$, by which the weights between the two copies are
smaller than those of the tail, are not needed for the results of this
subsection, which hold for all $m\ge0$ and $\varrho\in(0,1]$; they will be
used in Section~\ref{subsec:step-form}.

The next lemma collects the properties of $x$, $y$, and $S$ on which the
rest of Section~\ref{sec:step} rests. Its parts (a), (b), and~(d) concern
$x$ and $y$ only; so there is no circle in the definition of $\Gamma$, which
uses part~(b).

\begin{lemma}[after the proof of
 {\cite[Proposition~3.2]{BadeaQuasinilpotent}}]\label{one:lem:structure}
In the situation of Definition~\textup{\ref{one:def:step}}:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $xy=yx$, $\norm y\le\norm t+\tau\le1$, and
 $\norm{y-x(P_+-P_-)}\le2\tau$.
\item $y^{D'}=0$, and the vectors $f_{ij}$ $(0\le i<d$, $0\le j<D')$ form a
 basis of $K^{D'}$; $f_{ij}$ is supported in the slots $0,\dots,j$, and its
 component in slot $j$ is $s_j\,t^ie$.
\item $S$ is nilpotent with the cyclic vector $[e]_0$,
 $S^{i+dj}[e]_0=\eps^jf_{ij}$ for $0\le i<d$ and $0\le j<D'$,
 $S^d=\eps\,y$, $S^{dD'}=0$, $\norm{S-x}\le\tau$, and $\norm S\le1$.
\item For $b\in K$: $y\iota_-b=-\iota_-tb+\varkappa_0[b]_1$;
 $y\iota_+b=\iota_+tb$ if $m=0$, and
 $y\iota_+b=\iota_+tb+\varkappa_{D-1}[b]_D$ if $m\ge1$. Moreover
 $\iota_-^*y^d=0$ and $y^{d+m}\iota_+=0$.
\end{enumerate}
In particular, $(K^{D'},S,[e]_0)$ is a block of dimension $dD'$.
\end{lemma}

\begin{proof}
The statements and their proofs are those of the first part of
the proof of~\cite[Proposition~3.2]{BadeaQuasinilpotent}, adapted to a step
which has one number $\omega_j$ for every slot and a tail.

(a) We have $xy=yx$, because all entries of $y$ are polynomials in $t$. The
operator $y$ is the sum of the shift, of norm
$\max_j\varkappa_j\le\tau/2$, and of the diagonal part, which acts as
$\omega_jt$ in slot $j$ and has norm at most $\norm t$, because
$\abs{\omega_j}\le1$ for every $j$. So $\norm y\le\norm t+\tau\le1$. The
operator $y-x(P_+-P_-)$ is the sum of the shift and of the diagonal part in
the slots $1,\dots,D-2$, which has norm at most
$\max_{1\le j\le D-2}\abs{\omega_j}\,\norm t\le\tau/2$; so its norm is at most
$\tau$. (We state the two bounds as in~\cite[(3.4)]{BadeaQuasinilpotent}; this
is all that we shall use.)

(b) The product of the operators $y-\omega_kx$, $0\le k<D'$, is
$\bigl(\sum_{k=0}^Dc_kx^ky^{D-k}\bigr)y^m$, where
$\sum_kc_kz^k=\prod_{k<D}(1-\omega_kz)$ is the polynomial on the left of the
congruence in \eqref{one:eq:factors}. As $c_0=1$, $c_1=\dots=c_{d-1}=0$, and
$x^d=0$, this product is $y^{D'}$. So $y^{D'}[b]_0=0$ for every $b\in K$, by
\eqref{one:eq:w}. Since $y^{D'}$ commutes with $x$ and $y$, and since
$s_j>0$, the first formula in \eqref{one:eq:w} shows that $y^{D'}[b]_j=0$ for
all $b\in K$ and $j<D'$. Hence $y^{D'}=0$.

Only the shift moves a vector to another slot, from slot $j$ to slot $j+1$
with the weight $\varkappa_j$. Hence $f_{ij}$ is supported in the slots
$0,\dots,j$, and its component in slot $j$ is $s_j\,t^ie$. In a linear
relation among the vectors $f_{ij}$, looking at the last slot which occurs
and using $s_j>0$ and the linear independence of the vectors $t^ie$, $i<d$,
shows that all coefficients vanish. So the $dD'$ vectors $f_{ij}$ form a
basis of $K^{D'}$. Since $x^d=0$ and $y^{D'}=0$, they satisfy
$xf_{ij}=f_{i+1,j}$ and $yf_{ij}=f_{i,j+1}$ with $f_{d,j}=f_{i,D'}=0$; in
particular $\Gamma$ is well defined.

(c) is Lemma~\ref{lem:joining} for the commuting operators $x$ and $y$ and
the basis $(f_{ij})$, with $f_{00}=[e]_0$; moreover
$\norm{S-x}=\eps\norm\Gamma\le\tau$ and $\norm S\le\norm t+\tau\le1$.

(d) The first three formulas are read off from \eqref{one:eq:y}, and
$(y^dv)_0=(-t)^dv_0=0$ for every $v$. By the second and the third formula,
$y\iota_+-\iota_+t$ maps $K$ into the tail. The operator $y$ maps each slot of
the tail into the next one, and the last slot to $0$; so $y^m$ vanishes on the
tail. Hence $y^{m+1}\iota_+=y^m\iota_+t$, and by induction
$y^{m+k}\iota_+=y^m\iota_+t^k$ for every $k\ge0$. Since $t^d=0$, it follows
that $y^{d+m}\iota_+=0$.
\end{proof}

\begin{proposition}[Near, Reach, Split; after
 {\cite[Proposition~3.2]{BadeaQuasinilpotent}}]\label{one:prop:nrs}
For the step of Definition~\textup{\ref{one:def:step}}, with any $m\ge0$,
there is a number $\mu>0$ with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item \emph{Near.} $\norm{S-t\otimes I_{D'}}\le\tau$ and $\norm S\le1$.
\item \emph{Reach.} If $v,w\in K^{D'}$ satisfy $\norm v,\norm w\le2$ and
 $\norm{\sqrt2\,\iota_-^*v}\ge\frac12$,
 $\norm{\sqrt2\,\iota_+^*w}\ge\frac12$, then there is
 $p\in\cT(K^{D'},S)$ with $\re\ip{p(S)v}{w}\ge\mu$.
\item \emph{Split.} For all $p_-,p_+\in\cT(K,t)$ there is
 $g\in\cT(K^{D'},S)$ with
 \[
  \bigl\lVert g(S)-\iota_-p_-(t)\iota_-^*-\iota_+p_+(t)\iota_+^*
  \bigr\rVert\le7\,L(t)\,\tau .
 \]
\end{enumerate}
\end{proposition}

Here $\cT(K^{D'},S)$ is the set of the tests of the block
$(K^{D'},S,[e]_0)$. Near says that $S$ is a small perturbation of the
operator which acts as $t$ in every slot, those of the tail included. By
Reach, tests of the new block pair every vector which has a component in
the first copy of $K$ with every vector which has a component in the second
copy, with a lower bound $\mu$ for the real part if the norms of these
components are bounded below. By Split, a single test of the new block can
act almost as $p_-(t)$ on the first copy, as $p_+(t)$ on the second copy,
and as $0$ in the other slots.

For $m=0$ and $\varrho=1$ these are the three properties of the
coupled-block step in~\cite[Lemma~3.2]{ClaudeISP}
and~\cite[Proposition~5.1]{BadeaHexagon}, with the constant
of~\cite[Proposition~3.2(c)]{BadeaQuasinilpotent} in Split, and the proof
follows that of~\cite[Proposition~3.2(a)--(c)]{BadeaQuasinilpotent}. One
line of it changes, in~(b), because the
second copy of $K$ is no longer the last slot.

\begin{proof}
(a) is Lemma~\ref{one:lem:structure}(c).

(b) We follow the proof
of~\cite[Proposition~3.2(b)]{BadeaQuasinilpotent}, where $m=0$. The idea is
that a vector with a nonzero component in the first copy of $K$ has small
order in the block $(K^{D'},S,[e]_0)$, while the second copy lies in the
range of a high power of $S$. By Lemma~\ref{one:lem:structure}(c) and~(d),
\[
 \iota_-^*S^{d^2}=\eps^d\,\iota_-^*y^d=0,\qquad
 S^{d(d+m)}\iota_+=\eps^{d+m}y^{d+m}\iota_+=0 .
\]
Let $v,w$ be as in (b). Then $\iota_-^*v\ne0$, so $v\notin\ran S^{d^2}$: the
order $k$ of $v$ is less than $d^2$. The vector
$w_+=\iota_+\iota_+^*w\ne0$ lies in $\ker S^{d(d+m)}$. We use the two facts
of Section~\ref{subsec:blocks} for the block $(K^{D'},S,[e]_0)$, whose
dimension is $dD'$. By the first one,
$\ker S^{d(d+m)}=\ran S^{dD'-d(d+m)}=\ran S^{d(D-d)}$, and
$d(D-d)\ge d(d+2)\ge k+2$ because $D\ge2d+2$. Hence
$w_+\in\ran S^{k+2}$, and by the second one
$\ran S^{k+2}=\{S^2p(S)v:p\in\C[z]\}$. So there is a polynomial
$p_0\in z^2\C[z]$, of degree less than $dD'$ because $S^{dD'}=0$, with
$p_0(S)v=w_+$, and $\ip{p_0(S)v}{w}=\norm{\iota_+^*w}^2>0$. After division
by $\norm{p_0(S)}$ this shows that the number
\[
 \max\bigl\{\re\ip{p(S)v}{w}:p\in\cT(K^{D'},S)\bigr\}
\]
is positive for every pair $(v,w)$ as in (b); the maximum exists, because
the set $\cT(K^{D'},S)$ is compact (Section~\ref{subsec:blocks}). This
number depends continuously on $(v,w)$: for two pairs $(v,w)$ and
$(v',w')$ the two maxima differ by at most
$\norm{v-v'}\norm w+\norm{v'}\norm{w-w'}$, because $\norm{p(S)}\le1$ for
every test $p$. The set of the pairs as in (b) is compact, and it contains
the pair $([e]_0,[e]_{D-1})$; let $\mu$ be the minimum of this number on that
set.

(c) We follow the proof
of~\cite[Proposition~3.2(c)]{BadeaQuasinilpotent}, which uses the two
copies of $K$ only through the facts collected in
Lemma~\ref{one:lem:structure}. The idea is to imitate $x^2P_-$ and $x^2P_+$
by polynomials in $S$. This is possible because $y$ is a polynomial in $S$
which acts on the two copies almost as $-t$ and as $t$, and it is the reason
why the tests are divisible by $z^2$. Let $A=x(P_+-P_-)$. The operators
$x$, $y$, $S$, and $A$ are contractions, $\norm{y-A}\le2\tau$,
$\norm{S-x}\le\tau$, and $S^d=\eps\,y$. Since $P_+P_-=0$ and $x$ commutes
with $P_\pm$, we have $A^2=x^2(P_++P_-)$ and $xA=x^2(P_+-P_-)$, so that
$x^2P_\pm=(A^2\pm xA)/2$. Let
\[
 g_\pm(z)=\tfrac12\bigl(\eps^{-2}z^{2d}\pm\eps^{-1}z^{d+1}\bigr),
 \qquad\text{so that}\qquad g_\pm(S)=\tfrac12\bigl(y^2\pm Sy\bigr) .
\]
Then $\norm{g_\pm(S)}\le1$ and
\[
 \norm{g_\pm(S)-x^2P_\pm}
 \le\tfrac12\bigl(\norm{y^2-A^2}+\norm{Sy-xA}\bigr)
 \le\tfrac12\bigl(3\norm{y-A}+\norm{S-x}\bigr)\le\tfrac72\,\tau .
\]
Now let $p_-,p_+\in\cT(K,t)$, and write
$p_\pm(z)=\sum_{i=2}^{d-1}p_{\pm,i}\,z^i$. The operator
\[
 C=\iota_-p_-(t)\iota_-^*+\iota_+p_+(t)\iota_+^*
 =\sum_{i=2}^{d-1}\bigl(p_{-,i}\,x^{i-2}\,x^2P_-
 +p_{+,i}\,x^{i-2}\,x^2P_+\bigr)
\]
acts as $p_-(t)$ in slot $0$, as $p_+(t)$ in slot $D-1$, and as $0$ in the
other slots; so $\norm C\le1$. Let
\[
 g_0(z)=\sum_{i=2}^{d-1}z^{i-2}\bigl(p_{-,i}\,g_-(z)+p_{+,i}\,g_+(z)\bigr),
\]
a polynomial in $z^2\C[z]$ of degree less than $3d\le dD'$. Since
$\norm{S^{i-2}-x^{i-2}}\le(i-2)\tau$ by \eqref{eq:lip},
\[
 \norm{S^{i-2}g_\pm(S)-x^{i-2}\,x^2P_\pm}\le(i-2)\tau+\tfrac72\,\tau
 \le\tfrac74\,i\,\tau\qquad(i\ge2).
\]
Summing over $i$ and using the definition \eqref{eq:Lt} of $L(t)$ for $p_-$
and for $p_+$, we get $\norm{g_0(S)-C}\le\frac72L(t)\tau$; if $d\le2$, all
sums are empty and $g_0=0$, $C=0$. Finally let
$g=g_0/\bigl(1+\frac72L(t)\tau\bigr)$. Then $\norm{g(S)}\le1$, that is,
$g\in\cT(K^{D'},S)$, and
\[
 \norm{g(S)-C}\le\frac{\norm{g_0(S)-C}+\frac72L(t)\tau\norm C}
 {1+\frac72L(t)\tau}\le7\,L(t)\,\tau .
\]
This is (c).
\end{proof}

The next lemma provides the maps $V_n$, $W_n^\pm$, and $\Phi_n$ of
Definition~\ref{def:normtower} at a separation level.

\begin{lemma}[a separation level]\label{lem:seplevel}
For the step of Definition~\textup{\ref{one:def:step}}, with
$V=\frac1{\sqrt2}(\iota_-+\iota_+)$ as there, let
\[
 W^\pm=\sqrt2\,\iota_\pm^*,\qquad
 \Phi(X)=X\otimes I_{D'}\quad(X\in\mathcal B(K)).
\]
Then $V$ is an isometry, $W^\pm V=I$,
$\frac12\bigl(\norm{W^+v}^2+\norm{W^-v}^2\bigr)\le\norm v^2$ for
$v\in K^{D'}$, the map $\Phi$ is a $*$-homomorphism with $\Phi(I)=I$ and
$\Phi(X)V=VX$, and
\[
 \tfrac12\sum_\pm(W^\pm)^*p_\pm(t)W^\pm
 =\iota_-p_-(t)\iota_-^*+\iota_+p_+(t)\iota_+^*
 \qquad\text{for all polynomials }p_+\text{ and }p_- .
\]
\end{lemma}

\begin{proof}
The ranges of the isometries $\iota_-$ and $\iota_+$ are the slots $0$ and
$D-1$, which are orthogonal because $D\ge2$. So
$\iota_\pm^*\iota_\pm=I$ and $\iota_\pm^*\iota_\mp=0$, which gives
$V^*V=I$ and $W^\pm V=I$; and
$\frac12\sum_\pm\norm{W^\pm v}^2=\norm{\iota_-^*v}^2+\norm{\iota_+^*v}^2
\le\norm v^2$. The operator $X\otimes I_{D'}$ maps every slot into itself
and acts there as $X$; hence $(X\otimes I_{D'})\iota_\pm=\iota_\pm X$ and
$\Phi(X)V=VX$. The last identity holds because
$(W^\pm)^*=\sqrt2\,\iota_\pm$.
\end{proof}

In the notation of Definition~\ref{def:normtower},
Proposition~\ref{one:prop:nrs} and Lemma~\ref{lem:seplevel} say that (N1),
(N3), the first sentence of (N4), and (N5) hold at a level $n$ with
$(K_n,t_n,e_n)=(K,t,e)$, $(K_{n+1},t_{n+1},e_{n+1})=(K^{D'},S,[e]_0)$,
$V_n=V$, $W_n^\pm=W^\pm$, $\Phi_n=\Phi$, and with $\tau_{n+1}=\tau$,
$\mu_{n+1}=\mu$, and the error $7L(t)\tau$ in (N4). The maps
$\sqrt2\,\iota_\pm^*$ are the maps $V_\pm$
of~\cite[Section~2.b]{BadeaQuasinilpotent}; the difference is that here
$\iota_+$ is the inclusion into slot $D-1$, which is not the last slot if
$m\ge1$.

\subsection{A form on the step}\label{subsec:step-form}

Let $\beta_K$ be a bilinear form on $K$ which is balanced for $t$. In this
subsection we carry it to the new block. For every $\delta>0$ the
parameters of the step can be chosen in such a way that there is a bilinear
form $\beta$ on $K^{D'}$ which is balanced for $S$, whose norm is at most
$(1+\delta)\norm{\beta_K}$, and for which $\beta(Va,Vb)$ differs from
$\beta_K(a,b)$ by at most $\delta\norm{\beta_K}\norm a\norm b$ for all
$a,b\in K$. This is Corollary~\ref{one:cor:P}. It is what
Lemma~\ref{lem:limitform} needs at a level of a tower, and it is applied at
every separation level in Section~\ref{subsec:construction}.

Lemmas~\ref{one:lem:slots} and~\ref{one:lem:normalform} describe all the
forms which are balanced for $S$: up to a term with the factor $\eps$, each
of them is balanced for both $x$ and $y$, and is given by a linear functional
on the polynomials in two variables.
Theorem~\ref{one:thm:form} chooses one of these functionals. With this
choice $\beta(Va,Vb)=\beta_K(a,b)$ holds up to the term with the factor
$\eps$, and the norm of $\beta$ exceeds that of $\beta_K$ by as little as
we wish if first $\varrho$ and then $\eps$ are chosen small.

For $a\in K$ let
\[
 p_a(z)=\sum_{i<d}\xi_i(a)\,z^i ,
\]
where $\xi_0,\dots,\xi_{d-1}$ are the coordinate functionals of the chain
of $(K,t,e)$ (Section~\ref{subsec:blocks}); thus $a=p_a(t)e$. Let
$\C[z,u]$ be the ring of the polynomials in two variables $z$ and $u$,
which contains $\C[z]$. For $F\in\C[z,u]$ we write $F(x,y)$ for the
operator on $K^{D'}$ which is obtained by substituting the commuting
operators $x$ and $y$ of Definition~\ref{one:def:step} for $z$ and $u$.
The first lemma writes the vectors of every slot in the form $F(x,y)[e]_0$,
with explicit polynomials $F$.

\begin{lemma}\label{one:lem:slots}
In the situation of Definition~\textup{\ref{one:def:step}}, let
\[
 \pi_j=\prod_{k<j}(u-\omega_kz)\in\C[z,u]\qquad(0\le j<D') ,
\]
a homogeneous polynomial of degree $j$. Then, with the polynomials $p_a$
defined above,
\begin{equation}\label{one:eq:slots}
 [a]_j=s_j^{-1}\,\pi_j(x,y)\,p_a(x)\,[e]_0\qquad(a\in K,\ 0\le j<D').
\end{equation}
Let $\varphi_j(z)=(1-z)\,\pi_j(z,1)$ for $0\le j<D'$. Then
\begin{equation}\label{one:eq:h}
 \varphi_0=1-z,\qquad
 \varphi_j\equiv\prod_{k=j}^{D-2}(1-\omega_kz)^{-1}\pmod{z^d}
 \quad(1\le j\le D-1),
\end{equation}
in particular $\varphi_{D-1}\equiv1$. Moreover
$\pi_{D-1}\equiv\sum_{k<d}z^ku^{D-1-k}$ and $\pi_j\equiv u^j$ for
$j\ge D$, modulo $z^d$.
\end{lemma}

Since $\pi_j$ is homogeneous of degree $j$, we have
$\pi_j=u^j\,\pi_j(z/u,1)$; the congruences in \eqref{one:eq:h} are
congruences of power series in $z$.

\begin{proof}
We have $p_a(x)[e]_0=[a]_0$, and
$\pi_j(x,y)=\prod_{k<j}(y-\omega_kx)$; so \eqref{one:eq:slots} is the first
formula in \eqref{one:eq:w} for $b=a$. For $1\le j\le D-1$ we have
$\varphi_j=(1-z^2)\prod_{1\le k<j}(1-\omega_kz)$, and
\eqref{one:eq:factors} gives \eqref{one:eq:h}. So
$\pi_{D-1}(z,1)\equiv(1-z)^{-1}=\sum_kz^k$ modulo $z^d$; and for $j\ge D$ we
have $\pi_j(z,1)=\prod_{k<D}(1-\omega_kz)\equiv1$, again by
\eqref{one:eq:factors}. Since $\pi_j$ is homogeneous of degree $j$, these are
the last two assertions.
\end{proof}

Let $\mathcal M$ be the set of the monomials $z^iu^j$ with $0\le i<d$ and
$0\le j<D'$. The vectors $f_{ij}=x^iy^j[e]_0$ which belong to these
monomials form a basis of $K^{D'}$
(Lemma~\ref{one:lem:structure}(b)). A function
$\Omega\colon\mathcal M\to\C$ is extended to a linear functional on
$\C[z,u]$ by $\Omega(z^iu^j)=0$ if $i\ge d$ or $j\ge D'$.

\begin{lemma}\label{one:lem:normalform}
Let $x$, $y$, $\Gamma$, and the basis $(f_{ij})$ be as in
Definition~\textup{\ref{one:def:step}}; they do not depend on the number
$\eps$ of that definition. For $\Omega\colon\mathcal M\to\C$ and a number
$\eps\ge0$ let $\beta^\eps_\Omega$ be the bilinear form on $K^{D'}$ with
\[
 \beta^\eps_\Omega(f_{ij},f_{i'j'})=
 \begin{cases}\Omega(z^{i+i'}u^{j+j'}),&i+i'<d,\\[2pt]
 \eps\,\Omega(z^{i+i'-d}u^{j+j'+1}),&i+i'\ge d\end{cases}
 \qquad(0\le i,i'<d,\ 0\le j,j'<D').
\]
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $\eps>0$, the forms $\beta^\eps_\Omega$,
 $\Omega\colon\mathcal M\to\C$, are exactly the bilinear forms on $K^{D'}$
 which are balanced for $x+\eps\Gamma$. In particular, for the number
 $\eps$ of the step they are the forms which are balanced for $S$.
\item $\beta^0_\Omega$ is balanced for $x$ and for $y$, and
 $\beta^0_\Omega\bigl(F(x,y)[e]_0,G(x,y)[e]_0\bigr)=\Omega(FG)$ for all
 $F,G\in\C[z,u]$. In particular, $\beta^0_\Omega$ is symmetric.
\item $\beta^\eps_\Omega=\beta^0_\Omega+\eps\,\gamma_\Omega$ for every
 $\eps\ge0$, with the form
 $\gamma_\Omega=\beta^1_\Omega-\beta^0_\Omega$, which does not depend
 on $\eps$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $\eps>0$ and $S=x+\eps\Gamma$. By Lemma~\ref{lem:joining}, which
applies by Lemma~\ref{one:lem:structure}(b), the vectors $S^k[e]_0$,
$0\le k<dD'$, are the chain of the block $(K^{D'},S,[e]_0)$, and
$S^{i+dj}[e]_0=\eps^jf_{ij}$. By Lemma~\ref{lem:hankel} the forms which
are balanced for $S$ are the forms $\beta$ with
$\beta(S^k[e]_0,S^{k'}[e]_0)=\chi_{k+k'}$ for $0\le k,k'<dD'$, where
$\chi_0,\dots,\chi_{dD'-1}$ are arbitrary and $\chi_k=0$ for $k\ge dD'$.
Put $\Omega(z^iu^j)=\eps^{-j}\chi_{i+dj}$; this is a bijection between
symbols and functions on $\mathcal M$. Then
$\beta(f_{ij},f_{i'j'})=\eps^{-(j+j')}\chi_{i+i'+d(j+j')}$, which is
$\Omega(z^{i+i'}u^{j+j'})$ if $i+i'<d$ and
$\eps\,\Omega(z^{i+i'-d}u^{j+j'+1})$ if $i+i'\ge d$; if the exponent of $u$
is at least $D'$, both sides are $0$.

(b) Since $x^d=0$ and $y^{D'}=0$, we have
$F(x,y)[e]_0=\sum F_{ij}\,f_{ij}$, the sum over the monomials
$F_{ij}z^iu^j$ of $F$ which belong to $\mathcal M$. A product of two
monomials one of which is not in $\mathcal M$ has degree at least $d$ in
$z$ or degree at least $D'$ in $u$, and $\Omega$ vanishes on it. This gives
the formula. Every vector of $K^{D'}$ is of the form $F(x,y)[e]_0$, so the
formula shows that $\beta^0_\Omega$ is symmetric and that
$\beta^0_\Omega(xv,w)=\beta^0_\Omega(v,xw)$ and
$\beta^0_\Omega(yv,w)=\beta^0_\Omega(v,yw)$ for all $v,w\in K^{D'}$.

(c) holds by definition:
$\gamma_\Omega(f_{ij},f_{i'j'})=\Omega(z^{i+i'-d}u^{j+j'+1})$ for
$i+i'\ge d$ and $0$ otherwise.
\end{proof}

So, for a fixed function $\Omega$, the form $\beta^\eps_\Omega$ is the sum
of two forms. The first one, $\beta^0_\Omega$, is balanced for the
commuting pair $(x,y)$; it is a Hankel form in two variables, on
$\C[z,u]/(z^d,u^{D'})$. The second one is $\eps$ times a form which does not
depend on $\eps$. Both lines in the definition of $\beta^\eps_\Omega$ follow
one rule: since $f_{ij}=S^iy^j[e]_0$ for $i<d$ and $S^d=\eps\,y$, the form
$\beta^\eps_\Omega$ is computed like $\beta^0_\Omega$, with $S$ in place of $x$
and with $z^d=\eps u$ in place of $z^d=0$. Balance for $\Gamma$ need not be
imposed: it is replaced by the term $\eps\gamma_\Omega$. Since $\eps$ is the
last parameter of the step to be chosen, and is subject to an upper bound
only, we can make this term as small as we wish.

It remains to choose $\Omega$. By \eqref{one:eq:slots} and part~(b) of the
lemma, the value of $\beta^0_\Omega$ at $[a]_j$ and $[b]_k$ is
$(s_js_k)^{-1}\,\Omega(\pi_j\pi_k\,p_ap_b)$. We want this number to be
$\beta_K(a,b)$ for $j=k=0$ and for $j=k=D-1$, the slots of the two copies of
$K$, and to be zero or small for all other pairs of slots. On the first
copy, $y$ acts as $-x$, up to the shift into slot $1$. This suggests the
functional $\Omega_1(F)=\psi(F(z,-z))$, where $\psi$ is the symbol of
$\beta_K$, applied to polynomials as in Lemma~\ref{lem:hankel}(c). It gives
$\beta_K$ on the first copy, and it gives zero for all other pairs of slots,
because $u+z$ divides $\pi_j$ for $j\ge1$.

For the second copy we need a functional $\Omega_2$ with
$\Omega_2(\pi_{D-1}^2\,p_ap_b)=s_{D-1}^2\,\beta_K(a,b)$. Here the tail comes
in. All monomials of $\pi_{D-1}^2\,p_ap_b$ have degree at least $2D-2$, and
a monomial $z^iu^n$ of such a degree belongs to $\mathcal M$ only if $i<d$
and $2D-1-d\le n<D'$; without a tail there is none, because then $D'=D$, and
$D>d$. In \eqref{one:eq:Omega} below, the first line of $\Omega_2$ gives
$\beta_K$ on the second copy, and the second line cancels the values which
the first line alone would give for the second copy and the slots of the
tail. What is left are the values for a slot $j<D-1$ and a slot of the tail.
They contain the factor $\varrho^{\,D-1-j}$, because the weights between the
two copies are smaller than those of the tail by the factor $\varrho$; this
is the reason for the two kinds of weights in
Definition~\ref{one:def:step}.

\begin{theorem}[a form on the step with a tail]\label{one:thm:form}
Let the step be as in Definition~\textup{\ref{one:def:step}} with
$m\ge D$ and $\varrho\le1-\norm t$. Let $\beta_K$ be a bilinear
form on $K$ which is balanced for $t$, with symbol $\psi$ \textup{(}so
$\psi_k=0$ for $k\ge d$\textup{)}, and let
$\Omega=\Omega_1+\Omega_2\colon\mathcal M\to\C$, where
\begin{equation}\label{one:eq:Omega}
 \Omega_1(z^iu^n)=(-1)^n\psi_{i+n},\qquad
 \Omega_2(z^iu^n)=\begin{cases}s_{D-1}^2\,\psi_i,&n=2D-2,\\
 -s_{D-1}^2\,\psi_{i+1},&n=2D-1,\\0,&\text{otherwise.}\end{cases}
\end{equation}
Let $\beta^0=\beta^0_\Omega$ and $\beta=\beta^\eps_\Omega$ be the forms of
Lemma~\textup{\ref{one:lem:normalform}}, for the number $\eps$ of the step.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $a,b\in K$ and slots $j\le k$, with $\varphi_{j,i}$ the
 coefficient of $z^i$ in the polynomial $\varphi_j$ of
 Lemma~\textup{\ref{one:lem:slots}}:
 \[
  \beta^0([a]_j,[b]_k)=
  \begin{cases}
   \beta_K(a,b),& j=k=0\ \text{or}\ j=k=D-1,\\[2pt]
   \varrho^{\,D-1-j}\,(2/\tau)^i\,\varphi_{j,i}\,\beta_K(t^ia,b),&
    j<D-1<k\ \text{and}\ i:=j+k-2(D-1)\ge0,\\[2pt]
   0,&\text{otherwise.}
  \end{cases}
 \]
\item $\beta^0(Va,Vb)=\beta_K(a,b)$ for all $a,b\in K$.
\item $\norm{\beta^0}\le(1+4\varrho/\tau)\norm{\beta_K}$.
\item $\beta$ is balanced for $S$, and
 $\norm{\beta-\beta^0}=\eps\norm{\gamma_\Omega}$. Hence
 $\norm\beta\le(1+4\varrho/\tau)\norm{\beta_K}+\eps\norm{\gamma_\Omega}$
 and $\abs{\beta(Va,Vb)-\beta_K(a,b)}
 \le\eps\norm{\gamma_\Omega}\norm a\norm b$ for all $a,b\in K$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (a) we compute the contributions of $\Omega_1$ and of $\Omega_2$ to the
values of $\beta^0$ on pairs of slots; this comes down to coefficients of
polynomials in one variable. Part~(b) follows at once. For (c) we apply
Lemma~\ref{lem:formnorm}(a) to the bounds which (a) gives for the pairs of
slots.

(a) By \eqref{one:eq:slots} and Lemma~\ref{one:lem:normalform}(b),
\[
 \beta^0([a]_j,[b]_k)=(s_js_k)^{-1}\,\Omega\bigl(\pi_j\pi_k\,p_ap_b
 \bigr).
\]
For $F\in\C[z,u]$ we have $\Omega_1(F)=\psi(F(z,-z))$, where $\psi$ is
applied to polynomials in $z$ as in Lemma~\ref{lem:hankel}(c): both sides
agree on the monomials of $\mathcal M$, and both vanish on the other
monomials, whose degree is at least $d$ because $D'\ge d$. Since $u+z$
divides $\pi_j$ for $j\ge1$, the contribution of $\Omega_1$ vanishes unless
$j=k=0$, and then it is $\psi(p_ap_b)=\beta_K(a,b)$.

For $F=\sum_nF_n(z)u^n$ with $F_n\in\C[z]$ we have
$\Omega_2(F)=s_{D-1}^2\,\psi\bigl(F_{2D-2}(z)-zF_{2D-1}(z)\bigr)$; here
$2D-1<D'$ because $m\ge D$. The polynomial
$\pi_j\pi_k=u^{j+k}\pi_j(z/u,1)\pi_k(z/u,1)$ is homogeneous of degree
$j+k$. Let $i=j+k-2(D-1)$, and let $c_i$ and $c_{i-1}$ be the coefficients
of $z^i$ and of $z^{i-1}$ in $\pi_j(z,1)\pi_k(z,1)$, a coefficient with a
negative index being $0$. The coefficients of $u^{2D-2}$ and of $u^{2D-1}$
in $\pi_j\pi_k$ are $c_iz^i$ and $c_{i-1}z^{i-1}$, so
\[
 \Omega_2\bigl(\pi_j\pi_k\,p_ap_b\bigr)
 =s_{D-1}^2\,(c_i-c_{i-1})\,\psi\bigl(z^ip_ap_b\bigr)
 =s_{D-1}^2\,(c_i-c_{i-1})\,\beta_K(t^ia,b),
\]
and $c_i-c_{i-1}$ is the coefficient of $z^i$ in
$(1-z)\pi_j(z,1)\pi_k(z,1)=\varphi_j(z)\pi_k(z,1)$; only $0\le i<d$
matters, since $c_i=c_{i-1}=0$ for $i<0$, and $t^d=0$.
If $k\le D-1$ and $(j,k)\ne(D-1,D-1)$, then $i<0$.
If $j=k=D-1$, then $i=0$ and $c_i-c_{i-1}=1$. If $k\ge D$, then
$\pi_k(z,1)\equiv1$ modulo $z^d$ by Lemma~\ref{one:lem:slots}, so the
coefficient in question is $\varphi_{j,i}$; for $j=D-1$ it vanishes,
because $\varphi_{D-1}\equiv1$ and $i=k-D+1\ge1$; for $j\ge D$ it vanishes,
because $\varphi_j\equiv1-z$ and $i\ge2$. Finally let $j<D-1<k$. By the
definition of the weights, $s_{D-1}=s_j\,(\varrho\tau/2)^{D-1-j}$ and
$s_k=s_{D-1}\,(\tau/2)^{k-D+1}$. Since $k-D+1=D-1-j+i$, this gives
\[
 \frac{s_{D-1}^2}{s_js_k}
 =\frac{(\varrho\tau/2)^{D-1-j}}{(\tau/2)^{D-1-j+i}}
 =\varrho^{\,D-1-j}\,(2/\tau)^i .
\]

(b) By (a) and the symmetry of $\beta^0$, the numbers
$\beta^0([a]_0,[b]_{D-1})$ and
$\beta^0([a]_{D-1},[b]_0)=\beta^0([b]_0,[a]_{D-1})$ vanish. Hence
$2\beta^0(Va,Vb)=\beta^0([a]_0,[b]_0)+\beta^0([a]_{D-1},[b]_{D-1})
=2\beta_K(a,b)$.

(c) Let $\vartheta=\norm t$. For slots $j\le k$ put $r=D-1-j$ and
$i=j+k-2(D-1)$, and let
\[
 \lambda_{jk}=
 \begin{cases}
  1,& j=k=0\ \text{or}\ j=k=D-1,\\[2pt]
  \varrho^{D-1},& j=0\ \text{and}\ i=0,\\[2pt]
  2\varrho^{D-1}/\tau,& j=0\ \text{and}\ i=1,\\[2pt]
  \varrho^r\binom{r+i-1}i\vartheta^i,& 1\le j\le D-2\ \text{and}\ i\ge0,\\[2pt]
  0,&\text{otherwise;}
 \end{cases}
\]
let also $\lambda_{kj}=\lambda_{jk}$. Then
\[
 \abs{\beta^0([a]_j,[b]_k)}\le\lambda_{jk}\norm{\beta_K}\norm a\norm b
 \qquad(a,b\in K,\ 0\le j,k<D').
\]
Indeed, since $\beta^0$ is symmetric, we may assume that $j\le k$, and then we
use (a). For $j=0$ the bound holds because $\varphi_0=1-z$. Let
$1\le j\le D-2$. By \eqref{one:eq:h} and \eqref{one:eq:factors}, $\varphi_j$ is
congruent modulo $z^d$ to the product of the $r$ power series
$(1-\omega_\ell z)^{-1}$, $j\le\ell\le D-2$, with
$\abs{\omega_\ell}\le\frac\tau2$. Hence
$\abs{\varphi_{j,i}}\le\binom{r+i-1}i\bigl(\frac\tau2\bigr)^i$ for $i<d$; and
$t^i=0$ for $i\ge d$.

Since $\lambda_{jk}=\lambda_{kj}$, it follows from Lemma~\ref{lem:formnorm}(a),
for the decomposition of $K^{D'}$ into its slots, that $\norm{\beta^0}$ is at
most $\norm{\beta_K}$ times the largest of the sums $\sum_k\lambda_{jk}$,
$0\le j<D'$. For $j=0$ the sum is $1+\varrho^{D-1}(1+2/\tau)$, and for
$j=D-1$ it is $1$. For $1\le j\le D-2$ it is at most
$\varrho^r(1-\vartheta)^{-r}\le\varrho/(1-\vartheta)\le\varrho/\tau$, because
$\varrho\le1-\vartheta$, $r\ge1$, and $\tau\le1-\vartheta$. Finally, let
$j=D-1+N$ with $N\ge1$ be a slot of the tail. The terms for the slots
$k=D-1-r$ with $1\le r\le D-2$, for which $i=N-r$, add up to at most
\[
 \sum_{r=1}^N\binom{N-1}{N-r}\varrho^r\vartheta^{N-r}
 =\varrho\,(\varrho+\vartheta)^{N-1}\le\varrho ,
\]
the term for $k=0$ is at most $2\varrho^{D-1}/\tau$, and the other terms are
$0$. Since $\varrho\le1$ and $\tau\le1$, all these sums are at most
$1+\varrho\,(1+2/\tau)\le1+4\varrho/\tau$. This proves (c).

(d) is Lemma~\ref{one:lem:normalform}(a) and~(c), with (b) and (c);
recall that $V$ is an isometry.
\end{proof}

\begin{corollary}[the step with a tail and a form]\label{one:cor:P}
Let $(K,t,e)$ be a block with $\norm t<1$, let $0<\tau\le1-\norm t$ and
$\delta>0$, and let $\beta_K$ be a bilinear form on $K$ which is balanced
for $t$. Then there are a step as in
Definition~\textup{\ref{one:def:step}}, with $m=D$, and a bilinear form
$\beta$ on $K^{D'}$ such that \textup{(a)}--\textup{(c)} of
Proposition~\textup{\ref{one:prop:nrs}} hold, $\beta$ is balanced for $S$,
and
\[
 \norm\beta\le(1+\delta)\norm{\beta_K},\qquad
 \abs{\beta(Va,Vb)-\beta_K(a,b)}\le\delta\norm{\beta_K}\norm a\norm b
 \quad(a,b\in K).
\]
\end{corollary}

\begin{proof}
Choose, in this order: an integer $D\ge2d+2$ and numbers
$\omega_1,\dots,\omega_{D-2}$ as in \eqref{one:eq:factors}, which exist by
Lemma~\ref{lem:factors} with $\tau_*=\tau/2$; the number
$\varrho=\min\{\tau,\delta\tau/8\}$, so that $\varrho\le1-\norm t$ and
$4\varrho/\tau\le\delta/2$; and $m=D$. This
fixes $x$, $y$, the basis $(f_{ij})$, the operator $\Gamma$, the function
$\Omega$ of \eqref{one:eq:Omega}, and the form $\gamma_\Omega$. Then
choose $\eps>0$ with $\eps\norm\Gamma\le\tau$ and
$\eps\norm{\gamma_\Omega}\le\frac\delta2\norm{\beta_K}$; if $\beta_K=0$, then
$\Omega=0$ and $\gamma_\Omega=0$, so that every $\eps$ satisfies the second
condition. Let $\beta$ be the form of Theorem~\ref{one:thm:form}; its
part~(d) gives the two estimates. The number $\mu$ of
Proposition~\ref{one:prop:nrs} is produced after $\eps$.
\end{proof}

\section{The exponential conversion step}\label{sec:conversion}

In this section we construct the passage from $K_n$ to $K_{n+1}$ at a
conversion level of a tower of norm type, the exponential conversion step
(Definition~\ref{def:expconv}). It has to provide what hypothesis (N6) of
Definition~\ref{def:normtower} requires, the hypothesis by which cyclic
vectors become hypercyclic (Theorem~\ref{thm:normtower}(c) and~(d)). In
Section~\ref{subsec:expconv} we show that there is such a step for every block
$(K,t,e)$ with $\norm t\le1$, every polynomial $q$ with $q(0)\ne0$, and each
of the two signs (Theorem~\ref{thm:expconv}), and that it gives what
Definition~\ref{def:normtower} asks of a conversion level
(Lemma~\ref{lem:convlevel}). In Section~\ref{subsec:conv-form} we show that
the step can be chosen together with a balanced form
(Proposition~\ref{one:prop:convform}). The results are applied at the odd
levels of the construction in Section~\ref{subsec:construction}.

\subsection{Definition and existence}\label{subsec:expconv}

We begin with the definition and with the meaning of its three conditions.
Then we describe the three stages of the construction and the order of the
choices, before the stages are carried out one after the other.

\begin{definition}\label{def:expconv}
Let $(K,t,e)$ be a block, $q$ a polynomial, $\sigma\in\{1,-1\}$, and
$\eta>0$. An \emph{exponential conversion step for $(K,t,e)$ with target
$q$, sign $\sigma$, and tolerance $\eta$} consists of a block $(E,S,v)$, an
isometry $J\colon K\to E$, and an integer $c\ge1$ such that
\begin{enumerate}[label=(X\arabic*),leftmargin=3.2em]
\item $\norm{S-JtJ^*}\le\eta$;
\item $\max\bigl\{\norm{e^{\sigma cS}J-Jq(t)},
 \norm{(e^{\sigma cS})^*J-Jq(t)^*}\bigr\}\le\eta$;
\item $\norm{e^{\sigma cS}}\le\max\{1,\norm{q(t)}\}+\eta$.
\end{enumerate}
\end{definition}

The space $E$ contains the copy $JK$ of $K$. The operator $JtJ^*$ acts on
this copy as $t$ acts on $K$, and it is $0$ on $E\ominus JK$. So (X1) says
that $S$ is a perturbation, small in norm, of one copy of $t$ and a zero
operator; in particular $\norm S\le\norm t+\eta$. By (X2), the power
$e^{\sigma cS}$ of $e^{\sigma S}$ acts on $JK$ almost as $q(t)$ acts on $K$,
and its adjoint acts there almost as $q(t)^*$; by (X3), its norm is not much
larger than $\max\{1,\norm{q(t)}\}$. The bound in (X3) cannot be improved by
more than $2\eta$. Indeed, $S$ is nilpotent, so $1$ is the only point of the
spectrum of $e^{\sigma cS}$, and
$\norm{e^{\sigma cS}}\ge\norm{e^{\sigma cS}J}\ge\norm{q(t)}-\eta$ by (X2);
hence $\norm{e^{\sigma cS}}\ge\max\{1,\norm{q(t)}\}-\eta$. Condition (X1)
takes the place of (L1) and (L2) of~\cite[Definition~3.1]{W1}, and (X2) and
(X3) correspond to (L3) and (L4) there, with the power $e^{\sigma cS}$ of
$e^{\sigma S}$ in place of a power of an affine function of $S$.

The construction has three stages, like that of~\cite[Section~6]{W1}.
Let $(K,t,e)$ be a block of dimension $d$ with $\norm t\le1$, and let a
target $q$ with $q(0)\ne0$, a sign $\sigma$, and a tolerance $\eta\in(0,1]$
be given.

\emph{First stage: the model.} As in~\cite{W1}, we start from an elementary
remark: if $S_0$ is a diagonalizable operator, and all its eigenvalues
$\zeta$ satisfy the equation $e^{\sigma c\zeta}=q(\zeta)$, then
$e^{\sigma cS_0}=q(S_0)$ holds exactly. If $c$ is large, this equation has
$d$ distinct solutions $\zeta_1,\dots,\zeta_d$ whose moduli are at most a
constant times $1/c$; this is where the hypothesis $q(0)\ne0$ is used
(Lemma~\ref{lem:roots}). To $t$ we add the operator which is diagonal, with
the entries $\zeta_k$, in an orthonormal basis of $K$ in which the matrix of
$t$ is strictly upper triangular. This gives an operator $S_0$ on $K$, the
\emph{model}, which has the eigenvalues $\zeta_k$ and is close to $t$ in norm
(Lemma~\ref{lem:model}).

\emph{Second stage: a nilpotent operator.} A block requires a nilpotent
operator, and the model is not nilpotent, unless $d=1$ and $\zeta_1=0$. We
replace it by a nilpotent operator $Q$ on a larger space $K\oplus G^\circ$
which is close in norm to $S_0\oplus Y$, for an operator $Y$ on $G^\circ$ of
small norm such that the norm of $e^{\sigma cY}$ is under control
(Proposition~\ref{prop:expnil}(i) and~(ii); part~(iii) concerns balanced forms
and is used only in Section~\ref{subsec:conv-form}). This rests on nilpotent
operators $N_\zeta$ for which a given number $\zeta$ is almost an eigenvalue
and for which the norms of the operators $e^{sN_\zeta}$, $s$ real, are not
much larger than $\max\{1,\abs{e^{s\zeta}}\}$ (Lemma~\ref{lem:lognil}).

\emph{Third stage: the new block.} The vector $e$ is in general not cyclic
for $Q$. So we restrict $Q$ to the subspace $E$ spanned by the vectors
$Q^je$, $j\ge0$. The new block consists of $E$, the operator $S=Q|_E$, and
the vector $e$. The isometry $J$ of $K$ into $E$ is close to the inclusion of
$K$ into $K\oplus G^\circ$ (Theorem~\ref{thm:expconv}).

\emph{The order of the choices.} The exponent $c$ is chosen in the first
stage, and the model with it; all conditions on $c$ are lower bounds in
terms of the given data. The error which we allow in the second stage is
chosen afterward, because it has to be small in terms of $c$ and of the
model: our estimate for $e^{\sigma cQ}$ multiplies an error in $Q$ by
$c\,e^{3c}$, and the construction of $Q$ uses a basis of eigenvectors of
$S_0$, for whose condition number we have no bound. The last choice is that
of the dimension $N$ of the spaces on which the operators $N_\zeta$ act; the
error of the second stage is as small as we wish if $N$ is large. So every
choice depends only on the earlier ones and restricts none of them.

We begin with the model. The first lemma, the counterpart
of~\cite[Lemma~6.4]{W1}, provides its eigenvalues; we shall use it with
$m=\dim K$.

\begin{lemma}\label{lem:roots}
Let $q$ be a polynomial with $q(0)\ne0$, and let $m\ge1$ be an integer.
There are numbers $b>0$ and $c_1\ge1$ such that for every real number
$c\ge c_1$ and each $\sigma\in\{1,-1\}$ the equation
$e^{\sigma c\zeta}=q(\zeta)$ has at least $m$ distinct solutions in the disc
$\{\zeta:\abs\zeta\le b/c\}$.
\end{lemma}

\begin{proof}
Taking logarithms, we replace the equation by $m$ fixed point equations, one
for each of $m$ multiples of $2\pi i$; if $c$ is large, each of them is the
fixed point equation of a contraction. Choose $r_0\in(0,1]$ such that $q$ has
no zero in the disc $\abs\zeta<2r_0$, and fix an analytic branch $\log q$ of
the logarithm of $q$ in this disc. Let $M_0$ and $M_1$ be the maxima of
$\abs{\log q}$ and of $\abs{(\log q)'}$ on the closed disc
$B=\{\zeta:\abs\zeta\le r_0\}$, and put
\[
 b=M_0+2\pi m,\qquad c_1=\max\{1,b/r_0,2M_1\}.
\]
Let $c\ge c_1$, $\sigma\in\{1,-1\}$, and $0\le j<m$. For $\zeta\in B$ let
$\Psi_j(\zeta)=\sigma\bigl(\log q(\zeta)+2\pi ij\bigr)/c$. Then
$\abs{\Psi_j(\zeta)}\le b/c\le r_0$ and
$\abs{\Psi_j(\zeta)-\Psi_j(\zeta')}\le(M_1/c)\abs{\zeta-\zeta'}\le\frac12
\abs{\zeta-\zeta'}$ for $\zeta,\zeta'\in B$. So $\Psi_j$ is a contraction
of $B$ into itself, and it has a fixed point $\zeta^{(j)}\in B$. Then
$\abs{\zeta^{(j)}}=\abs{\Psi_j(\zeta^{(j)})}\le b/c$, and
$\sigma c\,\zeta^{(j)}=\log q(\zeta^{(j)})+2\pi ij$ because $\sigma^2=1$;
hence $e^{\sigma c\zeta^{(j)}}=q(\zeta^{(j)})$. The number $j$ is determined
by $\zeta^{(j)}$, since
$2\pi ij=\sigma c\,\zeta^{(j)}-\log q(\zeta^{(j)})$; so the $m$ solutions
are distinct.
\end{proof}

The next lemma provides the model itself. It says that $t$ can be given
prescribed distinct eigenvalues by a perturbation whose norm is the largest of
their moduli.

\begin{lemma}\label{lem:model}
Let $t$ be a nilpotent operator on a Hilbert space $K$ of dimension $d$,
let $h$ be an entire function, and let $\zeta_1,\dots,\zeta_d$ be distinct
zeros of $h$. Then there is an operator $S_0$ on $K$ which is
diagonalizable with the eigenvalues $\zeta_1,\dots,\zeta_d$ and satisfies
\[
 \norm{S_0-t}=\max_k\abs{\zeta_k}\qquad\text{and}\qquad h(S_0)=0 .
\]
In particular, if $q$ is a polynomial, $\sigma\in\{1,-1\}$, $c$ is a real
number, and $e^{\sigma c\zeta_k}=q(\zeta_k)$ for all $k$, then
$e^{\sigma cS_0}=q(S_0)$. One such operator is given by
$S_0\varphi_k=t\varphi_k+\zeta_k\varphi_k$ for every $k$, where
$\varphi_1,\dots,\varphi_d$ is any orthonormal basis of $K$ such that
$t\varphi_k$ lies in the span of $\varphi_1,\dots,\varphi_{k-1}$ for every
$k$.
\end{lemma}

\begin{proof}
Since $t$ is nilpotent, there is an orthonormal basis
$\varphi_1,\dots,\varphi_d$ of $K$ such that $t\varphi_k$ lies in the span
of $\varphi_1,\dots,\varphi_{k-1}$ for every $k$ (choose an orthonormal
basis adapted to the flag $\ker t\subseteq\ker t^2\subseteq\cdots$). Fix any
such basis, and let $S_0$ be the operator on $K$ with
$S_0\varphi_k=t\varphi_k+\zeta_k\varphi_k$ for every $k$. The operator
$S_0-t$ is diagonal in the orthonormal basis $(\varphi_k)$, with the entries
$\zeta_k$; so $\norm{S_0-t}=\max_k\abs{\zeta_k}$. The matrix of $S_0$ in this
basis is upper triangular with the diagonal entries
$\zeta_1,\dots,\zeta_d$. These are distinct, so $S_0$ has $d$ distinct
eigenvalues, and $K$ has a basis of eigenvectors of $S_0$. The operator
$h(S_0)$ multiplies the eigenvector for the eigenvalue $\zeta_k$ by
$h(\zeta_k)=0$; hence $h(S_0)=0$. The assertion on $q$ is the case
$h(z)=e^{\sigma cz}-q(z)$.
\end{proof}

We turn to the second stage. The nilpotent operators which it needs are
functions of a truncated shift.

\emph{The truncated shift and the flip.} For an integer $N\ge1$ let
$u_0,\dots,u_{N-1}$ be the standard basis of $\C^N$, let $U_N$ be the
truncated shift on $\C^N$, that is, $U_Nu_j=u_{j+1}$ for $j<N-1$ and
$U_Nu_{N-1}=0$, and let $\cC$ be the antilinear flip
\[
 \cC\Bigl(\sum_{j<N}x_ju_j\Bigr)=\sum_{j<N}\overline{x_j}\,u_{N-1-j} ,
\]
as in~\cite[Section~6.4]{W1}. Thus $\cC^2=I$ and
$\ip{\cC x}{\cC x'}=\ip{x'}x$; in particular, $\cC$ preserves norms. For
$j\ge1$ we have $\cC U_N\cC u_j=\cC U_Nu_{N-1-j}=\cC u_{N-j}=u_{j-1}$, and
$\cC U_N\cC u_0=\cC U_Nu_{N-1}=0$. So the linear operator $\cC U_N\cC$
equals $U_N^*$, and since $\cC$ is antilinear with $\cC^2=I$,
\begin{equation}\label{eq:flip}
 \cC\,p(U_N)\,\cC=p(U_N)^*\qquad\text{for every polynomial }p
\end{equation}
\cite[Lemma~6.6(a)]{W1}. So the flip turns a statement about a polynomial in
$U_N$ into one about its adjoint. In the proof of
Proposition~\ref{prop:expnil}(iii) it also provides the balanced forms on the
spaces $\C^N$.

\emph{Functions of the truncated shift.} If $F$ is a function which is
analytic in a neighborhood of the closed unit disc, with the Taylor
coefficients $[F]_k$ at $0$, we put $F(U_N)=\sum_{k<N}[F]_kU_N^k$. Since
$U_N^N=0$, the map $F\mapsto F(U_N)$ is linear and multiplicative. Moreover
\begin{equation}\label{eq:vN}
 \norm{F(U_N)}\le\max_{\abs z=1}\abs{F(z)} .
\end{equation}
This is von Neumann's inequality for the contraction $U_N$; here is the
proof in this case. Identify $u_j$ with the function $z^j$ on the unit
circle. Then $\C^N$ becomes a subspace of the space $L^2$ of the unit circle
with the normalized arc length measure, in which the functions $z^j$,
$j\in\mathbb Z$, are orthonormal. For $k\ge0$ and $j<N$ the orthogonal
projection of the function $z^kz^j$ onto $\C^N$ is $z^{j+k}$ if $j+k<N$, and
$0$ otherwise; that is, it is $U_N^ku_j$. So for every polynomial $p$ and
every $x\in\C^N$ the vector $p(U_N)x$ is the orthogonal projection of the
function $px$ onto $\C^N$, and
$\norm{p(U_N)x}\le\norm{px}\le\max_{\abs z=1}\abs{p(z)}\,\norm x$. Finally,
let $p$ be a partial sum of the Taylor series of $F$ which contains all the
terms of degree less than $N$. Then $p(U_N)=F(U_N)$, and these partial sums
converge to $F$ uniformly on the closed unit disc.

\emph{The operators $N_\zeta$.} Let $\zeta$ be a complex number. We look for a
function $f$ such that the operator $N_\zeta=f(U_N)$ has the properties
described above: it is nilpotent, $\zeta$ is almost an eigenvalue, and for real
$s$ the norm of $e^{sN_\zeta}$ is not much larger than
$\max\{1,\abs{e^{s\zeta}}\}$. The operator $f(U_N)$ is nilpotent if $f(0)=0$.
The unit vector $y=N^{-1/2}\sum_{j<N}u_j$ satisfies $U_Ny-y=-N^{-1/2}u_0$; so
for large $N$ it is almost an eigenvector of $U_N$ for the number $1$, and of
$f(U_N)$ for the number $f(1)$. Hence we want $f(1)=\zeta$. Finally,
$e^{sf(U_N)}$ is the value at $U_N$ of the function $e^{sf}$, so by
\eqref{eq:vN} its norm is at most the maximum of $e^{\re(sf(z))}$ over the unit
circle. The function $z\mapsto e^{\re(sz)}$ is at most
$\max\{1,\abs{e^{s\zeta}}\}$ on the segment from $0$ to $\zeta$. So it suffices
that $f$ maps the closed unit disc into a thin neighborhood of this segment.

A multiple of the function $\log\frac1{1-rz}$, where $0<r<1$ and $r$ is close
to $1$, does all this. The function vanishes at $0$, and it maps the closed
unit disc into a rectangle of height less than $\pi$ which extends from
$-\log2$ on the left to the value at the point $1$ on the right (see
\eqref{eq:box} below). This value tends to infinity as $r\to1$, and so the
rectangle becomes thin in comparison with its length. We take $r=1-e^{-a}$, so
that the value at $1$ is $a$, and multiply the function by $\zeta/a$.

\begin{lemma}\label{lem:lognil}
Let $a\ge1$, $r=1-e^{-a}$, and
\[
 \ell_r(z)=\log\frac1{1-rz}=\sum_{k\ge1}\frac{r^k}k\,z^k\qquad
 (\abs z<1/r).
\]
For an integer $N\ge1$ and $\zeta\in\C$ let
\[
 N_\zeta=\frac\zeta a\,\ell_r(U_N)
 =\frac\zeta a\sum_{k=1}^{N-1}\frac{r^k}k\,U_N^k ,
\]
an operator on $\C^N$; here $U_N$, the flip $\cC$, and the basis
$u_0,\dots,u_{N-1}$ of $\C^N$ are those introduced above. Then:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $N_\zeta^N=0$, $\cC N_\zeta\cC=N_\zeta^*$, and
 $\norm{N_\zeta}\le\abs\zeta$.
\item For every real number $s$,
 \[
  \norm{e^{sN_\zeta}}\le\exp\Bigl(\max\{0,\re(s\zeta)\}
  +\frac{2\abs{s\zeta}}a\Bigr).
 \]
\item The unit vector $y=N^{-1/2}\sum_{j<N}u_j$ satisfies $\cC y=y$ and
 \[
  \norm{N_\zeta y-\zeta y}=\norm{N_\zeta^*y-\bar\zeta y}
  \le\frac{\abs\zeta}a\,e^a\,N^{-1/2} .
 \]
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\abs z\le1$. The number $1-rz$ lies in the closed disc with center $1$
and radius $r<1$, and $\ell_r(z)=-\operatorname{Log}(1-rz)$ with the
principal branch of the logarithm. So
\begin{equation}\label{eq:box}
 -\log2\le-\log(1+r)\le\re\ell_r(z)\le-\log(1-r)=a,\qquad
 \abs{\operatorname{Im}\ell_r(z)}\le\arcsin r<\frac\pi2 ,
\end{equation}
and $\ell_r(1)=a$.

(a) The power series $\ell_r$ has no constant term, so $N_\zeta=U_Np(U_N)$
for a polynomial $p$, and $N_\zeta^N=U_N^Np(U_N)^N=0$. The second assertion
holds by \eqref{eq:flip}, because $N_\zeta$ is a polynomial in $U_N$. Since
$\norm{U_N}\le1$ and $\sum_{k\ge1}r^k/k=\ell_r(1)=a$, the triangle inequality
gives $\norm{N_\zeta}\le\abs\zeta$.

(b) Let $F(z)=\exp\bigl((s\zeta/a)\,\ell_r(z)\bigr)$, an analytic function
in the disc $\abs z<1/r$. Then $e^{sN_\zeta}=F(U_N)$. Indeed, the
partial sums of the series $\sum_k\bigl((s\zeta/a)\ell_r\bigr)^k/k!$
converge to $F$ uniformly on the closed unit disc. Since the map
$F\mapsto F(U_N)$ is linear and multiplicative, their values at $U_N$ are
the partial sums of the series $\sum_k(sN_\zeta)^k/k!$, which converge to
$e^{sN_\zeta}$; and by \eqref{eq:vN} these values also converge to
$F(U_N)$. Now let $\abs z=1$. By
\eqref{eq:box},
$\re(s\zeta)\,\re\ell_r(z)\le\max\{0,\re(s\zeta)\}\,a+\abs{\re(s\zeta)}\log2$
and
$\abs{\operatorname{Im}(s\zeta)\operatorname{Im}\ell_r(z)}
\le\abs{\operatorname{Im}(s\zeta)}\frac\pi2$, so that
\[
 \re\bigl(s\zeta\,\ell_r(z)\bigr)
 \le\max\{0,\re(s\zeta)\}\,a+\abs{\re(s\zeta)}\log2
 +\abs{\operatorname{Im}(s\zeta)}\tfrac\pi2
 \le\max\{0,\re(s\zeta)\}\,a+2\abs{s\zeta} ,
\]
because $\abs{\re(s\zeta)}\log2+\abs{\operatorname{Im}(s\zeta)}\frac\pi2
\le\abs{s\zeta}(\log^22+\frac{\pi^2}4)^{1/2}\le2\abs{s\zeta}$, by the
Cauchy--Schwarz inequality. Hence
$\abs{F(z)}\le\exp(\max\{0,\re(s\zeta)\}+2\abs{s\zeta}/a)$, and
\eqref{eq:vN} gives (b).

(c) Clearly $\norm y=1$ and $\cC y=y$, and $U_Ny-y=-N^{-1/2}u_0$. So
$\norm{U_N^ky-y}=\bigl\lVert\sum_{i<k}U_N^i(U_Ny-y)\bigr\rVert\le kN^{-1/2}$
for $k\ge1$. Since $a=\ell_r(1)=\sum_{k\ge1}r^k/k$,
\[
 \norm{\ell_r(U_N)y-ay}
 =\Bigl\lVert\sum_{k\ge1}\frac{r^k}k(U_N^ky-y)\Bigr\rVert
 \le N^{-1/2}\sum_{k\ge1}r^k=N^{-1/2}\frac r{1-r}\le e^aN^{-1/2} .
\]
Multiplying by
$\zeta/a$ gives the bound for $\norm{N_\zeta y-\zeta y}$. Finally
$N_\zeta^*y-\bar\zeta y=\cC N_\zeta\cC y-\bar\zeta\,\cC y
=\cC(N_\zeta y-\zeta y)$ by (a), and $\cC$ preserves norms.
\end{proof}

If $a$ is large and $\abs{s\zeta}$ remains bounded, the bound in (b) is close
to $\max\{1,\abs{e^{s\zeta}}\}$. The price is the factor $e^a$ in (c), and it
is compensated by a large $N$; so $a$ is chosen before $N$.

The next proposition is the second stage. It puts operators $N_\zeta$ in
place of the eigenvalues of a diagonalizable operator $S_0$. We shall apply it
to the model. If $\beta'$ and $\beta''$ are bilinear forms on Hilbert spaces
$E'$ and $E''$, we write $\beta'\oplus\beta''$ for the bilinear form on
$E'\oplus E''$ which is $\beta'$ on $E'\times E'$, is $\beta''$ on
$E''\times E''$, and vanishes on $E'\times E''$ and on $E''\times E'$.

\begin{proposition}\label{prop:expnil}
Let $S_0$ be an operator on a Hilbert space $E_0$ of dimension $d$ which is
diagonalizable with $d$ distinct eigenvalues $\zeta_1,\dots,\zeta_d$, and
let $\rho_0\ge\max_k\abs{\zeta_k}$. Let $\sigma\in\{1,-1\}$, let $c\ge1$ be
a real number, and let $\delta,\gamma\in(0,1]$. Then there are a
finite-dimensional Hilbert space $G^\circ$, an operator $Y$ on $G^\circ$,
and a nilpotent operator $Q$ on $E_0\oplus G^\circ$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\norm{Q-S_0\oplus Y}\le\gamma$;
\item $\norm Y\le\rho_0$, and $\norm{e^{\sigma cY}}\le
 e^\delta\max_k\max\{1,\abs{e^{\sigma c\zeta_k}}\}+\gamma$;
\item for every bilinear form $\hat\beta$ on $E_0$ which is balanced for
 $S_0$ there is a bilinear form $\beta^\circ$ on $G^\circ$ such that
 $\hat\beta\oplus\beta^\circ$ is balanced for $Q$ and
 $\norm{\hat\beta\oplus\beta^\circ}\le\norm{\hat\beta}$.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof follows that of~\cite[Proposition~6.7]{W1}, with the operators of
Lemma~\ref{lem:lognil} in place of those of~\cite[Lemma~6.6]{W1}. The
orthogonal sum of the operators $N_{\zeta_k}$ is nilpotent. By
Lemma~\ref{lem:lognil}(c) it is, up to a small error, the orthogonal sum of
the diagonal operator with the entries $\zeta_k$ and of an operator $Y$, and a
similarity carries the diagonal operator to $S_0$. The forms in (iii) come from
the flip $\cC$.

Let $w_1,\dots,w_d$ be unit vectors with $S_0w_k=\zeta_kw_k$, let
$Z\colon\C^d\to E_0$ be the invertible linear map which sends the $k$th
standard basis vector to $w_k$, and let $\cond(Z)=\norm Z\norm{Z^{-1}}$. Since
$Z$ maps the standard basis vectors to unit vectors, $\norm Z\ge1$ and
$\norm{Z^{-1}}\ge1$. Put
\[
 a=\max\{1,2c\rho_0/\delta\},\qquad
 \gamma_0=\frac\gamma{3\max\{\cond(Z),\,c\,e^{c(\rho_0+1)}\}} ,
\]
and then choose an integer $N\ge2$ with $\rho_0e^aN^{-1/2}\le\gamma_0$. For each
$k$ let $G_k=\C^N$, with the operator $N_k=N_{\zeta_k}$ of
Lemma~\ref{lem:lognil} (for these $a$ and $N$) and the vector $y_k=y$ of
its part~(c). Since $a\ge1$ and $\abs{\zeta_k}\le\rho_0$,
\begin{equation}\label{eq:approx}
 \norm{N_ky_k-\zeta_ky_k}=\norm{N_k^*y_k-\bar\zeta_ky_k}\le\gamma_0 ,
 \qquad\norm{N_k}\le\rho_0 .
\end{equation}
Write $G_k=\C y_k\oplus G_k^\circ$ with $G_k^\circ=y_k^\perp$, and let
$Y_k$ be the compression of $N_k$ to $G_k^\circ$. With respect to this
decomposition the operator $N_k-(\zeta_k\oplus Y_k)$ has the entries
\[
 \ip{N_ky_k-\zeta_ky_k}{y_k},\qquad
 P_{G_k^\circ}(N_ky_k-\zeta_ky_k),\qquad
 x\mapsto\ip x{N_k^*y_k-\bar\zeta_ky_k}\ \ (x\in G_k^\circ),
\]
and a zero entry in the corner belonging to $G_k^\circ$; here
$P_{G_k^\circ}$ is the orthogonal projection of $G_k$ onto $G_k^\circ$. By
\eqref{eq:approx} each entry has norm at most $\gamma_0$, so
\begin{equation}\label{eq:3gamma0}
 \norm{N_k-(\zeta_k\oplus Y_k)}\le3\gamma_0 .
\end{equation}
Let $G=\bigoplus_kG_k$ and $G^\circ=\bigoplus_kG_k^\circ$, and let
\[
 \widetilde N=\bigoplus_kN_k\ \text{on }G,\qquad
 Y=\bigoplus_kY_k\ \text{on }G^\circ .
\]
The vectors $y_1,\dots,y_d$ are orthonormal in $G$. We identify their span
with $\C^d$, the vector $y_k$ being the $k$th standard basis vector. Thus
$G=\C^d\oplus G^\circ$, $Zy_k=w_k$, and $Z^{-1}S_0Zy_k=\zeta_ky_k$. Let
$\widetilde Z=Z\oplus I\colon\C^d\oplus G^\circ\to E_0\oplus G^\circ$ and
\[
 Q=\widetilde Z\,\widetilde N\,\widetilde Z^{-1} .
\]
The operator $Q$ is nilpotent, because $\widetilde N$ is, by
Lemma~\ref{lem:lognil}(a).

(i) The operator $\widetilde N-(Z^{-1}S_0Z\oplus Y)$ is the orthogonal sum
of the operators $N_k-(\zeta_k\oplus Y_k)$; so its norm is at most
$3\gamma_0$, by \eqref{eq:3gamma0}. Since
$\widetilde Z(Z^{-1}S_0Z\oplus Y)\widetilde Z^{-1}=S_0\oplus Y$ and
$\norm{\widetilde Z}\norm{\widetilde Z^{-1}}=\cond(Z)$, we get
$\norm{Q-S_0\oplus Y}\le3\gamma_0\cond(Z)\le\gamma$.

(ii) A compression does not increase the norm, so
$\norm{Y_k}\le\norm{N_k}\le\rho_0$. Next,
$e^{\sigma c(\zeta_k\oplus Y_k)}=e^{\sigma c\zeta_k}\oplus e^{\sigma cY_k}$,
so $\norm{e^{\sigma cY_k}}\le\norm{e^{\sigma c(\zeta_k\oplus Y_k)}}$. By
\eqref{eq:exp} for the operators $\sigma cN_k$ and
$\sigma c(\zeta_k\oplus Y_k)$, by \eqref{eq:3gamma0}, \eqref{eq:approx}, and
$3\gamma_0\le1$,
\[
 \norm{e^{\sigma c(\zeta_k\oplus Y_k)}-e^{\sigma cN_k}}
 \le3c\gamma_0\,e^{c\rho_0+3c\gamma_0}\le3c\gamma_0\,e^{c(\rho_0+1)}
 \le\gamma .
\]
By Lemma~\ref{lem:lognil}(b) with $s=\sigma c$, and since
$2c\abs{\zeta_k}/a\le2c\rho_0/a\le\delta$,
\[
 \norm{e^{\sigma cN_k}}\le\exp\bigl(\max\{0,\re(\sigma c\zeta_k)\}+\delta
 \bigr)=e^\delta\max\{1,\abs{e^{\sigma c\zeta_k}}\} .
\]
Since $\norm Y=\max_k\norm{Y_k}$ and
$\norm{e^{\sigma cY}}=\max_k\norm{e^{\sigma cY_k}}$, this proves (ii).

(iii) Let $\hat\beta$ be a bilinear form on $E_0$ which is balanced for $S_0$.
Since the eigenvalues $\zeta_k$ are distinct and
$\zeta_k\hat\beta(w_k,w_{k'})=\hat\beta(S_0w_k,w_{k'})
=\hat\beta(w_k,S_0w_{k'})=\zeta_{k'}\hat\beta(w_k,w_{k'})$,
\[
 \hat\beta(w_k,w_{k'})=0\quad(k\ne k'),\qquad
 \abs{\hat\beta(w_k,w_k)}\le\norm{\hat\beta} .
\]
By Lemma~\ref{lem:lognil}(a), $N_k^*\cC=\cC N_k$. Hence
$\ip{N_kx}{\cC x'}=\ip x{N_k^*\cC x'}=\ip x{\cC N_kx'}$ for
$x,x'\in\C^N$: the bilinear form $(x,x')\mapsto\ip x{\cC x'}$ on $\C^N$ is
balanced for $N_k$. Its norm is at most $1$, because $\cC$ preserves
norms. So the form
\[
 \beta_{\widetilde N}\bigl((x_k)_k,(x'_k)_k\bigr)
 =\sum_k\hat\beta(w_k,w_k)\,\ip{x_k}{\cC x'_k}
\]
on $G$ is balanced for $\widetilde N$, and
$\norm{\beta_{\widetilde N}}\le\max_k\abs{\hat\beta(w_k,w_k)}
\le\norm{\hat\beta}$ by Lemma~\ref{lem:formnorm}(b). Consequently the form
\[
 \beta_Q(x,x')=\beta_{\widetilde N}(\widetilde Z^{-1}x,\widetilde Z^{-1}x')
\]
on $E_0\oplus G^\circ$ is balanced for
$Q=\widetilde Z\,\widetilde N\,\widetilde Z^{-1}$.

This definition gives no useful bound for $\norm{\beta_Q}$, because
$\cond(Z)$ may be large. But let $\beta^\circ$ be the restriction of
$\beta_{\widetilde N}$ to $G^\circ\times G^\circ$. We claim that
\[
 \beta_Q=\hat\beta\oplus\beta^\circ .
\]
On $G^\circ\times G^\circ$ this holds because $\widetilde Z$ is the
identity on $G^\circ$. Next, $\widetilde Z^{-1}w_k=y_k$, so that
$\beta_Q(w_k,w_{k'})=\beta_{\widetilde N}(y_k,y_{k'})$, which is $0$ for
$k\ne k'$ and equals
$\hat\beta(w_k,w_k)\ip{y_k}{\cC y_k}=\hat\beta(w_k,w_k)$ for $k=k'$,
because $\cC y_k=y_k$ by Lemma~\ref{lem:lognil}(c). In both cases this is
$\hat\beta(w_k,w_{k'})$; so $\beta_Q=\hat\beta$ on $E_0\times E_0$, because
the vectors $w_k$ span $E_0$. Finally, the flip $\cC$ fixes $y_k$ and satisfies
$\ip{\cC x}{\cC x'}=\ip{x'}x$, so it maps $G_k^\circ=y_k^\perp$ onto
itself. Hence, if $x^\circ=(x^\circ_k)_k\in G^\circ$, then
\[
 \beta_Q(w_k,x^\circ)=\hat\beta(w_k,w_k)\ip{y_k}{\cC x^\circ_k}=0
 \qquad\text{and}\qquad
 \beta_Q(x^\circ,w_k)=\hat\beta(w_k,w_k)\ip{x^\circ_k}{\cC y_k}=0 .
\]
This proves the claim. Since
$\norm{\beta^\circ}\le\norm{\beta_{\widetilde N}}\le\norm{\hat\beta}$,
Lemma~\ref{lem:formnorm}(b) now gives
$\norm{\hat\beta\oplus\beta^\circ}
\le\max\{\norm{\hat\beta},\norm{\beta^\circ}\}=\norm{\hat\beta}$.
\end{proof}

We now put the stages together. The third one is Step~3 of the proof of the
following theorem.

\begin{theorem}\label{thm:expconv}
Let $(K,t,e)$ be a block with $\norm t\le1$, let $q$ be a polynomial with
$q(0)\ne0$, $\sigma\in\{1,-1\}$, $\eta\in(0,1]$, and let $c_0\ge1$ be an
integer. Then there is an exponential conversion step for $(K,t,e)$ with
target $q$, sign $\sigma$, and tolerance $\eta$, whose integer $c$ is at
least $c_0$.
\end{theorem}

\begin{proof}
The third stage is that of the proof of~\cite[Theorem~6.8]{W1}.
Step~0 fixes the parameters, Steps~1, 2, and~3 are the three stages, and
Step~4 is the verification of (X1)--(X3). The parameters are chosen in this
order: $\delta$ and $\eps_Q$; then $c$, with the numbers $\zeta_k$ and the
operator $S_0$; then $\gamma$; then, inside Proposition~\ref{prop:expnil},
$a$, $\gamma_0$ (which depends on the eigenvectors of $S_0$), and $N$. Every
condition on $c$ holds for all large $c$, and $N$ is only bounded below.

Let $d=\dim K$, let $\kappa$ be the constant of the block
(Section~\ref{subsec:blocks}), and put
\[
 M=\max\{1,\norm{q(t)}\},\qquad\Lambda_q=\sum_{k\ge1}k\abs{q_k}2^{k-1}
 \quad\text{for }q=\sum_kq_kz^k .
\]
Since $t$ has the eigenvalue $0$, the number $q(0)$ is an eigenvalue of
$q(t)$, and so
\begin{equation}\label{eq:q0}
 \abs{q(0)}\le\norm{q(t)}\le M .
\end{equation}

\emph{Step 0: the parameters.} Let
\[
 \delta=\min\Bigl\{1,\frac\eta{8M}\Bigr\},\qquad
 \eps_Q=\frac\eta{60\,\kappa\,d\,(M+1)},\qquad\eps_2=3\kappa d\,\eps_Q
 =\frac\eta{20(M+1)} .
\]
The number $\eps_Q$ will bound the distance of the nilpotent operator $Q$ from
$t\oplus0$, and $5\eps_2$ that of the isometry $J$ from the inclusion of $K$;
see \eqref{eq:Qnear} and \eqref{eq:J}. Let $b$ and $c_1$ be the numbers of
Lemma~\ref{lem:roots} for $q$ and $m=d$. Choose an integer
$c\ge\max\{c_0,c_1\}$ so large that $\rho_0=b/c$ satisfies
\begin{equation}\label{eq:rho0}
 \rho_0\le1,\qquad\rho_0\le\frac{\eps_Q}2,\qquad
 \Lambda_q\,\rho_0\le\frac\eta4,\qquad3\one q\,\rho_0\le\frac\eta4 ,
\end{equation}
and then put
\begin{equation}\label{eq:gamma}
 \gamma=\min\Bigl\{\frac{\eps_Q}2,\ \frac\eta4,\
 \frac{\eta}{4c\,e^{3c}}\Bigr\}.
\end{equation}

\emph{Step 1: the model.} By Lemma~\ref{lem:roots} there are distinct
numbers $\zeta_1,\dots,\zeta_d$ with $e^{\sigma c\zeta_k}=q(\zeta_k)$ and
$\abs{\zeta_k}\le\rho_0$. Let $S_0$ be the operator of
Lemma~\ref{lem:model} for these numbers and the entire function
$e^{\sigma cz}-q(z)$. Then
\begin{equation}\label{eq:S0}
 \norm{S_0-t}\le\rho_0,\qquad\norm{S_0}\le2,\qquad
 e^{\sigma cS_0}=q(S_0),\qquad\norm{q(S_0)-q(t)}\le\Lambda_q\rho_0 ;
\end{equation}
the last estimate is \eqref{eq:lip} for the operators $S_0$ and $t$, whose
norms are at most $2$. Moreover, since $\abs{\zeta_k}\le1$, \eqref{eq:q0}
gives
\begin{equation}\label{eq:nodesize}
 \abs{e^{\sigma c\zeta_k}}=\abs{q(\zeta_k)}\le\abs{q(0)}+\one q\rho_0
 \le M+\one q\rho_0 .
\end{equation}

\emph{Step 2: the nilpotent operator.}
Proposition~\ref{prop:expnil}, applied to $S_0$ on $E_0=K$ with $\rho_0$,
$\sigma$, $c$, $\delta$, and $\gamma$, gives $G^\circ$, $Y$, and a
nilpotent operator $Q$ on $H=K\oplus G^\circ$. Let $S_1=S_0\oplus Y$, and
let $\jmath\colon K\to H$ be the inclusion of the first summand; thus
$\jmath t\jmath^*=t\oplus0$. By Proposition~\ref{prop:expnil},
\eqref{eq:S0}, and \eqref{eq:rho0},
\begin{equation}\label{eq:Qnear}
 \norm{Q-S_1}\le\gamma,\qquad\norm{S_1}\le2,\qquad
 \norm{Q-\jmath t\jmath^*}\le\gamma+\max\{\norm{S_0-t},\norm Y\}
 \le\gamma+\rho_0\le\eps_Q .
\end{equation}
We have $e^{\sigma cS_1}=q(S_0)\oplus e^{\sigma cY}$. By \eqref{eq:exp} for
the operators $\sigma cS_1$ and $\sigma cQ$, by $\gamma\le1$, and by
\eqref{eq:gamma},
\begin{equation}\label{eq:epsE}
 \norm{e^{\sigma cQ}-e^{\sigma cS_1}}\le c\gamma\,e^{c(2+\gamma)}
 \le c\gamma\,e^{3c}\le\frac\eta4 .
\end{equation}
By Proposition~\ref{prop:expnil}(ii), \eqref{eq:nodesize},
$e^\delta\le1+2\delta\le3$, and \eqref{eq:rho0},
\[
 \norm{e^{\sigma cY}}\le e^\delta(M+\one q\rho_0)+\gamma
 \le M+2\delta M+3\one q\rho_0+\gamma\le M+\frac{3\eta}4 ,
\]
and $\norm{q(S_0)}\le\norm{q(t)}+\Lambda_q\rho_0\le M+\frac\eta4$. With
\eqref{eq:epsE} this gives
\begin{equation}\label{eq:Qnorm}
 \norm{e^{\sigma cQ}}\le\max\{\norm{q(S_0)},\norm{e^{\sigma cY}}\}
 +\frac\eta4\le M+\eta .
\end{equation}
Since $e^{\sigma cS_1}\jmath=\jmath\,q(S_0)$ and
$(e^{\sigma cS_1})^*\jmath=\jmath\,q(S_0)^*$, \eqref{eq:epsE} and
\eqref{eq:S0} also give
\begin{equation}\label{eq:Qconv}
 \max\bigl\{\norm{e^{\sigma cQ}\jmath-\jmath\,q(t)},
 \norm{(e^{\sigma cQ})^*\jmath-\jmath\,q(t)^*}\bigr\}
 \le\frac\eta4+\Lambda_q\rho_0\le\frac\eta2 .
\end{equation}

\emph{Step 3: the block.} Let
\[
 v=\jmath e,\qquad E=\spn\{Q^jv:j\ge0\},\qquad S=Q|_E .
\]
The space $E$ is invariant under $Q$, the operator $S$ is nilpotent, and
$v$ is a unit vector which is cyclic for $S$; so $(E,S,v)$ is a block. For
every entire function $h$,
\begin{equation}\label{eq:restr}
 h(S)=h(Q)|_E,\qquad h(S)^*=P_E\,h(Q)^*|_E ,
\end{equation}
where $P_E$ is the orthogonal projection of $H$ onto $E$. The inclusion
$\jmath$ need not map $K$ into $E$. So we define a linear map
$A\colon K\to E$ by $A\,t^je=Q^jv$ for $j<d$, show that it is close to
$\jmath$, and correct it to an isometry. We have
$\norm{\jmath t\jmath^*}\le1$ and $(\jmath t\jmath^*)^j\jmath e
=\jmath t^je$, and $\norm Q\le1+\eps_Q$ by \eqref{eq:Qnear}. Since
$\eps_Q\le1/d$, \eqref{eq:lip} for the polynomial $z^j$ gives, for $j<d$,
\[
 \norm{Q^jv-\jmath t^je}
 =\norm{\bigl(Q^j-(\jmath t\jmath^*)^j\bigr)\jmath e}
 \le j\,\eps_Q(1+\eps_Q)^{j-1}\le3d\,\eps_Q ,
\]
and therefore $\norm{A-\jmath}\le3\kappa d\,\eps_Q=\eps_2\le\frac1{18}$, by
the remark after the definition of $\kappa$ in
Section~\ref{subsec:blocks}. Hence
$\norm{A^*A-I}\le2\eps_2+\eps_2^2\le3\eps_2\le\frac16$, the operator
$J=A(A^*A)^{-1/2}$ is an isometry of $K$ into $E$, and, since
$\abs{\xi^{-1/2}-1}\le\abs{\xi-1}$ for real numbers $\xi\ge\frac12$,
$\norm{J-A}\le(1+\eps_2)\,3\eps_2\le4\eps_2$. So
\begin{equation}\label{eq:J}
 J\colon K\to E\quad\text{is an isometry with}\quad
 \norm{J-\jmath}\le5\eps_2 .
\end{equation}
This is the argument of Step~(4b) of the proof
of~\cite[Theorem~6.8]{W1}.

\emph{Step 4: verification.} The adjoint of $J\colon K\to E$ is the
restriction to $E$ of the adjoint of $J\colon K\to H$. (X1): for $x\in E$
we have $Sx-JtJ^*x=(Q-\jmath t\jmath^*)x+(\jmath t\jmath^*-JtJ^*)x$, and
$\norm{\jmath t\jmath^*-JtJ^*}\le2\norm{J-\jmath}\norm t\le10\eps_2$. So
by \eqref{eq:Qnear}
\[
 \norm{S-JtJ^*}\le\eps_Q+10\eps_2=(1+30\kappa d)\eps_Q\le31\kappa d\,\eps_Q
 \le\eta .
\]
(X3): by \eqref{eq:restr} and \eqref{eq:Qnorm},
$\norm{e^{\sigma cS}}\le\norm{e^{\sigma cQ}}\le M+\eta$. (X2): by
\eqref{eq:restr},
\[
 e^{\sigma cS}J-Jq(t)=e^{\sigma cQ}(J-\jmath)
 +\bigl(e^{\sigma cQ}\jmath-\jmath\,q(t)\bigr)+(\jmath-J)q(t),
\]
so that, by \eqref{eq:Qnorm}, \eqref{eq:Qconv}, and \eqref{eq:J},
\[
 \norm{e^{\sigma cS}J-Jq(t)}\le5\eps_2\bigl((M+1)+M\bigr)+\frac\eta2
 \le\frac{(2M+1)\eta}{4(M+1)}+\frac\eta2\le\eta .
\]
For the adjoint, the range of $Jq(t)^*$ is contained in $E$, so by
\eqref{eq:restr}
$\norm{(e^{\sigma cS})^*J-Jq(t)^*}
=\norm{P_E((e^{\sigma cQ})^*J-Jq(t)^*)}
\le\norm{(e^{\sigma cQ})^*J-Jq(t)^*}$, and this has the same bound, by the
adjoint half of \eqref{eq:Qconv}.
\end{proof}

The dimension of the new block is at most the number $N$ of the proof of
Proposition~\ref{prop:expnil}, because $Q^N=0$ by
Lemma~\ref{lem:lognil}(a); here $N$ may be any integer $N\ge2$ with
$\sqrt N\ge\rho_0e^a/\gamma_0$.

It remains to check that an exponential conversion step provides a conversion
level of a tower of norm type. In Definition~\ref{def:normtower} the operators
$W_n^+$ and $W_n^-$ may be equal, and here we take both of them to be $J^*$.
Then the average in (N4) is $Jp(t)J^*$ for a single test $p$, and by (X1) this
operator is almost $p(S)$. Recall that $\cT(K,t)$ is the set \eqref{eq:tests}
of the tests of a block and that $L(t)$ is their Lipschitz constant
\eqref{eq:Lt}.

\begin{lemma}[a conversion level]\label{lem:convlevel}
Let $(K,t,e)$ be a block with $\norm t\le1$, and let $(E,S,v)$, $J$, and
$c$ be an exponential conversion step for $(K,t,e)$ with tolerance $\eta$
and any target and sign, with $\norm S\le1$. Let $V=J$, $W^+=W^-=J^*$, and
$\Phi(X)=JXJ^*$ for $X\in\mathcal B(K)$. Then $W^\pm V=I$,
$\frac12\sum_\pm\norm{W^\pm x}^2\le\norm x^2$ for $x\in E$, the map $\Phi$
is a $*$-homomorphism with $\Phi(X)V=VX$,
$\norm{S-\Phi(t)}\le\eta$, and for all $p_+,p_-\in\cT(K,t)$ there is
$g\in\cT(E,S)$ with
\[
 \Bigl\lVert g(S)-\tfrac12\sum_\pm(W^\pm)^*p_\pm(t)W^\pm\Bigr\rVert
 \le2L(t)\,\eta .
\]
\end{lemma}

\begin{proof}
Since $J^*J=I$, the map $\Phi$ is linear, multiplicative, and
$*$-preserving, $\Phi(X)J=JX$, and $\norm{J^*x}\le\norm x$. The bound
$\norm{S-\Phi(t)}\le\eta$ is (X1). Let $p=(p_++p_-)/2$; then
$p\in\cT(K,t)$, because this set is convex, and
$\frac12\sum_\pm(W^\pm)^*p_\pm(t)W^\pm=Jp(t)J^*$. Since $p(0)=0$, we have
$Jp(t)J^*=p(JtJ^*)$, and by \eqref{eq:testlip} for the operators $S$ and
$JtJ^*$ on $E$, both of norm at most $1$, and by (X1),
$\norm{p(S)-Jp(t)J^*}\le L(t)\eta$. Put
\[
 g=\frac p{\max\{1,\norm{p(S)}\}} .
\]
Then $z^2$ divides $g$, $\deg g<\dim K\le\dim E$, and $\norm{g(S)}\le1$;
that is, $g\in\cT(E,S)$. As $\norm{Jp(t)J^*}\le1$,
\[
 \norm{g(S)-p(S)}=\max\{\norm{p(S)}-1,0\}\le\norm{p(S)-Jp(t)J^*}
 \le L(t)\eta ,
\]
and the triangle inequality gives the assertion.
\end{proof}

In the notation of Definition~\ref{def:normtower}, the lemma says that
(N1), (N3), and the first sentence of (N4) hold at a level $n$ with
$(K_n,t_n,e_n)=(K,t,e)$, $(K_{n+1},t_{n+1},e_{n+1})=(E,S,v)$, $V_n=J$,
$W_n^\pm=J^*$, $\Phi_n=\Phi$, and with any numbers $\tau_{n+1}\ge\eta$ and
$\nu_{n+1}\ge2L(t)\eta$. If $q_n$, $\sigma_n$, and $c_n$ are the target, the
sign, and the integer $c$ of the step, then the first two conditions of (N6),
for $\eta_{n+1}=\eta$, are (X2) and (X3). The hypothesis $\norm S\le1$ holds
if $\norm t+\eta\le1$, by (X1). What remains, namely $\sum_j\tau_j\le1$,
(N2), the second sentence of (N4), the bound for $\tilde\tau_{n+1}$ in (N6),
and $\eta_{n+1}\to0$, concerns more than one level; it is arranged in
Section~\ref{subsec:construction}.

\subsection{The conversion step with a form}\label{subsec:conv-form}

Let $\beta_K$ be a bilinear form on the block $(K,t,e)$ which is balanced
for $t$. In this subsection we show that the exponential conversion step of
Theorem~\ref{thm:expconv} can be chosen together with a bilinear form on the
new block which is balanced for $S$ and almost extends $\beta_K$
(Proposition~\ref{one:prop:convform}). This is applied at every conversion
level in Section~\ref{subsec:construction}. In contrast to the coupled-block
step, the step itself need not be changed for the sake of the form: we only
need one more lower bound for the exponent $c$.

The form is constructed along the three stages of the proof of
Theorem~\ref{thm:expconv}. On the model $S_0$ we take the form whose values
at the pairs $(S_0^ie,S_0^je)$ are the numbers $\psi_{i+j}$ of the symbol of
$\beta_K$, continued by means of the characteristic polynomial of $S_0$
(Lemma~\ref{one:lem:modelform}). In the second stage it is extended to a form
which is balanced for the nilpotent operator $Q$
(Proposition~\ref{prop:expnil}(iii)). The passage to the cyclic subspace
is a restriction. The second and the third stage are those of the proofs
of~\cite[Proposition~6.7(iii) and Theorem~6.8]{W1}.

By Lemma~\ref{lem:model}, the model can be taken as the sum of $t$ and of an
operator which is diagonal in an orthonormal basis
$\varphi_1,\dots,\varphi_d$ of $K$ such that $t\varphi_k$ lies in the span of
$\varphi_1,\dots,\varphi_{k-1}$ for every $k$. We now fix such a basis and
let the diagonal entries vary.

\begin{lemma}\label{one:lem:modelform}
Let $(K,t,e)$ be a block of dimension $d$, let $\beta_K$ be a bilinear form
on $K$ which is balanced for $t$, and let $\varphi_1,\dots,\varphi_d$ be an
orthonormal basis of $K$ such that $t\varphi_k$ lies in the span of
$\varphi_1,\dots,\varphi_{k-1}$ for every $k$. For
$\zeta=(\zeta_1,\dots,\zeta_d)\in\C^d$ let $S_0(\zeta)$ be the operator on
$K$ with $S_0(\zeta)\varphi_k=t\varphi_k+\zeta_k\varphi_k$ for every $k$.
For every $\eps_3>0$ there is $\rho_*>0$ such that for every $\zeta$ with
$\max_k\abs{\zeta_k}\le\rho_*$ there is a bilinear form $\hat\beta$ on $K$
which is balanced for $S_0(\zeta)$ and satisfies
$\norm{\hat\beta-\beta_K}\le\eps_3$.
\end{lemma}

\begin{proof}
Write $S_0=S_0(\zeta)$. Let $\psi$ be the symbol of $\beta_K$, and let
\[
 \chi_\zeta(z)=\prod_k(z-\zeta_k)=z^d+\sum_{k<d}\alpha_k(\zeta)\,z^k .
\]
The matrix of $S_0$ in the basis $(\varphi_k)$ is upper triangular with the
diagonal entries $\zeta_1,\dots,\zeta_d$; so $\chi_\zeta$ is the
characteristic polynomial of $S_0$, and $\chi_\zeta(S_0)=0$. Define
numbers $\hat\psi_0,\hat\psi_1,\dots$ by $\hat\psi_j=\psi_j$ for $j<d$ and
$\hat\psi_{j+d}=-\sum_{k<d}\alpha_k(\zeta)\,\hat\psi_{j+k}$ for $j\ge0$. The
vectors $S_0^ie$, $i<d$, depend continuously on $\zeta$ and are the basis
$(t^ie)$ for $\zeta=0$; so they are a basis of $K$ if
$\max_k\abs{\zeta_k}$ is small, and we define $\hat\beta$ by
$\hat\beta(S_0^ie,S_0^je)=\hat\psi_{i+j}$ for $0\le i,j<d$. Since
$\chi_\zeta(S_0)=0$, the vectors $S_0^ie$, $i\ge0$, satisfy the same
recursion as the numbers $\hat\psi_i$; so
$\hat\beta(S_0^ie,S_0^je)=\hat\psi_{i+j}$ holds for all $i,j\ge0$, by
induction on $i$ and then on $j$. Therefore
$\hat\beta(S_0\cdot S_0^ie,S_0^je)=\hat\psi_{i+j+1}
=\hat\beta(S_0^ie,S_0\cdot S_0^je)$ for $0\le i,j<d$; that is, $\hat\beta$
is balanced for $S_0$. The coefficients $\alpha_k(\zeta)$ are continuous
and vanish at $\zeta=0$; so the numbers $\hat\psi_{i+j}$, $i,j<d$, and
with them the form $\hat\beta$, depend continuously on $\zeta$, and
$\hat\beta=\beta_K$ for $\zeta=0$ by Lemma~\ref{lem:hankel}. Hence
$\norm{\hat\beta-\beta_K}\le\eps_3$ if $\max_k\abs{\zeta_k}$ is small
enough.
\end{proof}

In other words, $\hat\beta$ is a Hankel form on $\C[z]/(\chi_\zeta)$ in
place of $\C[z]/(z^d)$: the numbers $\hat\psi_j$ agree with those of the
symbol $\psi$ for $j<d$ and are continued by the recursion which
$\chi_\zeta$ prescribes. If the numbers $\zeta_k$ are
distinct, it is diagonal with respect to a basis of eigenvectors of
$S_0(\zeta)$, as every form which is balanced for $S_0(\zeta)$ is; this was
used in the proof of Proposition~\ref{prop:expnil}(iii). But neither the
definition of $\hat\beta$ nor the estimate uses the eigenvectors. Their
condition number is at least
$\norm{S_0(\zeta)}/\max_k\abs{\zeta_k}$, and so it tends to infinity as
$\zeta\to0$ if $d\ge2$, because then $t\ne0$.

\begin{proposition}\label{one:prop:convform}
Let $(K,t,e)$, $q$, $\sigma$, $\eta$, and $c_0$ be as in
Theorem~\textup{\ref{thm:expconv}}, let $\beta_K$ be a bilinear form on $K$
which is balanced for $t$, and let $\eps_3>0$. Then there are an exponential
conversion step $(E,S,v)$, $J$, $c$ for $(K,t,e)$ with target $q$, sign
$\sigma$, and tolerance $\eta$, with $c\ge c_0$, and a bilinear form $\beta$
on $E$ which is balanced for $S$, such that
\[
 \norm\beta\le\norm{\beta_K}+\eps_3,\qquad
 \abs{\beta(Ja,Ja')-\beta_K(a,a')}\le\bigl(\eps_3+\tfrac\eta2
 (\norm{\beta_K}+\eps_3)\bigr)\norm a\norm{a'}\quad(a,a'\in K).
\]
\end{proposition}

\begin{proof}
Step~3 follows the proof of~\cite[Theorem~6.8]{W1}.
We go through the proof of Theorem~\ref{thm:expconv}, use its notation, and
add the forms: in Step~1 the form $\hat\beta$ on $K$, which is balanced for
$S_0$; in Step~2 a form $\beta_H$ on $H=K\oplus G^\circ$, which is balanced
for $Q$; and in Step~3 the restriction $\beta$ of $\beta_H$ to $E$.

\emph{Step 0.} Fix an orthonormal basis $\varphi_1,\dots,\varphi_d$ of $K$
as in Lemma~\ref{one:lem:modelform}, and let $\rho_*$ be the number of this
lemma for this basis, the form $\beta_K$, and $\eps_3$. We require in
addition that $\rho_0=b/c\le\rho_*$; this is one more condition which holds
for all large $c$.

\emph{Step 1.} We take for $S_0$ the operator which the last sentence of
Lemma~\ref{lem:model} describes, for the basis $(\varphi_k)$. It is the
operator $S_0(\zeta)$ of Lemma~\ref{one:lem:modelform} for
$\zeta=(\zeta_1,\dots,\zeta_d)$, and
$\max_k\abs{\zeta_k}\le\rho_0\le\rho_*$. Let $\hat\beta$ be the form of
Lemma~\ref{one:lem:modelform}. Thus $\hat\beta$ is balanced for $S_0$, and
\[
 \norm{\hat\beta}\le\norm{\beta_K}+\eps_3,\qquad
 \abs{\hat\beta(a,a')-\beta_K(a,a')}\le\eps_3\norm a\norm{a'}
 \quad(a,a'\in K).
\]

\emph{Step 2.} By Proposition~\ref{prop:expnil}(iii), applied to $\hat\beta$,
there is a bilinear form $\beta^\circ$ on $G^\circ$ such that the form
$\beta_H=\hat\beta\oplus\beta^\circ$ on $H=K\oplus G^\circ$ is balanced for
$Q$, and $\norm{\beta_H}\le\norm{\hat\beta}$.

\emph{Step 3.} Let $\beta$ be the restriction of $\beta_H$ to $E\times E$.
It is balanced for $S=Q|_E$, and
$\norm\beta\le\norm{\hat\beta}\le\norm{\beta_K}+\eps_3$. By \eqref{eq:J}
and the definition of $\eps_2$ in Step~0 of the proof of
Theorem~\ref{thm:expconv}, $\norm{J-\jmath}\le5\eps_2\le\eta/4$; and
$\beta_H(\jmath a,\jmath a')=\hat\beta(a,a')$ for $a,a'\in K$. Since
$\norm J=\norm\jmath=1$,
\[
 \abs{\beta(Ja,Ja')-\hat\beta(a,a')}
 =\abs{\beta_H((J-\jmath)a,Ja')+\beta_H(\jmath a,(J-\jmath)a')}
 \le\tfrac\eta2\norm{\hat\beta}\norm a\norm{a'} .
\]
With the two estimates of Step~1 this gives the assertion.
\end{proof}

\section{The construction and the proof}\label{sec:proof}

We now build a tower of norm type, together with a balanced form on each of
its blocks, and prove Theorem~\ref{thm:main}. Both kinds of steps are at
hand: Corollary~\ref{one:cor:P} provides the separation levels, and
Proposition~\ref{one:prop:convform} the conversion levels. We choose their
tolerances so that no choice is constrained by a later one
(Table~\ref{tab:order}), check that the result is a tower of norm type
(Lemma~\ref{lem:istower}), and apply Theorem~\ref{thm:normtower} and
Lemma~\ref{lem:limitform}. Throughout this section $0<\theta\le1$ is the
number of Theorem~\ref{thm:main}.

\subsection{The construction}\label{subsec:construction}

The even levels will be the separation levels, and the odd levels the
conversion levels. The pairs $(q,\sigma)$ with $q\in\Qi[z]$, $q(0)\ne0$, and
$\sigma\in\{1,-1\}$ form a countable set. For every odd $n$ choose such a
pair $(q_n,\sigma_n)$, in such a way that every pair is chosen for
infinitely many $n$. Let
\[
 \delta_{n+1}=2^{-n-4}\qquad(n\ge0);
\]
these numbers will be the tolerances for the forms. Start with
$(K_0,t_0,e_0)=(\C,0,1)$ and with the form $\beta_0(a,b)=ab$ on $K_0=\C$,
which is balanced for $t_0=0$.

At the level $n$ we are given the blocks $(K_k,t_k,e_k)$, $k\le n$, with
their dimensions $d_k$ and the numbers $L(t_k)$; a bilinear form $\beta_n$
on $K_n$ which is balanced for $t_n$; the numbers $\mu_{k+1}$ for the even
$k<n$; and the numbers $c_k$ and $\eta_{k+1}$ for the odd $k<n$. Put
\[
 \bar\mu_n=\min\bigl(\{1\}\cup\{\mu_{k+1}:k<n,\ k\text{ even}\}\bigr),
\]
and let $\tau_{n+1}$ be the smallest of the numbers
\begin{equation}\label{eq:budget}
\begin{gathered}
 \frac\theta{2^{n+1}},\qquad\frac{2^{-n-1-k}}{L(t_k)},\qquad
 \frac{2^{-n-1-kd_k}}{d_k}\quad(k\le n),\\
 \frac{2^{-n-1}\eta_{k+1}}{c_k\,e^{2c_k}}\quad(k<n\text{ odd}),\qquad
 \frac{2^{-n-1}\bar\mu_n}{28\,L(t_n)} .
\end{gathered}
\end{equation}

Each of these numbers belongs to a condition on the whole sequence
$(\tau_j)$ or $(\nu_j)$. Such a condition bounds a sum
$\tilde\tau_k=\sum_{j>k}\tau_j$, or a sum $\sum_{j\ge n_0+2}\nu_j$ with a
separation level $n_0$, by a quantity which is known as soon as a certain
level has been carried out. So it is satisfied if at every later level $n$
the number $\tau_{n+1}$, or $\nu_{n+1}$, is at most $2^{-n-1}$ times this
quantity; and $\nu_{n+1}$ will be at most $7L(t_n)\tau_{n+1}$. The first
number in \eqref{eq:budget} is there for the norms: it gives $\norm{t_n}<1$,
which the coupled-block step needs, and $\norm T\le\theta$. The second is
there for (N2); the third for Theorem~\ref{thm:normtower}(e), by which $T$
is quasinilpotent; the fourth for the last condition in (N6); and the fifth
for the second sentence of (N4).

With this number $\tau_{n+1}$ the level is completed as follows.
\begin{itemize}
\item \emph{If $n$ is even,} apply Corollary~\ref{one:cor:P} to the block
 $(K_n,t_n,e_n)$ and the form $\beta_n$, with $\tau=\tau_{n+1}$ and
 $\delta=\delta_{n+1}$. It gives a step with a tail, with its number $D'$ of
 slots, its operator $S$, and the number $\mu$ of
 Proposition~\ref{one:prop:nrs}, and a bilinear form on $K_n^{D'}$ which is
 balanced for $S$. Let $K_{n+1}=K_n^{D'}$, $t_{n+1}=S$, and
 $e_{n+1}=[e_n]_0$, let $\beta_{n+1}$ be this form, and let
 $\mu_{n+1}=\mu$ and $\nu_{n+1}=7L(t_n)\tau_{n+1}$. Finally let $V_n=V$,
 $W_n^\pm=W^\pm$, and $\Phi_n=\Phi$ be as in Lemma~\ref{lem:seplevel}.
\item \emph{If $n$ is odd,} apply Proposition~\ref{one:prop:convform} to
 the block $(K_n,t_n,e_n)$ and the form $\beta_n$, with the target $q_n$,
 the sign $\sigma_n$, the tolerance $\eta=\tau_{n+1}$, the integer $c_0=1$,
 and $\eps_3=\delta_{n+1}$. It gives $(E,S,v)$, $J$, $c$, and a bilinear
 form on $E$ which is balanced for $S$. Let
 $(K_{n+1},t_{n+1},e_{n+1})=(E,S,v)$, let $\beta_{n+1}$ be this form, and
 let $c_n=c$, $\eta_{n+1}=\tau_{n+1}$, and $\nu_{n+1}=2L(t_n)\tau_{n+1}$.
 Finally let $V_n=J$, $W_n^\pm=J^*$, and $\Phi_n(X)=JXJ^*$ be as in
 Lemma~\ref{lem:convlevel}.
\end{itemize}

Table~\ref{tab:order} shows in which order the numbers are chosen, and on
what each of them depends. No choice is constrained by a later one. The
conditions which link different levels are all contained in
\eqref{eq:budget}: they bound $\tau_{n+1}$ from above, in terms of the
blocks of the levels $k\le n$ and of the numbers $\mu_{k+1}$, $c_k$, and
$\eta_{k+1}$ with $k<n$. The step of the level $n$ is chosen after
$\tau_{n+1}$. It may produce a block of very large dimension $d_{n+1}$ and
with a very large constant $L(t_{n+1})$, a very small number $\mu_{n+1}$, or
a very large exponent $c_n$; but these numbers enter the later levels only
as data. The forms add one tolerance per level, the number $\delta_{n+1}$,
and no condition on the later levels.

\begin{table}[htbp]\centering\small
\caption{The order of the choices at the level $n$. The rows of a separation
level are the choices made in the proof of Corollary~\ref{one:cor:P}; those
of a conversion level are the choices made in the proof of
Theorem~\ref{thm:expconv}, with the condition added in the proof of
Proposition~\ref{one:prop:convform}.}
\label{tab:order}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.39\textwidth}
>{\raggedright\arraybackslash}p{0.22\textwidth}
>{\raggedright\arraybackslash}p{0.33\textwidth}@{}}
\toprule
Quantity&Kind of condition&Depends on\\
\midrule
\multicolumn{3}{@{}l}{\emph{Before the construction:} $\theta$, the pairs
$(q_n,\sigma_n)$, the numbers $\delta_{n+1}$, the form $\beta_0$}\\
\midrule
\multicolumn{3}{@{}p{0.96\textwidth}@{}}{\emph{Every level $n$.} Given: the
blocks $(K_k,t_k,e_k)$ with $d_k$ and $L(t_k)$, $k\le n$; $\mu_{k+1}$ for
the even $k<n$; $c_k$ and $\eta_{k+1}$ for the odd $k<n$; the form
$\beta_n$}\\
$\tau_{n+1}$&the smallest number in \eqref{eq:budget}&$\theta$ and the given
data, except $\beta_n$\\
\midrule
\multicolumn{3}{@{}l}{\emph{Separation level, $n$ even}}\\
$D$ and the numbers $\omega_1,\dots,\omega_{D-2}$&exist by
Lemma~\ref{lem:factors}&$d_n$, $\tau_{n+1}$\\
$\varrho$&defined&$\tau_{n+1}$, $\delta_{n+1}$\\
the length $m=D$ of the tail&defined&$D$\\
$\eps$&upper bounds&the above, and $(K_n,t_n,e_n)$ and $\beta_n$, through
$\norm\Gamma$ and $\norm{\gamma_\Omega}$\\
$(K_{n+1},t_{n+1},e_{n+1})$ with $d_{n+1}=2Dd_n$; $V_n$, $W_n^\pm$,
$\Phi_n$; $\beta_{n+1}$; $\nu_{n+1}$&defined&all of the above\\
$\mu_{n+1}$&exists by Proposition~\ref{one:prop:nrs}&the new block\\
\midrule
\multicolumn{3}{@{}l}{\emph{Conversion level, $n$ odd}}\\
$\eta_{n+1}=\tau_{n+1}$; the numbers fixed before $c$ in
Step~0&defined; $b$ and $c_1$ exist by Lemma~\ref{lem:roots}&$(K_n,t_n,e_n)$,
$q_n$, $\tau_{n+1}$\\
$\rho_*$&exists by Lemma~\ref{one:lem:modelform}&$(K_n,t_n,e_n)$, $\beta_n$,
$\delta_{n+1}$\\
$c_n$, with $\zeta_1,\dots,\zeta_{d_n}$ and the model $S_0$&lower bounds on
$c_n$&the above, $\sigma_n$\\
$\gamma$ of \eqref{eq:gamma}&defined&the above\\
$N$ in the proof of Proposition~\ref{prop:expnil}&lower bound&the above, and
the eigenvectors of $S_0$\\
$(K_{n+1},t_{n+1},e_{n+1})$ with $d_{n+1}\le N$; $V_n$, $W_n^\pm$,
$\Phi_n$; $\beta_{n+1}$; $\nu_{n+1}$&defined&all of the above\\
\bottomrule
\end{tabular}
\end{table}

\begin{lemma}\label{lem:istower}
The construction of Section~\textup{\ref{subsec:construction}} can be
carried out at every level, and $\norm{t_n}\le\theta(1-2^{-n})$ for every
$n$. The blocks $(K_n,t_n,e_n)$, the isometries $V_n$, the
$*$-homomorphisms $\Phi_n$, the operators $W_n^\pm$, the numbers
$\tau_{n+1}$, $\nu_{n+1}$, $\mu_{n+1}$, and $\eta_{n+1}$, the polynomials
$q_n$, the signs $\sigma_n$, and the integers $c_n$ form a tower of norm
type, whose separation levels are the even numbers and which satisfies the
hypotheses of Theorem~\textup{\ref{thm:normtower}(d)} and \textup{(e)}.
\end{lemma}

\begin{proof}
\emph{The choices.} We show by induction on $n$ that
$\norm{t_n}\le\theta(1-2^{-n})$ and that the level $n$ can be carried out.
For $n=0$ the inequality holds, because $t_0=0$. Suppose that the levels
below $n$ have been carried out and that the inequality holds for $n$. Every
number in \eqref{eq:budget} is positive and is known at the level $n$, so
$\tau_{n+1}>0$ is defined, and
$\tau_{n+1}\le\theta2^{-n-1}\le1$. If $n$ is even, then $\norm{t_n}<1$ and
$\tau_{n+1}\le\theta2^{-n-1}\le1-\theta(1-2^{-n})\le1-\norm{t_n}$, so
Corollary~\ref{one:cor:P} applies, and by
Proposition~\ref{one:prop:nrs}(a)
$\norm{t_{n+1}}\le\norm{t_n\otimes I_{D'}}+\tau_{n+1}
=\norm{t_n}+\tau_{n+1}$. If $n$ is odd, then $\norm{t_n}\le1$,
$q_n(0)\ne0$, and $\tau_{n+1}\in(0,1]$, so
Proposition~\ref{one:prop:convform} applies, and by (X1)
$\norm{t_{n+1}}\le\norm{Jt_nJ^*}+\tau_{n+1}=\norm{t_n}+\tau_{n+1}$. In both
cases $\norm{t_{n+1}}\le\theta(1-2^{-n})+\theta2^{-n-1}
=\theta(1-2^{-n-1})$.

\emph{The sums $\tilde\tau_k$.} From \eqref{eq:budget}, for every $k$,
\begin{equation}\label{eq:tails}
 \tilde\tau_k=\sum_{j>k}\tau_j\le\sum_{j>k}2^{-j}
 \min\Bigl\{\theta,\frac{2^{-k}}{L(t_k)},\frac{2^{-kd_k}}{d_k}\Bigr\}
 \le\min\Bigl\{\theta,\frac{2^{-k}}{L(t_k)},\frac{2^{-kd_k}}{d_k}\Bigr\},
\end{equation}
and, if $k$ is odd, the fourth number in \eqref{eq:budget} at the levels
$n\ge k+1$ gives
\begin{equation}\label{eq:tails2}
 \tilde\tau_{k+1}=\sum_{j\ge k+2}\tau_j\le\frac{\eta_{k+1}}{c_ke^{2c_k}} .
\end{equation}

\emph{The hypotheses of Definition~\textup{\ref{def:normtower}}.} The blocks
start with $(\C,0,1)$, and $\norm{t_n}\le1$ for every $n$; the numbers
$\tau_{n+1}$, $\nu_{n+1}$, $\mu_{n+1}$, and $\eta_{n+1}$ are positive; and
$\sum_{j\ge1}\tau_j=\tilde\tau_0\le1$ by \eqref{eq:tails}.

(N1) and (N3) hold by Lemma~\ref{lem:seplevel} and
Proposition~\ref{one:prop:nrs}(a) at the even levels, and by
Lemma~\ref{lem:convlevel} at the odd levels (there
$\norm{t_{n+1}}\le1$ and $\eta=\tau_{n+1}$).

(N2) At an even level $d_{n+1}=D'd_n\ge4d_n$, because $D'\ge D\ge4$ by
Definition~\ref{one:def:step}, and $d_{n+1}\ge d_n$ at every level, so
$d_n\to\infty$; and $L(t_k)\tilde\tau_k\le2^{-k}$ by \eqref{eq:tails}.

(N4) The first sentence is Proposition~\ref{one:prop:nrs}(c) together with
the last assertion of Lemma~\ref{lem:seplevel} at an even level, with
$\nu_{n+1}=7L(t_n)\tau_{n+1}$, and it is the last assertion of
Lemma~\ref{lem:convlevel} at an odd level, with
$\nu_{n+1}=2L(t_n)\tau_{n+1}$. For the second sentence, the last number in
\eqref{eq:budget} gives
$\nu_{n+1}\le7L(t_n)\tau_{n+1}\le2^{-n-3}\bar\mu_n$ for every $n$; that is,
$\nu_j\le2^{-j-2}\bar\mu_{j-1}$ for $j\ge1$. If $n_0$ is even and
$j\ge n_0+2$, then $\bar\mu_{j-1}\le\mu_{n_0+1}$, and so
\[
 \sum_{j\ge n_0+2}\nu_j\le\mu_{n_0+1}\sum_{j\ge n_0+2}2^{-j-2}
 =2^{-n_0-3}\mu_{n_0+1}\le\frac{\mu_{n_0+1}}4 .
\]

(N5) is Proposition~\ref{one:prop:nrs}(b), because
$W_n^\pm=\sqrt2\,\iota_\pm^*$ at an even level.

(N6) The first two conditions are (X2) and (X3) with $\eta=\eta_{n+1}$; the
third is \eqref{eq:tails2} for $k=n$; and
$\eta_{n+1}=\tau_{n+1}\le2^{-n-1}\to0$.

\emph{The hypotheses of Theorem~\textup{\ref{thm:normtower}(d)} and
\textup{(e)}.} That of (d) holds by the choice of the pairs
$(q_n,\sigma_n)$, and that of (e) holds because
$(d_k\tilde\tau_k)^{1/d_k}\le2^{-k}$ by \eqref{eq:tails}.
\end{proof}

\subsection{Proof of the main theorem}\label{subsec:mainproof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}}]
Let $T$ be the limit operator of the tower of Lemma~\ref{lem:istower}
(Theorem~\ref{thm:normtower}(a)). Since $\hat t_0^{\,d_0}=0$ and $d_0=1$, we
have $\hat t_0=0$, and therefore
$\norm T\le\norm{\hat t_0}+\tilde\tau_0=\sum_{j\ge1}\tau_j\le\theta$, by the
first number in \eqref{eq:budget}. By Theorem~\ref{thm:normtower}(e), $T$ is
quasinilpotent, and by Theorem~\ref{thm:normtower}(d) every nonzero vector
of $\ell^2$ is hypercyclic for $e^T$, $e^{-T}$, $(e^T)^*$, and
$(e^{-T})^*$. This is (i).

\emph{The form.} The norms of the forms $\beta_n$ are bounded: by induction
on $n$,
\[
 \norm{\beta_n}\le1+2\sum_{j=1}^n\delta_j\le\frac54 .
\]
Indeed, $\norm{\beta_0}=1$ and $\sum_{j\ge1}\delta_j=\frac18$; at an even
level $\norm{\beta_{n+1}}\le(1+\delta_{n+1})\norm{\beta_n}\le\norm{\beta_n}
+2\delta_{n+1}$ by Corollary~\ref{one:cor:P}; and at an odd level
$\norm{\beta_{n+1}}\le\norm{\beta_n}+\delta_{n+1}$ by
Proposition~\ref{one:prop:convform}. The forms are also compatible in the
sense of \eqref{eq:almostcompat}:
\[
 \abs{\beta_{n+1}(V_na,V_nb)-\beta_n(a,b)}\le\eps_n\norm a\norm b
 \qquad(a,b\in K_n).
\]
At the even levels this holds with
$\eps_n=\delta_{n+1}\norm{\beta_n}\le2\delta_{n+1}$, by
Corollary~\ref{one:cor:P}; at the odd levels it holds with
\[
 \eps_n=\delta_{n+1}+\tfrac12\tau_{n+1}\bigl(\norm{\beta_n}+\delta_{n+1}
 \bigr)\le\delta_{n+1}+\tfrac34\tau_{n+1} ,
\]
by Proposition~\ref{one:prop:convform} with the tolerances chosen in
Section~\ref{subsec:construction}. Since $\tau_{n+1}\le2^{-n-1}$,
\[
 \sum_{n\ge0}\eps_n\le2\sum_{n\ge0}2^{-n-4}+\tfrac34\sum_{n\text{ odd}}
 2^{-n-1}=\tfrac14+\tfrac14<1=\abs{\beta_0(e_0,e_0)} .
\]
So the hypotheses of Lemma~\ref{lem:limitform} hold for $H=\ell^2$ and the
embeddings $\iota_n$ of Section~\ref{subsec:limit}: every $\beta_n$ is
balanced for $t_n$, the isometries $\iota_n$ satisfy
$\iota_{n+1}V_n=\iota_n$ by \eqref{eq:tw-iota}, the union of the spaces
$\iota_nK_n$ is dense in $\ell^2$, and the operators
$\iota_nt_n\iota_n^*$ converge strongly to $T$
(Theorem~\ref{thm:normtower}(a)). By this lemma and the remark after it,
applied with $n=0$ and $x=y=e_0$, there is a bounded bilinear form
$\beta\ne0$ on $\ell^2$ which is balanced for $T$. This is (ii).

\emph{The consequences.} The operator $g(T)=\sum_{k\ge0}T^k/(k+1)!$ commutes
with $T$, and $e^T-I=T\,g(T)$. Hence $(e^T-I)^N=T^N\,g(T)^N$ and
$\norm{(e^T-I)^N}^{1/N}\le\norm{T^N}^{1/N}\,\norm{g(T)}\to0$ as $N\to\infty$,
because $T$ is quasinilpotent. So $e^T-I$ is quasinilpotent as well; that is,
$1$ is the only point of the spectrum of $e^T$. In particular $e^T$ is
invertible, with the inverse $e^{-T}$. Moreover
$\norm{e^T-I}\le e^{\norm T}-1\le e^\theta-1\le2\theta$, because the
function $s\mapsto e^s-1$ is convex and $e-1\le2$. The form $\beta$ is
balanced for $e^T$ and for $e^{-T}$ (see the remark after
Definition~\ref{def:balanced}). By Lemma~\ref{lem:balanced}(a) and (b),
neither $e^T\oplus e^T$ nor $e^{-T}\oplus e^{-T}$ has a cyclic vector, and
neither $e^T$ nor $e^{-T}$ is weakly mixing. An operator $A$ which
satisfies the Hypercyclicity Criterion has the property that $A\oplus A$
is hypercyclic~\cite[Theorem~2.3]{BesPeris1999}; so neither $e^T$ nor
$e^{-T}$ satisfies it. Finally, let $U\subseteq\ell^2$ be a nonempty open
set and $x\ne0$. By (i) there is an integer $N\ge0$ with
$(e^{-T})^Nx\in U$, that is, $x\in(e^T)^N(U)$. So every nonzero vector
lies in $(e^T)^N(U)$ for some $N$; that is, $e^T$ is strongly hypercyclic
(see also~\cite[Proposition~6]{AnsariKhaniRobatiHedayatian2018}).
Exchanging $T$ and $-T$ gives the same for $e^{-T}$.
\end{proof}

\section{Remarks}\label{sec:remarks}

This section is not used in the proof of Theorem~\ref{thm:main}. The tail of
the step of Definition~\ref{one:def:step} is not needed for the dynamical
statements: Proposition~\ref{one:prop:nrs} and Lemma~\ref{lem:seplevel} hold
for every $m\ge0$. In Section~\ref{subsec:notail} we show in which sense it is
needed for the form, first for a single step
(Proposition~\ref{one:prop:obstruction}) and then for a tower: if the tail is
omitted at infinitely many separation levels, then the limit operator has no
nonzero balanced form (Theorem~\ref{one:thm:noform} and
Corollary~\ref{one:cor:noform}). Section~\ref{subsec:further} is a remark on
the operators $\lambda e^{sT}$.

\subsection{The step without a tail carries no form}\label{subsec:notail}

As in Section~\ref{sec:step}, $(K,t,e)$ is a block of dimension $d$ with
$\norm t<1$, and the notation is that of
Definition~\ref{one:def:step}. In this subsection $m=0$. Then $D'=D$, the
second copy $\iota_+K$ of $K$ is the last slot, and for $\varrho=1$ the
step is that of~\cite[Lemma~3.2]{ClaudeISP}
and~\cite[Proposition~5.1]{BadeaHexagon}, with $\tau/2$ in place of $\tau$, as
we said after Definition~\ref{one:def:step}.

The next proposition is about the bilinear forms which are balanced for $S$ in
this case. It says that they vanish on the second copy of $K$, and it gives a
lower bound for the norm of such a form if the form reproduces a given one on
the embedded copy $VK$ of $K$.

\begin{proposition}\label{one:prop:obstruction}
Let the step be as in Definition~\textup{\ref{one:def:step}} with $m=0$,
and let $\beta$ be a bilinear form on $K^D$ which is balanced for $S$.
Then for all $a,b\in K$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\beta(\iota_+a,\iota_+b)=0$;
\item $\abs{\beta(\iota_-ta,\iota_+b)}$ and
 $\abs{\beta(\iota_-a,\iota_+tb)}$ are at most
 $\bigl(\tfrac12\varkappa_0+\eps\norm\Gamma\bigr)\norm\beta\norm a\norm b$;
\item $\abs{\beta(\iota_-ta,\iota_-b)-2\beta(Vta,Vb)}
 \le\bigl(\varkappa_0+2\eps\norm\Gamma\bigr)\norm\beta\norm a\norm b
 \le\tfrac52\,\tau\norm\beta\norm a\norm b$.
\end{enumerate}
Consequently, if $\beta_K$ is a bilinear form on $K$ and
$\beta(Va,Vb)=\beta_K(a,b)$ for all $a,b\in K$, then
\begin{equation}\label{one:eq:double}
 \norm\beta\ \ge\ \sup_{a,b\ne0}\
 \frac{2\,\abs{\beta_K(ta,b)}}{\norm{ta}\norm b+\tfrac52\tau\norm a\norm b} .
\end{equation}
\end{proposition}

\begin{proof}
(a) By Lemma~\ref{one:lem:structure}(c) and~(d) with $m=0$,
$S^{d^2}\iota_+=\eps^dy^d\iota_+=0$. Let $M=d(D-d)$. By the first of the two
facts of Section~\ref{subsec:blocks}, for the block $(K^D,S,[e]_0)$ of
dimension $dD$,
\[
 \iota_+K\subseteq\ker S^{d^2}=\ran S^{dD-d^2}=\ran S^M .
\]
So $\iota_+a=S^Mu$ and $\iota_+b=S^Mv$ with $u,v\in K^D$, and
$\beta(S^Mu,S^Mv)=\beta(u,S^{2M}v)=0$, because $S^{dD}=0$ and $2M\ge dD$;
recall that $D\ge2d+2$.

(b) The form $\beta$ is balanced for $S$ and for $y=\eps^{-1}S^d$. By
Lemma~\ref{one:lem:structure}(d), and since
$S\iota_\pm=\iota_\pm t+\eps\Gamma\iota_\pm$,
\begin{align*}
 -\beta(\iota_-ta,\iota_+b)+\varkappa_0\,\beta([a]_1,\iota_+b)
 &=\beta(y\iota_-a,\iota_+b)=\beta(\iota_-a,y\iota_+b)
 =\beta(\iota_-a,\iota_+tb),\\
 \beta(\iota_-ta,\iota_+b)+\eps\,\beta(\Gamma\iota_-a,\iota_+b)
 &=\beta(S\iota_-a,\iota_+b)=\beta(\iota_-a,S\iota_+b)
 =\beta(\iota_-a,\iota_+tb)+\eps\,\beta(\iota_-a,\Gamma\iota_+b).
\end{align*}
Subtracting the first line from the second, and adding the two lines, we get
\begin{align*}
 2\beta(\iota_-ta,\iota_+b)&=\varkappa_0\,\beta([a]_1,\iota_+b)
 -\eps\,\beta(\Gamma\iota_-a,\iota_+b)+\eps\,\beta(\iota_-a,\Gamma\iota_+b),\\
 2\beta(\iota_-a,\iota_+tb)&=\varkappa_0\,\beta([a]_1,\iota_+b)
 +\eps\,\beta(\Gamma\iota_-a,\iota_+b)-\eps\,\beta(\iota_-a,\Gamma\iota_+b),
\end{align*}
and these are the two inequalities.

(c) A form which is balanced for $S$ is symmetric
(Lemma~\ref{lem:hankel}(a)). So, by (a),
\[
 2\beta(Vta,Vb)=\beta(\iota_-ta,\iota_-b)
 +\beta(\iota_-ta,\iota_+b)+\beta(\iota_-b,\iota_+ta),
\]
and (b) bounds the last two terms. Finally $\varkappa_0\le\tau/2$ and
$\eps\norm\Gamma\le\tau$. For \eqref{one:eq:double}, note that
$\abs{\beta(\iota_-ta,\iota_-b)}\le\norm\beta\norm{ta}\norm b$.
\end{proof}

So a balanced form of the given block cannot be reproduced on each of the two
copies. This is part~(a); it is the obstruction described
in~\cite[Section~1.2]{W1} for the separation step of~\cite{BCNR}, and it is
present for the same reason: the second copy lies at the end of the chain of
the new block. The form cannot be shared between the two copies through the
cross terms either, except on vectors outside the range of $t$. This is
part~(b); the reason is that $y$ acts almost as $-t$ on the first copy and as
$t$ on the second, on which Split rests (Proposition~\ref{one:prop:nrs}(c)).
What is left is to put twice the form on the first copy, and by part~(c) this
is forced on the range of $t$: if $\tau$ is small compared with the block
$(K,t,e)$, as it is at
a level of a tower, then the right-hand side of \eqref{one:eq:double} is close
to twice the norm of the restriction of $\beta_K$ to $\ran t\times K$.

For $d=1$ there is no obstruction: then $t=0$, the operator $S$ is a multiple of
the shift on $\C^D$, and the form $\beta$ with $\beta([a]_j,[b]_k)=ab$ if
$j+k=D-1$ and $\beta([a]_j,[b]_k)=0$ otherwise is balanced for $S$, has norm
$1$, and satisfies $\beta(Va,Vb)=ab$. So in a tower which starts with a
separation level, as in Section~\ref{subsec:construction}, the obstruction
begins at the second separation level, and then it is present at every one. The
next theorem says what this means for the limit operator.

\begin{theorem}\label{one:thm:noform}
Consider a tower of norm type such that for infinitely many separation levels
$n$ the pair $(K_{n+1},t_{n+1})$ is the pair $(K_n^D,S)$ of a step as in
Definition~\textup{\ref{one:def:step}} with $m=0$ over the block
$(K_n,t_n,e_n)$, with $\tau=\tau_{n+1}$, and $V_n$ is the isometry $V$ of this
step. Then the limit operator $T$ has no nonzero balanced form: a bounded
bilinear form on $\ell^2$ which is balanced for $T$ is zero. The same holds for
$e^T$.
\end{theorem}

\begin{proof}
The plan is as follows. A form $\beta$ which is balanced for $T$ gives forms
$\beta^{(n)}$ on the spaces $K_n$ which are almost balanced for the operators
$t_n$, because $T$ is close in norm to $\hat t_n$. So the proof of
Proposition~\ref{one:prop:obstruction} applies to them, up to small errors, and
it shows that the norm of the form $(a,b)\mapsto\beta^{(n)}(t_na,b)$ doubles at
every separation level without a tail, up to an error which tends to $0$ by
(N2). But these norms converge, to the norm of the form
$(v,w)\mapsto\beta(Tv,w)$. Hence their limit is $0$, and $\beta(Tv,w)=0$ for all
$v$ and~$w$.

\emph{The forms $\beta^{(n)}$.} Let $\beta$ be a bounded bilinear form on
$\ell^2$ which is balanced for $T$, and for every level $n$ let
\[
 \beta^{(n)}(a,b)=\beta(\iota_na,\iota_nb)\qquad(a,b\in K_n).
\]
Then $\norm{\beta^{(n)}}\le\norm\beta$, and
$\beta^{(n+1)}(V_na,V_nb)=\beta^{(n)}(a,b)$ for $a,b\in K_n$, because
$\iota_{n+1}V_n=\iota_n$. The form $\beta$ is symmetric. Indeed, let
$v\in\ell^2$ be nonzero. Then
$\beta(p_1(T)v,p_2(T)v)=\beta(v,(p_1p_2)(T)v)$ for all polynomials $p_1$
and $p_2$, and the right-hand side does not change if $p_1$ and $p_2$ are
exchanged; and the vectors $p(T)v$, $p\in\C[z]$, are dense in $\ell^2$,
because $v$ is cyclic for $T$ (Theorem~\ref{thm:normtower}(b)). Hence
every form $\beta^{(n)}$ is symmetric as well. Let $p$ be a polynomial and
$u,u'\in K_n$. By \eqref{eq:hat}, $\iota_np(t_n)u=p(\hat t_n)\iota_nu$, the
form $\beta$ is balanced for $p(T)$, and
$\norm{p(T)-p(\hat t_n)}\le\one{p'}\tilde\tau_n$ by \eqref{eq:lip} and
Theorem~\ref{thm:normtower}(a); hence
\begin{equation}\label{one:eq:almost}
 \abs{\beta^{(n)}(p(t_n)u,u')-\beta^{(n)}(u,p(t_n)u')}
 \le2\one{p'}\,\tilde\tau_n\,\norm\beta\norm u\norm{u'} .
\end{equation}
Let $\mathfrak m_n$ be the norm of the form
$(a,b)\mapsto\beta^{(n)}(t_na,b)$ on $K_n$, and $\mathfrak m$ the norm of the
form $(v,w)\mapsto\beta(Tv,w)$ on $\ell^2$. Then $\mathfrak m_n\to\mathfrak m$.
Indeed, $\beta^{(n)}(t_na,b)=\beta(\hat t_n\iota_na,\iota_nb)$ by
\eqref{eq:hat}, and this number differs from $\beta(T\iota_na,\iota_nb)$ by at
most $\norm\beta\,\tilde\tau_n\norm a\norm b$, where $\tilde\tau_n\to0$; and the
spaces $\iota_nK_n$ increase, and their union is dense in $\ell^2$.

\emph{Three polynomials.} Let $n$ be a separation level as in the statement,
with $d_n\ge2$ and $\tau_{n+1}\le\frac12$; since $d_n\to\infty$ and
$\tau_{n+1}\to0$, all but finitely many of them are of this kind. Write
$t=t_n$, $e=e_n$, $d=d_n$, $S=t_{n+1}$, and $\tau=\tau_{n+1}$, let $D$, $\eps$,
$\varkappa_j$, $s_j$, $x$, $y$, $f_{ij}$, $\Gamma$, $\iota_\pm$, and $V=V_n$ be
those of the step, and put
\[
 M=d(D-d),\qquad\Lambda=L(t_{n+1}),\qquad\lambda=\Lambda\,\tilde\tau_{n+1} .
\]
The polynomial $z^d/\eps$ is a test of the block $(K_{n+1},t_{n+1},e_{n+1})$,
because $d\ge2$, $\eps^{-1}S^d=y$, and $\norm y\le1$. So is the polynomial
$z^{dD-1}/(\eps^{D-1}s_{D-1})$. Indeed, $S^{dD-1}=\eps^{D-1}x^{d-1}y^{D-1}$,
because by Lemma~\ref{one:lem:structure}(b) and~(c) both sides map $f_{00}$ to
$\eps^{D-1}f_{d-1,D-1}$ and the other vectors $f_{ij}$ to $0$; and
$x^{d-1}y^{D-1}v=s_{D-1}[t^{d-1}v_0]_{D-1}$ for $v\in K^D$, because
$y[t^{d-1}b]_j=\varkappa_j[t^{d-1}b]_{j+1}$ for $j<D-1$ and
$y[t^{d-1}b]_{D-1}=0$ by \eqref{one:eq:y}; so
$\norm{S^{dD-1}}\le\eps^{D-1}s_{D-1}$. By the definition~\eqref{eq:Lt} of
$L(t_{n+1})$ the two tests give
\begin{equation}\label{one:eq:Lbig}
 \frac d\eps\le\Lambda\qquad\text{and}\qquad
 \frac{dD-1}{\eps^{D-1}s_{D-1}}\le\Lambda .
\end{equation}
The third polynomial is $z^M$. By Lemma~\ref{one:lem:slots} and since $x^d=0$,
for $a\in K_n$
\[
 \iota_+a=\frac1{s_{D-1}}\sum_{k<d}x^ky^{D-1-k}\,\iota_-a=S^Mu_a
 \qquad\text{with}
 \quad u_a=\frac1{\eps^{D-d}s_{D-1}}\sum_{k<d}x^ky^{d-1-k}\,\iota_-a .
\]
Since $\Gamma[t^{d-1}e]_0=y[e]_0$ and
$\norm{y[e]_0}\ge\norm{te}\ge\norm{t^{d-1}e}$, we have $\norm\Gamma\ge1$ and
$\eps\le\eps\norm\Gamma\le\tau\le\frac12$; so $d\,\eps^{d-1}\le1$. As $x$ and
$y$ are contractions and $M\le dD-1$, \eqref{one:eq:Lbig} gives
\begin{equation}\label{one:eq:ua}
 M\norm{u_a}\le\frac{M\,d}{\eps^{D-d}s_{D-1}}\norm a
 \le d\,\eps^{d-1}\,\frac{dD-1}{\eps^{D-1}s_{D-1}}\norm a\le\Lambda\norm a .
\end{equation}

\emph{A separation level without a tail.} We repeat the proof of
Proposition~\ref{one:prop:obstruction} for the form $\beta^{(n+1)}$ on
$K_{n+1}=K_n^D$. For part~(a), recall that $S^{d^2}\iota_+=0$ and
$M\ge d^2$, so that $S^M\iota_+=0$. So \eqref{one:eq:almost} at the level $n+1$,
for the polynomial $z^M$ and the vectors $u_a$ and $\iota_+b$, and
\eqref{one:eq:ua} give
\[
 \abs{\beta^{(n+1)}(\iota_+a,\iota_+b)}
 \le2M\,\tilde\tau_{n+1}\norm\beta\norm{u_a}\norm b
 \le2\lambda\norm\beta\norm a\norm b\qquad(a,b\in K_n).
\]
In part~(b) the two lines hold up to errors of modulus at most
$2\lambda\norm\beta\norm a\norm b$, by \eqref{one:eq:almost} for the polynomials
$z^d/\eps$ and $z$, by \eqref{one:eq:Lbig}, and since $\Lambda\ge1$. This adds
$2\lambda$ to the factor in the two inequalities of~(b). So part~(c), with
$\beta^{(n+1)}(Vta,Vb)=\beta^{(n)}(ta,b)$, becomes
\[
 \abs{\beta^{(n+1)}(\iota_-ta,\iota_-b)-2\beta^{(n)}(ta,b)}
 \le\bigl(\tfrac52\tau+6\lambda\bigr)\norm\beta\norm a\norm b .
\]
Moreover $t_{n+1}\iota_-a=\iota_-ta+\eps\Gamma\iota_-a$ with
$\eps\norm\Gamma\le\tau$. Taking the supremum over the unit vectors
$a,b\in K_n$ we get
\[
 \mathfrak m_{n+1}\ge2\mathfrak m_n-\bigl(\tfrac72\tau_{n+1}
 +6L(t_{n+1})\tilde\tau_{n+1}\bigr)\norm\beta .
\]

\emph{Conclusion.} The last inequality holds for infinitely many $n$, and by
(N2) the number in parentheses tends to $0$ as $n\to\infty$. So
$\mathfrak m\ge2\mathfrak m$, that is, $\mathfrak m=0$, and $\beta(Tv,w)=0$ for
all $v,w\in\ell^2$. The range of $T$ is dense, because a nonzero vector in the
kernel of $T^*$ would not be cyclic for $T^*$, contrary to
Theorem~\ref{thm:normtower}(b). So $\beta=0$.

\emph{The operator $e^T$.} We have $T=\log(e^T)$, where $\log$ is the
principal branch of the logarithm. This function is holomorphic on a
neighborhood of the compact
set $\{e^z:\abs z\le\frac32\}$, which is itself a neighborhood of the
spectrum of $e^T$, because $\norm T\le1$. This compact set does not
separate the plane, because the exponential function is injective on the disc
$\abs z\le\frac32$. So by Runge's theorem $T$ is a limit in norm of
polynomials in $e^T$, and a form which is balanced for $e^T$ is balanced
for $T$.
\end{proof}

\begin{corollary}\label{one:cor:noform}
Let $0<\theta\le1$. There is a quasinilpotent operator $T$ on $\ell^2$ with
$\norm T\le\theta$ which has property~\textup{(i)} of
Theorem~\textup{\ref{thm:main}} and such that neither $T$ nor $e^T$ has a
nonzero balanced form.
\end{corollary}

\begin{proof}
Construct a tower as in Section~\ref{subsec:construction}, but without tails and
without forms. At an even level $n$ take a step as in
Definition~\ref{one:def:step} over $(K_n,t_n,e_n)$ with $\tau=\tau_{n+1}$ and
$m=0$, for instance with $\varrho=1$, and define $K_{n+1}$, $t_{n+1}$,
$e_{n+1}$, $\mu_{n+1}$, $\nu_{n+1}$, $V_n$, $W_n^\pm$, and $\Phi_n$ as in
Section~\ref{subsec:construction}. Such a step exists by
Lemma~\ref{lem:factors}, and Proposition~\ref{one:prop:nrs} and
Lemma~\ref{lem:seplevel} apply to it. At an odd level take an exponential
conversion step as in Theorem~\ref{thm:expconv}, with the data of
Section~\ref{subsec:construction}. The proof of Lemma~\ref{lem:istower} and the
first paragraph of the proof of Theorem~\ref{thm:main} apply to these data,
with Lemma~\ref{lem:factors} and
Theorem~\ref{thm:expconv} in place of Corollary~\ref{one:cor:P} and
Proposition~\ref{one:prop:convform}: apart from the existence of the steps,
all that they use of the steps is contained in
Definition~\ref{one:def:step}, Proposition~\ref{one:prop:nrs},
Lemma~\ref{lem:seplevel}, Definition~\ref{def:expconv}, and
Lemma~\ref{lem:convlevel}. The result is a quasinilpotent operator $T$ with
$\norm T\le\theta$ which has property~(i) of Theorem~\ref{thm:main}, and by
Theorem~\ref{one:thm:noform} neither $T$ nor $e^T$ has a nonzero balanced form.
\end{proof}

In this sense the tail is there for the sake of the form only, and no choice of
the other parameters can replace it: if the limit operator of a tower has a
nonzero balanced form, then all but finitely many of those separation levels
which come from Definition~\ref{one:def:step} have a tail.

\subsection{The operators \texorpdfstring{$\lambda e^{sT}$}{lambda exp(sT)}}\label{subsec:further}

\begin{remark}\label{rem:exp}
Let $T$ and $\beta$ be the operator and the form which were constructed in the
proof of Theorem~\ref{thm:main}.

(1) The operator $e^T$ is a limit, in the operator norm, of operators
$I+N$ with $N$ nilpotent. Indeed, by Theorem~\ref{thm:normtower}(a) the
operator $T$ is a limit in norm of the nilpotent operators $\hat t_n$;
the operators $e^{\hat t_n}-I$ are nilpotent, and $e^{\hat t_n}\to e^T$ in
norm by \eqref{eq:exp}.

(2) For every real number $s\ne0$ and every complex number $\lambda$ of
modulus $1$, every nonzero vector of $\ell^2$ is hypercyclic for
$\lambda e^{sT}$. Indeed, let $v\in\ell^2$ be nonzero and $s>0$. The orbit
$\{e^{rT}v:r\ge0\}$ of $v$ under the semigroup $(e^{rT})_{r\ge0}$, which
is continuous in norm, contains the orbit of $v$ under $e^T$; so it is
dense. By the theorem of Conejero, M\"uller, and
Peris~\cite{ConejeroMullerPeris2007}, a vector which is hypercyclic for a
strongly continuous semigroup of operators on a Banach space is
hypercyclic for each of its operators with positive index; so $v$ is
hypercyclic for $e^{sT}$. The semigroup $(e^{-rT})_{r\ge0}$ gives the same
for $e^{-sT}$. By the theorem of Le\'on-Saavedra and
M\"uller~\cite{LeonMuller2004}, a hypercyclic operator $B$ on a complex
Banach space and its multiples $\lambda B$, $\abs\lambda=1$, have the same
hypercyclic vectors. Now the only point of the spectrum of
$\lambda e^{sT}$ is $\lambda$, the inverse of $\lambda e^{sT}$ is
$\bar\lambda e^{-sT}$, and $\beta$ is balanced for $\lambda e^{sT}$ (see
the remark after Definition~\ref{def:balanced}). So for every complex
number $\lambda$ of modulus $1$ there is an invertible operator on
$\ell^2$ with spectrum $\{\lambda\}$ which has a nonzero balanced form and
for which, as for its inverse, every nonzero vector is hypercyclic.

(3) The operators $e^{rT}$, $r\ge0$, form a semigroup which is continuous
in norm, and by Theorem~\ref{thm:main}(i) every nonzero vector of $\ell^2$
has a dense orbit under this semigroup. The semigroup
$(e^{rT}\oplus e^{rT})_{r\ge0}$ on $\ell^2\oplus\ell^2$ has no dense
orbit: by the theorem of Conejero, M\"uller, and Peris quoted in~(2), a
vector with a dense orbit under it would be hypercyclic for
$e^T\oplus e^T$, and this operator has no cyclic vector. In fact the
orbit of a vector under this semigroup does not even have a dense linear
span, by the proof of~\cite[Lemma~2.2(a)]{W1}, because $\beta$ is
balanced for every operator $e^{rT}$. This is related to a question of Bayart
and Matheron~\cite[Chapter~4, Comments]{BayartMatheronBook}: if a strongly
continuous semigroup $(T_r)_{r\ge0}$ of operators has a dense orbit, does the
semigroup $(T_r\oplus T_r)_{r\ge0}$ have a dense orbit as well?
Shkarin~\cite[Section~6]{ShkarinChaotic} showed that it need not. He used the
theorem of Conejero, M\"uller, and Peris in the same way, for a semigroup on
the Banach space of~\cite[Corollary~1.5]{ShkarinChaotic}. The semigroup
$(e^{rT})_{r\ge0}$ is an example on Hilbert space.
\end{remark}

\section*{AI disclosure}
I chose the direction of this research. The main new ideas in this paper
came from Claude, a large language model developed by Anthropic. Given two
prompts in successive sessions and the preprints~\cite{W1}, \cite{BadeaQuasinilpotent},
\cite{BadeaHexagon}, and~\cite{ClaudeISP}, Claude Fable~5.2, at its highest
reasoning setting, produced within a few hours a draft proof of
Theorem~\ref{thm:main}, with the lemmas it needs. Over the following days,
Claude and I checked and repaired this draft, wrote the paper, and formalized
Theorem~\ref{thm:main} in Lean~4 with Mathlib, including the lemmas which are
quoted here without proof. The formalization uses no axioms beyond the three
standard ones of Lean. The code (release~\texttt{v1.0}) is available at
\url{https://github.com/walmsl1/two-sided-lean}. That a
language model can do this raises questions about how research in this area
will be done and what will count as a meaningful contribution to it. I take full responsibility for all arguments, statements,
and conclusions in the paper.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}